\documentclass[11pt, a4paper]{article}

\usepackage[margin = 1in]{geometry}
\usepackage{palatino}
\usepackage[T1]{fontenc}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{amsthm}
\usepackage{graphicx}
\usepackage{comment}
\usepackage{thm-restate}
\usepackage{hyperref}
\usepackage{cite}
\usepackage{enumerate}
\usepackage{tabularx}
\usepackage{array}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{environ}
\usepackage{url}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta, positioning, calc, fit, backgrounds, shapes.geometric, decorations.pathreplacing}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{observation}[theorem]{Observation}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\usepackage[linesnumbered,noend,ruled,vlined]{algorithm2e}
\SetKwInput{KwInput}{Input}
\SetKwInput{KwOutput}{Output}
\SetKw{KwTo}{to}
\SetKw{KwDownTo}{downto}

\usepackage[framemethod=tikz]{mdframed}
\newenvironment{wrapper}
{
    \smallskip
    \begin{center}
        \begin{minipage}{\linewidth}
            \begin{mdframed}[hidealllines=true, backgroundcolor=gray!18, leftmargin=0cm, innerleftmargin=0.4cm, innerrightmargin=0.4cm, innertopmargin=0.35cm, innerbottommargin=0.35cm, roundcorner=10pt]
                \centering
}
{
            \end{mdframed}
        \end{minipage}
    \end{center}
    \smallskip
}

\newcommand{\E}{\mathbb{E}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\I}{\mathcal{I}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\N}{\mathcal{N}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\bZ}{\mathbb{Z}}
\newcommand{\bR}{\mathbb{R}}
\newcommand{\tO}{\widetilde{O}}

\newcommand{\poly}{\mathrm{poly}}
\newcommand{\conv}{\mathrm{conv}}
\newcommand{\arb}{\mathrm{arb}}
\newcommand{\sign}{\mathrm{sign}}
\newcommand{\cc}{\mathrm{cc}}
\newcommand{\Split}{\mathsf{SPLIT}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\innode}{\mathrm{in}}
\newcommand{\res}{\mathrm{res}}
\newcommand{\dist}{\mathrm{dist}}
\newcommand{\near}{\mathrm{near}}
\newcommand{\far}{\mathrm{far}}
\newcommand{\capf}{\mathrm{cap}}

\hypersetup{
    colorlinks=true,
    linkcolor=blue!60!black,
    citecolor=green!45!black,
    urlcolor=blue!60!black
}

\title{Almost-Linear-Time Algorithms for Graphic Matroid Intersection and Constructive Arboricity}

\author{Prompter: Tatsuya Terao\thanks{
Research Institute for Mathematical Sciences, Kyoto University.
E-mail: ttatsuya@kurims.kyoto-u.ac.jp
}}

\date{}

\begin{document}

\maketitle

\begin{abstract}
We present randomized algorithms running in almost-linear time $m^{1+o(1)}$ for two classical problems on explicitly represented graphic matroids, where $m$ denotes the number of edge labels.

In the \emph{weighted graphic matroid intersection} problem, we are given two undirected multigraphs $G_1 = (V_1, E)$ and $G_2 = (V_2, E)$ on a common set of $m$ edge labels with polynomially bounded integer weights, and the goal is to find a maximum-weight subset of labels that forms a forest in both graphs.
The classical algorithms of Gabow and Xu~[FOCS'89] run in $\widetilde{O}(m\sqrt{\rho})$ time for both the unweighted and the weighted cases, where $\rho$ bounds the input ranks.
Our algorithm solves the problem in $m^{1+o(1)}$ time.

In the \emph{constructive arboricity} problem, we are given a loopless undirected multigraph $G = (V, E)$ with $n$ vertices and $m$ edges, and the goal is to partition $E$ into the minimum number $\mathrm{arb}(G)$ of forests.
For simple graphs, Gholami, Hajiaghayi, JafariRaviz, Kaviani, Mohammadkhani, and Shahrezaei~[arXiv'26] gave a $\min\{n^{2+o(1)}, m^{4/3+o(1)}\}$-time algorithm.
We construct an optimal partition in $m^{1+o(1)}$ time for every loopless multigraph.

More generally, for $1 \le k \le m$, the \emph{$k$-forest packing} problem asks for $k$ edge-disjoint forests of maximum total size, and its minimum-cost version asks for such forests of minimum total cost with respect to arbitrary real edge costs.
Constructive arboricity corresponds to the cardinality version with $k = \mathrm{arb}(G)$, since a maximum packing of $\mathrm{arb}(G)$ forests covers all edges.
The algorithm of Arkhipov and Kolmogorov~[SODA'26] solves the cardinality version in $O(k^3\min\{kn, m\}\log^2 n + km^{1+o(1)})$ time, and the algorithm of Zhou~[arXiv'26] solves the minimum-cost version in $\widetilde{O}(km^{1+o(1)} + k^5 n)$ time.
We solve both versions in $m^{1+o(1)}$ time, independently of $k$.
\end{abstract}

\vspace{0.5em}
\begin{quotation}
\small
\noindent\textbf{Acknowledgments.}
To be completely honest, the results in this manuscript were obtained in a single chat session with GPT~6.3 Astra after approximately ten minutes of thinking.
We note that this draft was prepared by ChatGPT and Gemini Neon.

\medskip
\noindent\textbf{Added on December 16, 2026.}
Recent preprints~\cite{AK26Divide,FSWZ26,GHJ26Arboricity} and personal communications suggest that, before I first posted this manuscript on Hexagon, at least four other groups had obtained results that overlap with those presented here.

In particular, the techniques used by Fleischmann, Saranurak, Wang, and Zhou~\cite{FSWZ26} appear to be closely related to those used in this manuscript.
It is interesting to note that these techniques appear to yield a direct proof of Corollary~4, which gives an almost-linear-time algorithm for intersecting two graphic matroid unions.
Almost-linear-time algorithms for graphic matroid intersection, $k$-forest packing, and constructive arboricity then follow as immediate corollaries.
\end{quotation}

\thispagestyle{empty}
\newpage
\setcounter{page}{1}

% ============================================================================
% introduction.tex
% ============================================================================
\section{Introduction} \label{sec:intro}

Coupling forests across graphs is a central theme in combinatorial optimization and graph algorithms.
In this work, we study two fundamental problems on explicitly represented graphic matroids that capture two canonical ways of coupling forests: \emph{graphic matroid intersection} and \emph{forest packing} (including \emph{constructive arboricity}).

In the \emph{graphic matroid intersection} problem, two forests on unrelated vertex sets are coupled through a common set $E$ of $m$ edge labels.
Concretely, we are given two undirected multigraphs $G_1 = (V_1, E)$ and $G_2 = (V_2, E)$ sharing the same edge-label set $E$, together with edge weights $a_e$ for each $e \in E$, and the goal is to find a maximum-weight subset $F \subseteq E$ that is simultaneously a forest in $G_1$ and a forest in $G_2$.
The endpoint maps on the two sides are completely independent: a single label $e \in E$ may join two arbitrary vertices in $V_1$ and two unrelated vertices in $V_2$.
Graphic matroid intersection is a classical generalization of bipartite matching.\footnote{To represent bipartite matching on a bipartite graph $H = (L, R, E)$ as graphic matroid intersection, create a pair of vertices $\{u^-, u^+\}$ in $G_1$ for each left vertex $u \in L$ and connect them by a parallel class consisting of all edges incident to $u$; similarly, create a pair $\{v^-, v^+\}$ in $G_2$ for each right vertex $v \in R$ with a parallel class of its incident edges. A set of labels forms a forest in both $G_1$ and $G_2$ if and only if at most one incident edge is chosen at every vertex of $H$, i.e., it is a matching.}
More broadly, it captures problems such as rainbow spanning trees, bounded-indegree spanning trees (and hence minimum-cost arborescences), and electrical network solvability.

There is a second classical way to couple forests.
Given a single undirected multigraph $G = (V, E)$ and an integer budget $k \ge 1$, the \emph{$k$-forest packing} problem asks to assign a subset of edges to $k$ edge-disjoint forests (using each edge at most once) so as to maximize the total weight, or to minimize total cost among packings of maximum cardinality.
The smallest integer $k$ for which all edges of a loopless multigraph $G$ can be partitioned into $k$ edge-disjoint forests is the \emph{arboricity} of $G$, denoted $\arb(G)$.
Nash-Williams' celebrated theorem~\cite{nashwilliams1964decomposition} characterizes $\arb(G)$ as the maximum density $\lceil |E(G[U])| / (|U| - 1) \rceil$ over all vertex subsets $U \subseteq V$ with $|U| \ge 2$.
In the \emph{constructive arboricity} problem, we seek not merely the value $\arb(G)$, but an explicit assignment of every edge of $G$ to one of $\arb(G)$ forests (together with a dense vertex subset $U$ certifying optimality).
Observe that $k$-forest packing admits a direct reduction to graphic matroid intersection: create an element $(e, j)$ for every edge $e \in E$ and every forest index $j \in \{1, \dots, k\}$, take the direct sum of $k$ copies of $G$ on one side, and impose a partition matroid allowing at most one copy of each $e$ on the other side.
However, this direct representation blows up the ground set from $m$ edges to $km$ elements, even though any valid solution assigns at most one forest index to each edge.
When $k$ is large, any algorithm operating on this expanded instance incurs at least $\Omega(km)$ time.

For bipartite matching---the simplest special case of graphic matroid intersection---the celebrated algorithm of Hopcroft and Karp~\cite{hopcroft1973n} achieved $O(m\sqrt{n})$ time, and a recent line of breakthroughs in fast interior-point methods and dynamic data structures culminated in deterministic almost-linear $m^{1+o(1)}$-time algorithms for maximum flow and minimum-cost flow~\cite{chen2025maximum, van2023deterministic}, resolving bipartite matching in $m^{1+o(1)}$ time.
In contrast, for both graphic matroid intersection and constructive arboricity (as well as $k$-forest packing for general $k$), achieving almost-linear $m^{1+o(1)}$ time has remained elusive.

\subparagraph*{Prior work on graphic matroid intersection.}
Edmonds~\cite{edmonds1970submodular, edmonds1979matroid} gave the first polynomial-time algorithm for general matroid intersection along with its foundational min--max theorem and polytopal characterization.
For the specialized case of graphic matroid intersection, Gabow and Stallmann~\cite{gabow1985efficient} (for the unweighted problem) and Gabow and Xu~\cite{gabow1989efficient} developed fast augmenting-path algorithms exploiting the explicit graph structure.
With $\rho$ denoting an upper bound on the ranks of the two input graphs and $W$ an upper bound on positive integer weights, the bounds of Gabow and Xu~\cite{gabow1989efficient} are $O(m\sqrt{\rho}\log \rho)$ for maximum cardinality and $O(m\sqrt{\rho}\log^2\rho \log(\rho W))$ for integer weights (see~\cite[Table~2]{huang2019exact}; throughout, logarithms in running times are bounded below by $1$).
More recently, Blikstad, Mukhopadhyay, Nanongkai, and Tu~\cite[Theorem~1.4 and Appendix~B]{blikstad2023fast} recovered an $\tO(m\sqrt{\rho})$-time bound for maximum cardinality within a general framework based on dynamic rank oracles.\footnote{Throughout the paper, $\tO(\cdot)$ hides polylogarithmic factors in $m$.}
Thus, even for unweighted graphic matroid intersection, the best known running time had remained stuck at $\tO(m\sqrt{\rho})$.

\subparagraph*{Prior work on arboricity and forest packing.}
For computing the \emph{value} $\arb(G)$ of the arboricity, the reduction of Cen, Fleischmann, Li, Li, and Panigrahi~\cite{cen2025fast}, combined with the recent almost-linear-time directed global minimum-cut algorithm of Fleischmann, Li, Saranurak, and Wang~\cite{fleischmann2026directed}, determines $\arb(G)$ in $m^{1+o(1)}$ time.
Building on ideas from Fleischmann, Li, Saranurak, and Wang~\cite{fleischmann2026directed}, Chandrasekaran and Sagar~\cite{chandrasekaran2026canonical} compute the canonical cut hierarchy in almost-linear time via reduction to maximum flow, which determines both the arboricity value and the spanning-tree packing number.
However, computing the value does not by itself construct the edge partition into forests.
For \emph{constructive} arboricity, Gholami, Hajiaghayi, JafariRaviz, Kaviani, Mohammadkhani, and Shahrezaei~\cite{gholami2026constructive} recently gave an algorithm that constructs an optimal partition of a simple graph in $\min\{n^{2+o(1)}, m^{4/3+o(1)}\}$ time, as well as a partition using at most $\arb(G) + 1$ forests in $m^{1+o(1)}$ time.
For multigraphs whose arboricity $a = \arb(G)$ is small (for instance, constant or $m^{o(1)}$), combining an almost-linear arboricity-value algorithm with the $k$-forest packing algorithm of Arkhipov and Kolmogorov~\cite{arkhipov2026faster} below also yields an optimal partition in $m^{1+o(1)}$ time.
Constructing an exact optimal partition in $m^{1+o(1)}$ time across all graph densities and arbitrary arboricity---and for multigraphs with parallel edges---remained open.

For packing $k$ forests given an explicit budget $k$, classical algorithms of Roskind and Tarjan~\cite{roskind1985note} and Gabow and Westermann~\cite{gabow1992forests} were recently improved by Quanrud~\cite{quanrud2024faster}, Arkhipov and Kolmogorov~\cite{arkhipov2026faster}, and Zhou~\cite{zhou2026minimum}.
Specifically, for unweighted $k$-forest packing, Arkhipov and Kolmogorov~\cite[Theorem~1.3]{arkhipov2026faster} gave a deterministic algorithm running in $O(k^3 \min\{kn, m\} \log^2 n + k m^{1+o(1)})$ time.
For the minimum-cost maximum-cardinality $k$-forest packing problem with arbitrary real costs, Zhou~\cite{zhou2026minimum} gave a deterministic $\tO(k m^{1+o(1)} + k^5 n)$-time algorithm.
Both bounds still scale at least linearly with the multiplicity $k$.

This state of affairs naturally raises the following question.

\vspace{-1mm}
\begin{wrapper}
Can weighted graphic matroid intersection, constructive arboricity, and $k$-forest packing all be solved in almost-linear $m^{1+o(1)}$ time?
\end{wrapper}
\vspace{-1mm}

\subsection{Our results}

We answer this question affirmatively for all three problems, obtaining Las Vegas algorithms that run in $m^{1+o(1)}$ time and additionally produce deterministic optimality certificates.

Before stating our theorems, we specify the input model and probabilistic guarantees.
All input graphs are undirected multigraphs given by edge lists; each edge carries a distinct label, and $m = |E|$ denotes the number of labels.
All running times are measured in the word-RAM model with $O(\log(2m))$-bit words and hold \emph{both in expectation and with high probability}: specifically, for every fixed constant $c > 0$, the claimed time bound is attained with probability at least $1 - m^{-c}$ (for $m \ge 2$; empty and single-edge inputs are handled directly).
All our algorithms are \emph{Las Vegas}: whenever they terminate, they are guaranteed to return an exact optimal answer.

Our first main result solves weighted graphic matroid intersection in almost-linear time and produces a verifiable price-split certificate.

\begin{restatable}[Graphic matroid intersection]{theorem}{thmintersection} \label{thm:intersection}
Given two undirected multigraphs $G_1 = (V_1, E)$ and $G_2 = (V_2, E)$ on the same set $E$ of $m$ edge labels and polynomially bounded integral weights $a_e$ ($e \in E$), a maximum-weight common forest can be found in $m^{1+o(1)}$ time.
Moreover, within the same time bound, the algorithm can also return integral weights $a_1, a_2 : E \to \bZ$ with $a_1 + a_2 = a$ such that the returned set is a maximum-weight forest under $a_i$ in $G_i$ for each $i \in \{1, 2\}$.
\end{restatable}

In Theorem~\ref{thm:intersection}, the endpoint maps on the two sides are completely independent, and setting unit weights ($a_e = 1$ for all $e \in E$) gives maximum-cardinality graphic matroid intersection.
The extra weight split $a_1 + a_2 = a$ is an optimal weight splitting in the sense of Frank~\cite{frank1981weighted} and serves as a deterministic optimality certificate: for any common forest $I$, we have $a(I) = a_1(I) + a_2(I) \le a_1(F) + a_2(F) = a(F)$, and this inequality can be checked in $O(m \log(2m))$ time by two applications of the greedy maximum-weight forest algorithm (scanning edges in nonincreasing order of $a_i$ and skipping loops and nonpositive-weight edges).
In the unit-weight case, $a_1$ and $a_2$ are $\{0, 1\}$-valued and yield an Edmonds min--max partition $E = E_1 \sqcup E_2$ satisfying $|F| = r_{G_1}(E_1) + r_{G_2}(E_2)$.

Our second main result resolves constructive arboricity in almost-linear time across the full range of graph densities and allowing parallel edges, together with a Nash-Williams lower-bound certificate.

\begin{restatable}[Constructive arboricity]{theorem}{thmarboricity} \label{thm:arboricity}
Given a loopless undirected multigraph $G = (V, E)$ with $m$ edges, an optimal partition of $E$ into $a = \arb(G)$ edge-disjoint forests (giving a forest index for every edge) can be found in $m^{1+o(1)}$ time.
If $m > 0$, the algorithm also returns a vertex subset $U \subseteq V$ with $|U| \ge 2$ satisfying
\begin{equation*}
    |E(G[U])| > (a - 1)(|U| - 1).
\end{equation*}
\end{restatable}

Since any single forest induces at most $|U| - 1$ edges inside $G[U]$, the inequality $|E(G[U])| > (a - 1)(|U| - 1)$ immediately certifies that $a - 1$ forests cannot cover $E$, establishing the lower-bound direction of Nash-Williams' characterization~\cite{nashwilliams1964decomposition}.
Both the returned forest partition and the dense subset $U$ can be verified deterministically in linear time by graph searches.

We derive Theorem~\ref{thm:arboricity} from our third main result, which solves weighted and minimum-cost $k$-forest packing for an arbitrary budget $k$ with only polylogarithmic overhead from the multiplicity $k$.

\begin{restatable}[Packing forests]{theorem}{thmpacking} \label{thm:packing}
Given an undirected multigraph $G = (V, E)$ with $m$ edges and an integer $1 \le k \le m$, we can find a maximum-weight subset of $E$ partitionable into $k$ edge-disjoint forests and output such a partition in $m^{1+o(1)}$ time.
Within the same time bound, we can also minimize total cost among $k$-forest packings of maximum cardinality.
Both bounds allow arbitrary real costs (accessed by unit-time pairwise comparisons) or arbitrary real weights (accessed by unit-time comparisons between weights and with $0$).
\end{restatable}

In Theorem~\ref{thm:packing}, empty forests are permitted in the partition.
As an immediate consequence, on an $n$-vertex graph ($n \ge 2$), the maximum size of a $k$-forest packing equals $k(n - 1)$ if and only if $G$ contains $k$ edge-disjoint spanning trees, in which case the $k$ returned forests are themselves spanning trees.
By binary search over $k$, Theorem~\ref{thm:packing} therefore also constructs a maximum packing of edge-disjoint spanning trees in $m^{1+o(1)}$ time.

Finally, our framework combines Theorems~\ref{thm:intersection} and~\ref{thm:packing} to allow an arbitrary forest budget on each side of a graphic matroid intersection.

\begin{restatable}[Intersecting two unions of graphic matroids]{corollary}{corunionintersection} \label{cor:union_intersection}
In the setting of Theorem~\ref{thm:intersection}, let $1 \le k_1, k_2 \le m$.
In $m^{1+o(1)}$ time, one can find a maximum-weight label set $F \subseteq E$ that admits a partition into $k_i$ edge-disjoint forests in $G_i$ for each $i \in \{1, 2\}$, together with both partitions.
\end{restatable}

As an application of Corollary~\ref{cor:union_intersection} (detailed in Section~\ref{sec:extensions}), given a directed multigraph on $n \ge 2$ vertices with root $r$, an integer $1 \le k \le m$, and polynomially bounded integral arc costs, we can find in $m^{1+o(1)}$ time a minimum-cost arc set that is the union of $k$ arc-disjoint spanning out-arborescences rooted at $r$ (together with the two partitions certifying Edmonds' branching theorem~\cite{edmonds1973branchings}), or return a nonempty vertex subset $U \subseteq V \setminus \{r\}$ with fewer than $k$ entering arcs certifying infeasibility.
(Extracting the individual directed arborescences from this union is a separate task.)

Table~\ref{tab:comparison} summarizes our results alongside the previous state of the art.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.28}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{4.35cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{3.9cm}@{}}
\toprule
\textbf{Problem} & \textbf{Selected previous bounds} & \textbf{This paper (Las Vegas)} \\
\midrule
Graphic matroid intersection (unweighted) & $O(m\sqrt{\rho}\log \rho)$~\cite{gabow1989efficient}, $\tO(m\sqrt{\rho})$~\cite{blikstad2023fast} & $m^{1+o(1)}$ (Thm.~\ref{thm:intersection}) \\
Graphic matroid intersection (integer weights) & $O(m\sqrt{\rho}\log^2\rho\log(\rho W))$~\cite{gabow1989efficient, huang2019exact} & $m^{1+o(1)}$ + price split (Thm.~\ref{thm:intersection}) \\
Constructive arboricity (exact partition) & $\min\{n^{2+o(1)}, m^{4/3+o(1)}\}$ (simple)~\cite{gholami2026constructive}; $O(a^3\min\{an, m\}\log^2 n + am^{1+o(1)})$~\cite{arkhipov2026faster} & $m^{1+o(1)}$ + witness $U$ (Thm.~\ref{thm:arboricity}) \\
$k$-forest packing (unweighted) & $O(k^3\min\{kn, m\}\log^2 n + km^{1+o(1)})$~\cite{arkhipov2026faster} & $m^{1+o(1)}$ (Thm.~\ref{thm:packing}) \\
$k$-forest packing (min-cost, real costs) & $\tO(km^{1+o(1)} + k^5 n)$~\cite{zhou2026minimum} & $m^{1+o(1)}$ (Thm.~\ref{thm:packing}) \\
\bottomrule
\end{tabularx}
\caption{Comparison of selected previous running times and our almost-linear bounds. Here $m$ is the number of edge labels, $n$ is the number of vertices, $\rho$ upper-bounds the input ranks, $W$ upper-bounds positive integer weights, $a = \arb(G)$ is the arboricity, and $k$ is the forest budget.}
\label{tab:comparison}
\end{table}

\subsection{Additional related work} \label{subsec:related_work}

\subparagraph*{Matroid intersection and union in oracle models.}
Beyond explicitly represented graphic matroids, fast algorithms for matroid intersection and matroid union have been extensively studied in the independence-oracle and rank-oracle models~\cite{cunningham1986improved, huang2019exact, blikstad2021breaking_STOC, blikstad2023fast, quanrud2024faster, blikstad2024efficient, terao2025faster}.
Our algorithms depart from the oracle framework by exploiting the explicit graph representations on both sides: we construct flow networks directly from centroid decompositions of reference spanning forests.

\subparagraph*{Iterative tree algorithms and flow rounding.}
Our use of a maintained reference spanning forest together with randomized tree updates is inspired by the recent iterative tree algorithms of Fleischmann, Li, Saranurak, and Wang~\cite{fleischmann2026directed} (for directed global minimum cut) and Chandrasekaran and Sagar~\cite{chandrasekaran2026canonical} (for the canonical cut hierarchy).
In particular, Chandrasekaran and Sagar~\cite{chandrasekaran2026canonical} employ a network with an endpoint assignment and a tree-path assignment, and decompose a multiset into two trees to reduce expected excess across an optimal partition.
For graphic matroid intersection, however, we require a network that exposes a single input node per edge label so that two completely unrelated graphs can be coupled along their labels, and we need a coordinatewise expectation guarantee for every integral routing.
Our centroid-based local gate constraints achieve precisely this property.
In addition, our scaled forest-packing update relies on an elementary dyadic circulation-halving step based on binary-expansion and Euler-tour flow rounding~\cite{cohen1995approximate, kang2015flow}, combined with the isolation lemma of Mulmuley, Vazirani, and Vazirani~\cite{mulmuley1987matching}.

\subparagraph*{Packing arborescences.}
Packing edge-disjoint spanning arborescences in directed graphs has a rich literature beginning with Edmonds' branching theorem~\cite{edmonds1973branchings} and Gabow's matroid-based algorithms~\cite{gabow1991matroid}, and extending to recent fast algorithms by Arkhipov and Kolmogorov~\cite{arkhipov2026faster} and Zhou~\cite{zhou2026minimum}.
Our Corollary~\ref{cor:union_intersection} yields the minimum-cost union of $k$ arc-disjoint spanning out-arborescences in $m^{1+o(1)}$ time via Edmonds' matroid-intersection formulation as the intersection of a $k$-fold graphic matroid union and a $k$-indegree partition matroid~\cite{edmonds1973branchings, edmonds1975some, zhou2026minimum}.

\subsection{Organization of the paper} \label{subsec:organization}

Section~\ref{sec:preliminaries} introduces notation, matroid polytope preliminaries, and the minimum-cost circulation primitive.
Section~\ref{sec:overview} gives a self-contained technical overview of all key ideas in the paper, including conceptual figures and intuition for why each ingredient is needed.
Section~\ref{sec:recovery} establishes the abstract relaxation-recovery framework: the last-candidate recovery lemma, polytope membership via randomized state updates, and weight isolation.
Section~\ref{sec:routing} constructs the centroid-based routing network $\N(T)$ for a single graphic matroid, proves that every forest is routable, and establishes the simultaneous exchange lemma.
Section~\ref{sec:intersection} combines Sections~\ref{sec:recovery} and~\ref{sec:routing} to prove the optimization part of Theorem~\ref{thm:intersection}.
Section~\ref{sec:packing} develops scaled routing networks, dyadic circulation halving, and recursive splitting to prove Theorem~\ref{thm:packing} (for both integer and arbitrary real weights/costs).
Section~\ref{sec:certificates} extracts deterministic optimality certificates from the final flows, proving Theorem~\ref{thm:arboricity} and the price-split certificate claim of Theorem~\ref{thm:intersection}.
Finally, Section~\ref{sec:extensions} proves Corollary~\ref{cor:union_intersection} and presents the application to minimum-cost $k$-arborescence unions.
Standard background definitions from matroid theory are collected in Appendix~\ref{appendix:matroids}.

% ============================================================================
% preliminaries.tex
% ============================================================================
\section{Preliminaries} \label{sec:preliminaries}

In this section, we fix our notation, computational model, matroid polytope tools, and the minimum-cost circulation black box used throughout the paper.
Basic definitions of matroids are reviewed in Appendix~\ref{appendix:matroids}.

\subparagraph*{Notation and computational model.}
Throughout the paper, $\log$ denotes the base-$2$ logarithm ($\log_2$), and $\ln$ denotes the natural logarithm.
For a finite set $X$, $|X|$ denotes its cardinality.
For two sets $X$ and $Y$, $X \triangle Y = (X \setminus Y) \cup (Y \setminus X)$ denotes their symmetric difference.
For a subset $X$ of a finite ground set $B$, we denote by $\chi_X \in \{0, 1\}^B$ its \emph{incidence vector}, defined by $(\chi_X)_e = 1$ if $e \in X$ and $(\chi_X)_e = 0$ otherwise.
For a weight vector $w \in \bR^B$ and a subset $X \subseteq B$, we write $w(X) = \sum_{e \in X} w_e = w^\top \chi_X$.
Vector inequalities $x \le y$ and $x \ge y$ are always understood coordinatewise.

All running times are analyzed in the standard word-RAM model with $O(\log(2m))$-bit words, where $m = |E|$ is the number of edge labels in the input.
We say that a time bound holds \emph{with high probability} (w.h.p.) if for every fixed constant $c > 0$, the algorithm can be parameterized (via constants depending only on $c$) so that it attains the stated time bound with probability at least $1 - m^{-c}$.
Whenever we state asymptotic probability bounds of the form $1 - m^{-c}$, we assume $m \ge 2$; empty ($m = 0$) and single-edge ($m = 1$) inputs are handled directly in $O(1)$ time.
All of our algorithms are \emph{Las Vegas}: they always output an exact optimal solution upon termination, and randomness affects only their running time.

\subparagraph*{Graphs, labels, and isolated vertices.}
All graphs in this paper are undirected multigraphs $G = (V, E)$ represented by edge lists.
Every edge carries a distinct \emph{label} $e \in E$ together with its unordered pair of endpoints $uv$ (written $e = uv$).
A \emph{loop} is an edge whose two endpoints coincide; a loop can never belong to a forest.
A pair of distinct labels sharing the same pair of endpoints forms a parallel class of size two, which is a cycle of length two and therefore cannot both appear in any forest.

Vertex identifiers are word-sized.
Before running our algorithms on a graph $G = (V, E)$ with $m = |E|$ edges, we relabel the incident vertices by sorting the $2m$ endpoint occurrences and discard all isolated vertices; this takes $O(m \log(2m))$ time and leaves at most $2m$ vertices.
(If an explicit list of isolated vertices is supplied as part of the input, reading that list adds linear time in its length.)
For a label subset $J \subseteq E$, the \emph{graphic rank} $r_G(J)$ is the number of vertices minus the number of connected components of the graph $(V, J)$ (counting isolated vertices):
\begin{equation*}
    r_G(J) = |V| - \cc(V, J).
\end{equation*}
Equivalently, $r_G(J)$ is the maximum number of edges in a forest contained in $J$.
For a spanning forest $T$ of a loopless graph $G$ (having one spanning tree per connected component) and any edge $e = uv \in E$, we denote by $P_T(e) \subseteq T$ the unique $u$--$v$ path in $T$.

\subparagraph*{Independence polytopes and Edmonds' intersection theorem.}
For any family $\I \subseteq 2^B$ of subsets of a finite ground set $B$, we define its associated polytope as the convex hull of its incidence vectors:
\begin{equation*}
    P(\I) = \conv\{\chi_I : I \in \I\} \subseteq [0, 1]^B.
\end{equation*}
Throughout this paper, every feasible family under consideration contains the empty set ($\emptyset \in \I$), so $0 = \chi_\emptyset \in P(\I)$.
A set $Q \subseteq \bR_{\ge 0}^B$ is called \emph{downward closed} if whenever $y \in Q$ and $0 \le x \le y$ coordinatewise, we also have $x \in Q$.
If $\M = (B, \I)$ is a matroid, then $\I$ is hereditary ($I \in \I$ and $J \subseteq I$ imply $J \in \I$), and its \emph{independence polytope} $P(\I)$ is convex and downward closed in $\bR_{\ge 0}^B$.
Indeed, if $y = \E[\chi_I]$ is the marginal vector of a random independent set $I \in \I$ and $0 \le x \le y$, one can decrease any coordinate $e$ with $y_e > 0$ from $y_e$ to $x_e$ by independently retaining $e$ in $I$ with probability $x_e / y_e$ and deleting it otherwise, preserving independence.

For an undirected multigraph $G = (V, E)$, the family $\I(G) = \{F \subseteq E : F \text{ is a forest in } G\}$ forms the \emph{graphic matroid} of $G$, and $P(G) := P(\I(G))$ is its \emph{forest polytope}.
We rely crucially on the following fundamental polytopal theorem of Edmonds~\cite{edmonds1970submodular} (see also~\cite[Theorem~41.12]{schrijver2003combinatorial}).

\begin{theorem}[Edmonds' matroid intersection theorem~{\cite{edmonds1970submodular, schrijver2003combinatorial}}] \label{thm:edmonds_polytope}
Let $\I_1$ and $\I_2$ be the independent-set families of two matroids on a common finite ground set $B$. Then
\begin{equation} \label{eq:edmonds}
    P(\I_1) \cap P(\I_2) = P(\I_1 \cap \I_2).
\end{equation}
\end{theorem}

We also use the fact that for any matroid $\M = (B, \I)$ and any positive integer $k$, the \emph{$k$-fold matroid union} $\M^{(k)} = (B, \I^{(k)})$, where
\begin{equation*}
    \I^{(k)} = \bigl\{ I_1 \cup \cdots \cup I_k : I_1, \dots, I_k \in \I \bigr\},
\end{equation*}
is itself a matroid~\cite[Chapters~42 and~51]{schrijver2003combinatorial}.
In particular, the subsets of $E$ that can be partitioned into $k$ edge-disjoint forests in $G$ are precisely the independent sets of the $k$-fold union of the graphic matroid of $G$.

\subparagraph*{Minimum-cost circulation primitive.}
Our algorithms reduce matroid optimization problems to a polylogarithmic number of calls to an exact integral minimum-cost flow (or circulation) solver.
We use the deterministic almost-linear-time algorithm of van den Brand, Chen, Kyng, Liu, Peng, Probst Gutenberg, Sachdeva, and Sidford~\cite{van2023deterministic} as a black box.

\begin{theorem}[Exact integral minimum-cost flow~{\cite[Theorem~1.1 and Lemma~4.1]{van2023deterministic}}] \label{thm:mincost_flow}
Given a directed multigraph $D = (V_D, A_D)$ with $|V_D|, |A_D| = O(m \log(2m))$ and integral arc capacities $u \in \bZ_{\ge 0}^{A_D}$, integral arc costs $c \in \bZ^{A_D}$, and integral vertex demands $d \in \bZ^{V_D}$ (with $\sum_{v \in V_D} d_v = 0$) whose magnitudes are bounded by $\poly(m)$, an exact integral minimum-cost flow satisfying the capacities and demands (or a declaration of infeasibility) can be computed deterministically in $m^{1+o(1)}$ time.
\end{theorem}

We note two implementation details regarding Theorem~\ref{thm:mincost_flow}:
\begin{itemize}
    \item \emph{Circulations and optional $s$--$t$ flows.} Setting $d = 0$ yields an exact integral minimum-cost circulation.
    An optional amount of $s$--$t$ flow (up to some upper bound $M$) is modeled as a circulation by adding a single zero-cost return arc $(t, s)$ of capacity $M$.
    \item \emph{Word size.} The algorithm of~\cite{van2023deterministic} has a running time whose dependence on the capacity and cost bounds is logarithmic, and it operates on polylogarithmic-bit words.
    Simulating polylogarithmic-bit word operations on our $O(\log(2m))$-bit word RAM incurs only a polylogarithmic overhead, which is absorbed into the $m^{1+o(1)}$ bound.
\end{itemize}

% ============================================================================
% overview.tex
% ============================================================================
\section{Technical Overview} \label{sec:overview}

In this section, we give a self-contained overview of the main algorithmic and structural ideas behind Theorems~\ref{thm:intersection}, \ref{thm:arboricity}, and~\ref{thm:packing}, as well as Corollary~\ref{cor:union_intersection}.
Every algorithm in this paper is built from two core ingredients:
\begin{enumerate}[(1)]
    \item an abstract \emph{last-candidate recovery principle} showing how to extract an exact integral optimum directly from a sequence of flow relaxations without ever rounding a fractional polytope point, and
    \item a \emph{centroid-based routing network} of size $O(m \log(2m))$ for a graphic matroid that relaxes the forest constraint while supporting simultaneous forest-preserving exchanges.
\end{enumerate}

\subparagraph*{Organization of the technical overview.}
We first explain the abstract recovery principle (Section~\ref{sec:recovery}).
We then motivate and describe the centroid-based routing network $\N(T)$ and its simultaneous exchange property (Section~\ref{sec:routing}), and show how coupling two copies of $\N(T)$ yields our weighted graphic matroid intersection algorithm (Section~\ref{sec:intersection}).
Next, we explain how scaling capacities by a multiplicity $d$, sampling unit routings via dyadic circulation halving, and splitting budgets recursively solve $k$-forest packing without making $k$ copies of the input (Section~\ref{sec:packing}).
Finally, we sketch how the final flows yield deterministic optimality certificates (Section~\ref{sec:certificates}) and how the framework extends to intersecting two graphic matroid unions and finding minimum-cost $k$-arborescence unions (Section~\ref{sec:extensions}).

\subparagraph*{1. Recovering an isolated optimum from a sequence of relaxations.}
Suppose we wish to maximize a linear objective $w(I) = \sum_{e \in I} w_e$ over a feasible family $\F \subseteq 2^B$ (for instance, common forests of $G_1$ and $G_2$).
Because exact membership in $\F$ is difficult to encode directly inside a sparse flow network, each round $s = 0, 1, \dots, t - 1$ of our algorithm instead solves an easier \emph{relaxation} (a minimum-cost circulation depending on the current state), obtaining an integral candidate set $F_s \subseteq B$ satisfying $w(F_s) \ge \max_{I \in \F} w(I)$.
Crucially, $F_s$ need not belong to $\F$---in our graph problems, $F_s$ may contain cycles.

At first glance, even if a weighted average of the expected incidence vectors $\E[\chi_{F_s}]$ lies inside the target polytope $P(\F)$, one might worry that we would still have to decompose a fractional point in $P(\F)$ into an integral optimum.
Our first observation is that \emph{isolation completely eliminates the need for fractional decomposition}.
By perturbing the original integer profits $a_e$ with small independent random integers $\xi_e$ via the isolation lemma~\cite{mulmuley1987matching}, we obtain integer profits $w_e = (NR + 1)a_e + \xi_e$ that preserve all strict comparisons of $a$ while making the optimal set $I^* \in \F$ unique with high probability.
Once $I^*$ is unique with profit $W = w(I^*)$, consider the exponentially weighted average $z_t$ in~\eqref{eq:zt_membership} below, where $\alpha \in (0, 1]$ is a step-size parameter (we will achieve $\alpha = \Omega(1 / \log(2m))$).
We prove the following \emph{Last-Candidate Recovery Lemma} in Section~\ref{sec:recovery}.

\begin{restatable}[Last candidate]{lemma}{lastcandidate} \label{lem:last_candidate}
Let $\F \subseteq 2^B$ be a family containing $\emptyset$, and fix integral profits $w \in \bZ^B$ for which the maximizer $I^* \in \F$ of $w$ is unique. Put $W = w(I^*)$.
Let $0 < \alpha \le 1$ and $q = 1 - \alpha$.
Suppose a randomized $t$-round process produces candidates $F_0, \dots, F_{t - 1} \subseteq B$ such that $w(F_s) \ge W$ in every realization of every round.
If
\begin{equation} \label{eq:zt_membership}
    z_t = \alpha \sum_{s = 0}^{t - 1} q^{t - 1 - s} \E[\chi_{F_s}] \in P(\F),
\end{equation}
then
\begin{equation*}
    \Pr[F_{t - 1} \neq I^*] \le \frac{|B| q^t W}{\alpha}.
\end{equation*}
\end{restatable}

The proof of Lemma~\ref{lem:last_candidate} is remarkably short and relies on a clean geometric observation.
Because $z_t \in P(\F)$ and the coefficients in~\eqref{eq:zt_membership} sum to $1 - q^t$, the profit gap $W - w^\top z_t$ is at most $q^t W$.
Writing $z_t$ as a convex combination of feasible sets in $\F$, every set other than $I^*$ loses at least $1$ unit of integral profit, so the total convex weight outside $I^*$ is at most $q^t W$, forcing $\|z_t - \chi_{I^*}\|_1 \le |B| q^t W$.
On the other hand, on the unit cube $[0, 1]^B$, the $\ell_1$-distance to the binary vertex $\chi_{I^*}$,
\begin{equation*}
    x \longmapsto \|x - \chi_{I^*}\|_1 = \sum_{e \in I^*} (1 - x_e) + \sum_{e \notin I^*} x_e,
\end{equation*}
is \emph{affine}.
Evaluating this affine function on the representation~\eqref{eq:zt_membership} (assigning the leftover weight $q^t$ to $\chi_\emptyset = 0$), all distances are nonnegative and cannot cancel, even though the candidates $F_s$ may be infeasible.
Dropping all terms except $s = t - 1$ immediately bounds $\alpha \Pr[F_{t - 1} \neq I^*] \le \alpha \E[|F_{t - 1} \triangle I^*|] \le \|z_t - \chi_{I^*}\|_1$.
With $\alpha^{-1} = O(\log N)$ and $W \le \poly(N)$, setting $t = O(\alpha^{-1} \log N) = O(\log^2 N)$ makes $q^t W / \alpha$ inverse-polynomially small, so the \emph{last integral candidate $F_{t - 1}$ itself} equals $I^*$ with high probability.

How do we guarantee $z_t \in P(\F)$ without ever computing $z_t$?
Suppose we maintain a random feasible state vector $X_s$ belonging to a convex, downward-closed polytope $Q$ in every round $s$, and after solving the relaxation for $F_s$, we perform a randomized state update satisfying the coordinatewise lower bound
\begin{equation} \label{eq:overview_update}
    \E[X_{s + 1} \mid \cH_s] \ge (1 - \alpha) X_s + \alpha \chi_{F_s},
\end{equation}
where $\cH_s$ is the history up to and including the choice of $F_s$.
Taking expectations and unrolling~\eqref{eq:overview_update} over $t$ rounds yields $\E[X_t] \ge q^t \E[X_0] + z_t \ge z_t \ge 0$.
Since $X_t \in Q$ always, convexity gives $\E[X_t] \in Q$, and downward closure gives $z_t \in Q$.
Crucially, if we maintain \emph{two} states $X_s^{(1)} \in P(\I_1)$ and $X_s^{(2)} \in P(\I_2)$ that both satisfy~\eqref{eq:overview_update} with the \emph{same} $\alpha$ and the \emph{same} candidate $F_s$, then $z_t \in P(\I_1) \cap P(\I_2) = P(\I_1 \cap \I_2)$ by Edmonds' theorem (Theorem~\ref{thm:edmonds_polytope}), even if the two states are correlated.

\subparagraph*{2. A centroid-based routing network for a graphic matroid.}
The problem therefore reduces to designing, for a single loopless multigraph $G = (V, E)$ with a reference spanning forest $T$, a sparse flow network $\N(T)$ with one input node $i_e$ per label $e \in E$ and a single sink $t$ such that:
\begin{enumerate}[(a)]
    \item every forest $I$ of $G$ is \emph{routable} in $\N(T)$ (there is an integral flow sending $1$ unit from each $i_e$, $e \in I$, to $t$), and
    \item given \emph{any} integral routing of a (possibly cyclic) set $F$ in $\N(T)$, we can sample a new spanning forest $T'$ satisfying
    \begin{equation} \label{eq:overview_tree_update}
        \E[\chi_{T'} \mid T, \text{routing}] \ge (1 - \alpha) \chi_T + \alpha \chi_F \qquad \text{with } \alpha = \Omega(1 / \log(2m)).
    \end{equation}
\end{enumerate}

Let us first see why the most naive routing relaxation fails.
A natural first attempt is to match each selected edge $e = uv \in F$ to a distinct tree edge $f(e)$ lying on its fundamental path $P_T(e)$ in $T$.
Every forest $I$ admits such an injective assignment (by Hall's marriage theorem and the basis exchange property of graphic matroids).
However, this assignment alone is far too weak: if $T$ is a path of length $L$ and $F$ consists of $L$ parallel copies of the edge joining the two endpoints of $T$, then all $L$ parallel edges can be matched to the $L$ distinct edges of $T$, even though $r_G(F) = 1$.
Since any spanning forest $T'$ can contain at most one edge of $F$, no distribution over spanning forests can satisfy $\E[\chi_{T'}] \ge (1 - \alpha)\chi_T + \alpha \chi_F$ unless $\alpha \le 1 / L$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw=black, fill=white, inner sep=1.6pt, minimum size=5pt},
    gate/.style={rectangle, draw=blue!70!black, fill=blue!6, rounded corners=2pt, minimum width=1.05cm, minimum height=0.52cm, font=\small},
    outnode/.style={rectangle, draw=green!50!black, fill=green!7, rounded corners=2pt, minimum width=0.8cm, minimum height=0.52cm, font=\small},
    lbl/.style={font=\small}
]
% Left panel: (a) Assigned edge on P_T(e)
\begin{scope}[xshift=0cm, yshift=0cm]
    \node[vtx, label=below:$u$] (u) at (0, 0) {};
    \node[vtx, label=below:$x$] (x) at (1.5, 0) {};
    \node[vtx, label=below:$p_R(x)$] (px) at (2.8, 0) {};
    \node[vtx, fill=black!15, label=below:$c$] (c) at (4.1, 0) {};
    \node[vtx, label=below:$v$] (v) at (5.4, 0) {};

    \draw[thick, dashed, black!65] (u) -- (x);
    \draw[very thick, green!50!black] (x) -- node[above=2pt, font=\small] {$f$} (px);
    \draw[thick, dashed, black!65] (px) -- (c);
    \draw[thick, dashed, black!65] (c) -- (v);

    \draw[very thick, red!75!black] (u) to[out=35, in=145] node[above=2pt, font=\small] {$e$} (v);

    \node[font=\small] at (2.7, -1.48) {(a) Assigned edge $f = x p_R(x)$ on $P_T(e)$};
\end{scope}

% Right panel: (b) Route through local gates and shared output
\begin{scope}[xshift=7.0cm, yshift=0cm]
    \node[lbl] (ie) at (0, 0) {$i_e$};
    \node[gate] (gu) at (1.35, 0) {$(R, u)$};
    \node[lbl] (dots) at (2.55, 0) {$\cdots$};
    \node[gate] (gx) at (3.75, 0) {$(R, x)$};
    \node[gate] (gpx) at (3.75, 1.35) {$(R, p_R(x))$};
    \node[outnode] (of) at (5.35, 0) {$o_f$};
    \node[lbl] (sink) at (6.5, 0) {$t$};

    \draw[->, thick] (ie) -- (gu);
    \draw[->, thick] (gu) -- (dots);
    \draw[->, thick] (dots) -- (gx);
    \draw[->, thick, green!50!black] (gx) -- (of);
    \draw[->, thick, green!50!black] (of) -- (sink);
    \draw[->, thick, black!60] (gx) -- node[right=2pt, font=\scriptsize] {continue} (gpx);

    \draw[decorate, decoration={brace, amplitude=4pt, mirror}, black!65]
        (0.8, -0.45) -- (4.3, -0.45) node[midway, below=4pt, font=\scriptsize] {local unit gates in $R$};
    \draw[decorate, decoration={brace, amplitude=4pt, mirror}, green!50!black]
        (4.92, -0.45) -- (5.78, -0.45) node[midway, below=4pt, font=\scriptsize] {shared};

    \node[font=\small] at (3.25, -1.48) {(b) A route in $\N(T)$ exiting at $f$};
\end{scope}
\end{tikzpicture}
\caption{Structure of the routing network $\N(T)$. Each box $(R, y)$ represents a unit-capacity \emph{gate} arc from an entry node to an exit node. To reach $o_f$, the flow from $i_e$ must pass through every local gate along the prefix from the starting endpoint $u$ up to and including $x$. Continuing upward toward the centroid $c$ uses that same gate $(R, x)$, forcing prefixes within a single region $R$ to be pairwise edge-disjoint.}
\label{fig:routing_gadget}
\end{figure}

To prevent this collapse while keeping the network sparse and preserving the routability of every forest, we impose \emph{local path-disjointness constraints via centroid decomposition}.
We recursively decompose each tree of $T$ by centroids: in a subtree (\emph{region}) $R$, we pick a centroid $c$ whose removal leaves components of size at most $|V(R)| / 2$, call those components and $\{c\}$ the \emph{branches} of $R$, and recurse on the nonsingleton components.
This hierarchy has at most $D = 1 + \lceil \log(2N) \rceil = O(\log m)$ levels (where $N = \Theta(m)$ is a global size bound).
Every edge $e = uv \in E$ is assigned to the unique region $R(e)$ where $u$ and $v$ first lie in different branches; its centroid $c$ necessarily lies on $P_T(e)$.
Locally rooting $R$ at $c$ (with parent pointer $p_R(x)$), we create a unit-capacity \emph{gate} arc for every pair $(R, x)$ with $x \in V(R) \setminus \{c\}$, and one shared unit-capacity \emph{output} arc $(o_f, t)$ for every tree edge $f \in T$.
As illustrated in Figure~\ref{fig:routing_gadget}, an input $i_e$ connects to the gate entry of each endpoint of $e$ other than $c$ in $R(e)$; from any gate exit $(R, x)$, flow may either exit to $o_f$ (where $f = x p_R(x)$) or continue upward to the parent gate $(R, p_R(x))$.

This simple construction simultaneously achieves three remarkable properties (proved in Section~\ref{sec:routing}):
\begin{itemize}
    \item \emph{Sparsity and linear-time decoding.} Because regions at each level are vertex-disjoint and there are $O(\log(2m))$ levels, $\N(T)$ is a DAG with $O(m \log(2m))$ vertices and arcs, and any integral unit routing decodes into disjoint paths in linear time.
    \item \emph{Every forest is routable.} To prove this via max-flow min-cut, we establish a general \emph{Cut Bound Lemma} (Lemma~\ref{lem:cut_bound}): for any cut separating the inputs of a label set $J$ from the sink without crossing any high-capacity connector, at least $r_G(J)$ gates and output arcs cross the cut.
    The proof constructs an auxiliary multigraph $H$ on $V$ by adding $f$ for each crossing output arc $(o_f, t)$ and adding the \emph{shortcut edge} $xc$ for each crossing gate $(R, x)$ (where $c$ is the centroid of $R$).
    Walking upward from either endpoint of $uv \in J$ toward $c$, every step either takes a crossing gate shortcut directly to $c$ or traverses a crossing parent edge in $H$, so $u$ and $v$ are connected in $H$.
    Hence $|E(H)| \ge r_G(J)$.
    Notice that this Cut Bound Lemma serves a dual purpose: later, in Section~\ref{sec:certificates}, it also yields our Nash-Williams dense subgraph certificate.
    \item \emph{Simultaneous exchanges in $O(\log m)$ classes.} Even with local gates, a routable set $F$ may still contain cycles (for example, a triangle on the leaves of a 4-vertex star can be routed cyclically onto the three spokes; see Example~\ref{ex:nonforest}).
    Nevertheless, because every routed edge in a region $R$ uses the same unit gate $(R, x)$ whether it stops at $f = x p_R(x)$ or continues toward $c$, the tree-path prefixes from the starting endpoints through $f(e)$ are pairwise edge-disjoint within $R$.
    We partition all routed edges $e \in F$ into $K = O(\log m)$ classes according to two pieces of information: the recursion level $\ell(e)$ of $R(e)$, and the direction $\sign(b(e) - a(e)) \in \{+1, -1\}$ between the starting branch index $a(e)$ and the other endpoint's branch index $b(e)$.
    Within a single class $C$, regions are vertex-disjoint; inside each region, processing edges in increasing (for $+1$) or decreasing (for $-1$) order of starting branch and decreasing depth of $f(e)$ guarantees that when $e$ is processed, no previously removed edge lies anywhere on $P_T(e)$.
    Hence $T_C = (T \setminus f(C)) \cup C$ is a valid spanning forest for \emph{every} class $C$.
    Summing over all $K$ classes gives $\sum_C \chi_{T_C} = K \chi_T + \chi_F - \chi_{f(F)}$, so choosing a uniformly random class $C$ directly satisfies~\eqref{eq:overview_tree_update} with $\alpha = 1 / K = \Omega(1 / \log(2m))$.
\end{itemize}

\subparagraph*{3. Weighted graphic matroid intersection.}
Given two graphs $G_1 = (V_1, E)$ and $G_2 = (V_2, E)$ with reference spanning forests $T_1, T_2$, how do we optimize over sets simultaneously routable on both sides?
As shown in Figure~\ref{fig:couplings}(a), we reverse all arcs of $\N(T_1)$ (calling its terminal $s$), keep $\N(T_2)$ in the forward direction (with terminal $t$), join each label $e$ by a single unit-capacity arc $(i_e^1, i_e^2)$ of cost $-w_e$, and close the network with a zero-cost return arc $(t, s)$ of capacity $N + 1$.
Apart from the return arc, this graph is acyclic, so every nonnegative integral circulation has cost $-w(F)$ for a label set $F$ simultaneously routable in $\N(T_1)$ and $\N(T_2)$ (together with a pair of integral unit routings of $F$ on the two sides), and conversely every simultaneously routable set $F$ admits such a circulation of cost $-w(F)$.
In each of $t = O(\log^2(2m))$ rounds, we compute one integral minimum-cost circulation (Theorem~\ref{thm:mincost_flow}), decode both routings, and independently apply a random exchange class to update $T_1$ and $T_2$.
Both updates use the same $\alpha = 1 / K$, so $z_t \in P(\I_1) \cap P(\I_2) = P(\I_1 \cap \I_2)$ by Edmonds' theorem.
After $t$ rounds, Lemma~\ref{lem:last_candidate} guarantees that the last candidate $F$ equals the unique optimal common forest with probability at least $1 - N^{-b}$.
We simply check in linear time whether $F$ is a forest in both $G_1$ and $G_2$; if so, $F$ is certified optimal even if isolation failed, and otherwise we repeat the trial.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    >=Stealth,
    net/.style={rectangle, draw=black!80, fill=gray!8, rounded corners=3pt, minimum width=1.65cm, minimum height=0.85cm, font=\small},
    vtx/.style={circle, draw=black, fill=white, inner sep=1.6pt, minimum size=5pt},
    lbl/.style={font=\small}
]
% (a) Intersection coupling
\begin{scope}[xshift=0cm, yshift=0cm]
    \node[lbl] (s1) at (0, 0) {$s$};
    \node[net] (n1) at (1.55, 0) {$\N(T_1)^{\rev}$};
    \node[vtx, label=below:$i_e^1$] (i1) at (3.0, 0) {};
    \node[vtx, label=below:$i_e^2$] (i2) at (4.4, 0) {};
    \node[net] (n2) at (5.85, 0) {$\N(T_2)$};
    \node[lbl] (t1) at (7.4, 0) {$t$};

    \draw[->, thick] (s1) -- (n1);
    \draw[->, thick] (n1) -- (i1);
    \draw[->, very thick, red!75!black] (i1) -- node[above=2pt, font=\small] {$-w_e$ (cap $1$)} (i2);
    \draw[->, thick] (i2) -- (n2);
    \draw[->, thick] (n2) -- (t1);

    \node[font=\small] at (3.7, -1.55) {(a) Intersection: each $e$ routes in both graphs};
\end{scope}

% (b) Split coupling
\begin{scope}[xshift=8.4cm, yshift=0cm]
    \node[lbl] (s2) at (0, 0) {$s$};
    \node[vtx, label={[yshift=-2pt]below left:$j_e$}] (je) at (1.35, 0) {};
    \node[net, fill=blue!6, draw=blue!70!black] (nu) at (4.15, 0.78) {$\N_u(T_L)$};
    \node[net, fill=green!7, draw=green!50!black] (nv) at (4.15, -0.78) {$\N_v(T_R)$};
    \node[lbl] (t2) at (6.2, 0) {$t$};

    \draw[->, thick] (s2) -- node[above=2pt, font=\small] {cap $1$} (je);
    \draw[->, very thick, red!75!black] (je) -- node[pos=0.52, above=2pt, sloped, font=\small] {$-w_{e, L}$} (nu.west);
    \draw[->, very thick, red!75!black] (je) -- node[pos=0.52, below=2pt, sloped, font=\small] {$-w_{e, R}$} (nv.west);
    \draw[->, thick] (nu.east) -- (t2);
    \draw[->, thick] (nv.east) -- (t2);

    \node[font=\small] at (3.1, -1.65) {(b) Split: each $e$ enters at most one group};
\end{scope}
\end{tikzpicture}
\caption{The two ways of coupling routing networks, illustrated for a single label $e$. Red arcs carry negative perturbed profits; all other arcs have cost zero, and the zero-cost return arc $(t, s)$ of capacity $N + 1$ is omitted. In (a), the central label arc has capacity $1$. In (b), the source arc $(s, j_e)$ has capacity $1$ while the two choice arcs have capacity $N + 1$.}
\label{fig:couplings}
\end{figure}

\subparagraph*{4. Forest packing and constructive arboricity without $k$-fold blowup.}
To pack $k$ edge-disjoint forests in a single graph $G = (V, E)$ in $m^{1+o(1)}$ time even when $k$ is large, we must overcome two obstacles:
(i) representing a union of $d$ forests in a network of size $O(m \log(2m))$ rather than $O(dm \log(2m))$, and
(ii) explicitly assigning each selected edge to one of the $k$ individual forest indices.

We solve obstacle (i) by \emph{capacity scaling and unbiased circulation halving}.
For any integer multiplicity $d \ge 1$ and spanning forest $T$, define $\N_d(T)$ identically to $\N(T)$ except that every gate and output arc receives capacity $d$ (while each input $i_e$ still accepts at most $1$ unit of flow).
Any union of $d$ edge-disjoint forests routes in $\N_d(T)$ by superposing $d$ unit routings, and we track the scaled state vector $d \chi_T \in d P(G)$.
Given an integral routing $g$ of a set $F$ in $\N_d(T)$, how do we sample an updated spanning forest $T'$?
We close $g$ into a circulation and apply a dyadic instance of binary-expansion and Euler-tour flow rounding~\cite{cohen1995approximate, kang2015flow}: in each halving pass, the arcs with odd flow form an Eulerian undirected subgraph; orienting its Euler tours gives a signed circulation $\delta \in \{-1, 0, +1\}^A$, and randomly replacing $g$ by $(g + \delta) / 2$ or $(g - \delta) / 2$ halves $g$ in expectation while preserving integrality.
Repeating this $\lceil \log d \rceil$ times with $p = 2^{\lceil \log d \rceil}$ reduces every gate and output load to at most $\lceil d / p \rceil = 1$, producing a valid unit routing of a random subset $Y \subseteq F$ with $\E[\chi_Y] = \chi_F / p$ and $\E[\chi_{f(Y)}] = g^{\out} / p$.
Finally, flipping an independent coin of probability $p / (2d) \in [1/2, 1)$ (implemented exactly via rejection sampling in fewer than $2$ expected draws) before applying a uniform exchange class yields
\begin{equation} \label{eq:overview_scaled_update}
    \E[d \chi_{T'} \mid T, g] = d \chi_T + \frac{d}{K} \cdot \frac{p}{2d} \cdot \frac{\chi_F - g^{\out}}{p} \ge \left(1 - \frac{1}{2K}\right) d \chi_T + \frac{1}{2K} \chi_F.
\end{equation}
Crucially, the extra $p / (2d)$ coin cancels the factor $p$ and makes the step size $\alpha = 1 / (2K)$ \emph{completely independent of $d$}, including when an odd budget is split into unequal halves $u = \lfloor d / 2 \rfloor$ and $v = \lceil d / 2 \rceil$.

We solve obstacle (ii) by \emph{recursive binary splitting}.
To partition a budget $d \ge 2$ into $u = \lfloor d / 2 \rfloor$ and $v = \lceil d / 2 \rceil$, we couple $\N_u(T_L)$ and $\N_v(T_R)$ in parallel as in Figure~\ref{fig:couplings}(b): each edge $e$ has a unit arc $(s, j_e)$ followed by two choice arcs going to $\N_u(T_L)$ and $\N_v(T_R)$.
We prove (Lemma~\ref{lem:split_polytope}) that the convex hull of legal splits $(A, B)$ ($A \cap B = \emptyset$, $A$ partitionable into $u$ forests, $B$ into $v$ forests) is precisely $\{(x, y) : x \in uP, y \in vP, x_e + y_e \le 1\}$.
Crucially, we perturb the $2|S|$ choices $(e, L)$ and $(e, R)$ \emph{independently}: a single perturbation shared by both choices of $e$ could leave two different splits of the same optimal edge set $A \cup B$ tied.
With independent perturbations, our fixed-length procedure $\Split(S, d, a)$ recovers the unique optimal legal split $(A, B)$ in $O(\log^2(2m))$ rounds with high probability.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    scale=0.92, transform shape,
    >=Stealth,
    req/.style={rectangle, draw=black!80, fill=blue!6, rounded corners=3pt, inner sep=4.5pt, font=\small},
    leaf/.style={rectangle, draw=green!50!black, fill=green!8, rounded corners=3pt, inner sep=4pt, font=\small}
]
    \node[req, fill=red!7, draw=red!70!black] (r) at (0, 0) {$(E, k)$ \scriptsize(given profits)};
    \node[req] (l1) at (-3.2, -1.25) {$(A, \lfloor k/2 \rfloor)$};
    \node[req] (r1) at (3.2, -1.25) {$(B, \lceil k/2 \rceil)$};
    \node[req] (l2a) at (-4.9, -2.5) {$(A_1, \lfloor u/2 \rfloor)$};
    \node[req] (l2b) at (-1.5, -2.5) {$(A_2, \lceil u/2 \rceil)$};
    \node[req] (r2a) at (1.5, -2.5) {$(B_1, \lfloor v/2 \rfloor)$};
    \node[req] (r2b) at (4.9, -2.5) {$(B_2, \lceil v/2 \rceil)$};
    \node[leaf] (lf1) at (-4.9, -3.65) {forests $1 \dots$};
    \node[leaf] (lf2) at (-1.5, -3.65) {$\dots$};
    \node[leaf] (lf3) at (1.5, -3.65) {$\dots$};
    \node[leaf] (lf4) at (4.9, -3.65) {$\dots k$};

    \draw[->, thick] (r) -- (l1);
    \draw[->, thick] (r) -- (r1);
    \draw[->, thick] (l1) -- (l2a);
    \draw[->, thick] (l1) -- (l2b);
    \draw[->, thick] (r1) -- (r2a);
    \draw[->, thick] (r1) -- (r2b);
    \draw[->, thick, dashed] (l2a) -- (lf1);
    \draw[->, thick, dashed] (l2b) -- (lf2);
    \draw[->, thick, dashed] (r2a) -- (lf3);
    \draw[->, thick, dashed] (r2b) -- (lf4);

    \node[font=\scriptsize, text=black!65, anchor=west] at (6.2, 0) {depth $0$: chooses $F = A \cup B$};
    \node[font=\scriptsize, text=black!65, anchor=west] at (6.2, -1.25) {depth $1$: unit profits, $\sum |S| \le m$};
    \node[font=\scriptsize, text=black!65, anchor=west] at (6.2, -2.5) {depth $2$: disjoint union circulation};
    \node[font=\scriptsize, text=black!65, anchor=west] at (6.2, -3.65) {leaves ($d=1$ or $|S| \le d$): verify};
\end{tikzpicture}
\caption{Recursive binary splitting for $k$-forest packing (Algorithm~\ref{alg:packing}). The root split determines the optimal subset $F = A \cup B$ to keep under the input profits; every subsequent depth processes all remaining requests in parallel using unit profits and a single disjoint-union circulation of total size $O(m \log(2m))$. Acyclicity is checked only at the leaves.}
\label{fig:split_tree}
\end{figure}

As illustrated in Figure~\ref{fig:split_tree}, the root call $\Split(E, k, a)$ with the input profits selects the optimal edge set $F = A \cup B$ to keep.
All subsequent depths run with \emph{unit} original profits (so every feasible subproblem must retain all of its passed-down edges).
Because the subproblems at any single depth partition disjoint subsets of $E$ of total size at most $m$, we combine all active split networks at that depth into a single disjoint-union circulation of total size $O(m \log(2m))$, and apply Lemma~\ref{lem:last_candidate} to their Cartesian product polytope, which also accounts for any joint tie-breaking by the flow solver.
After $O(\log(2k))$ depths, every remaining subproblem has $d = 1$ or $|S| \le d$, and we verify coverage and acyclicity of the $k$ output forests in linear time.
Once verified, the root relaxation upper bound certifies that the returned packing is optimal even if isolation failed at any depth.

To support \emph{arbitrary real costs} (accessed only by comparison) for minimum-cost maximum-cardinality $k$-forest packing, we sort the edges by nondecreasing cost $c(e_1) \le \cdots \le c(e_m)$ and assign small integer profits $a(e_i) = m + 1 - i$ following the rank-ordering integerization of Gabow and Westermann~\cite[Section~3]{gabow1992forests} and Zhou~\cite[Section~6.2.2]{zhou2026minimum}.
Because $a(X) = \sum_{j = 1}^m |X \cap \{e_1, \dots, e_j\}|$ and the $k$-fold forest union is a matroid, the greedy basis attains the maximum rank of every prefix simultaneously, so the unique maximum-$a$-profit independent set is precisely the minimum-cost greedy basis.
Real weights reduce to real costs by discarding negative-weight edges and negating.

\subparagraph*{5. Deterministic optimality certificates and extensions.}
Both main algorithms admit deterministic certificates directly from their final flows without repeating the randomized procedure:
\begin{itemize}
    \item \emph{Nash-Williams dense set (Theorem~\ref{thm:arboricity}).} In the root unit-profit split for budget $k$, removing the return arc turns the final circulation into a maximum $s$--$t$ flow of value $h$.
    A minimum $s$--$t$ cut found by residual reachability cannot cross any connector or choice arc (all of capacity $N + 1 > m$).
    Setting $J = \{e : j_e \text{ is on the source side}\}$, the Cut Bound Lemma in both branches yields $h = m - |J| + k r_G(J)$.
    Whenever $h < m$, we get $|J| > k r_G(J)$, so some connected component $U$ of $(V, J)$ satisfies $|U| \ge 2$ and $|E(G[U])| > k(|U| - 1)$.
    Binary search over $k \in [1, m]$ then proves Theorem~\ref{thm:arboricity}.
    \item \emph{Weight-splitting certificate (Theorem~\ref{thm:intersection}).} In the final circulation of Algorithm~\ref{alg:intersection}, merging $s$ and $t$ into a single terminal $o$, discarding the return arc, and restoring the original costs $-a_e$ preserves optimality of the flow.
    Taking integral shortest-path potentials $\pi$ in the residual graph with $\pi(o) = 0$ (computable via \emph{one} additional minimum-cost flow call from a super-source with unit demands) and setting $d_1(e) = \pi(i_e^1)$ and $d_2(e) = -\pi(i_e^2)$, reduced-cost optimality implies that $F$ maximizes $d_i^+ = \max\{0, d_i\}$ on side $i$ and that $a_1(e) = \min\{a_e, d_1^+(e)\}$, $a_2(e) = a_e - a_1(e)$ is an exact integer weight split~\cite{frank1981weighted} certifying optimality on both sides.
    \item \emph{Intersecting two graphic matroid unions (Corollary~\ref{cor:union_intersection}).} Replacing $\N(T_i)$ in Algorithm~\ref{alg:intersection} by the scaled network $\N_{k_i}(T_i)$ (while keeping unit capacity on the central label arcs) and updating both sides by the scaled update with $\alpha = 1/(2K)$ immediately optimizes over the intersection of a $k_1$-forest union in $G_1$ and a $k_2$-forest union in $G_2$, verified by two calls to Theorem~\ref{thm:packing}.
    Applying this to the underlying undirected graph and a $k$-indegree partition matroid gives the minimum-cost union of $k$ arc-disjoint spanning out-arborescences via Edmonds' matroid-intersection formulation~\cite{edmonds1973branchings, edmonds1975some}.
\end{itemize}

% ============================================================================
% recovery.tex
% ============================================================================
\section{Recovering an Optimum from a Sequence of Relaxations} \label{sec:recovery}

In this section, we establish the abstract framework used by all our optimization algorithms to recover an exact integral optimum directly from a sequence of flow relaxations.
We first prove the Last-Candidate Recovery Lemma (Lemma~\ref{lem:last_candidate}), then show how randomized state updates establish polytope membership for the exponential moving average $z_t$ (Lemma~\ref{lem:membership}), and finally combine this with the isolation lemma to derive our trial-length and success-probability guarantee (Lemma~\ref{lem:isolation_trial}).

\subsection{The last-candidate recovery lemma} \label{subsec:last_candidate}

Let $B$ be a finite ground set and let $\F \subseteq 2^B$ be a target feasible family containing the empty set ($\emptyset \in \F$).
Consider a $t$-round randomized algorithm whose round $s \in \{0, 1, \dots, t - 1\}$ outputs a candidate subset $F_s \subseteq B$ (typically obtained by solving an optimization relaxation that may depend on the entire history of previous rounds).
For a parameter $0 < \alpha \le 1$, we write $q = 1 - \alpha$.
We restate and prove Lemma~\ref{lem:last_candidate}.

\lastcandidate*

\begin{proof}
Because $\emptyset \in \F$ and $w(\emptyset) = 0$, we have $W = \max_{I \in \F} w(I) \ge 0$.
Note first that the weights in the definition~\eqref{eq:zt_membership} of $z_t$ form a geometric progression summing to
\begin{equation*}
    \alpha \sum_{s = 0}^{t - 1} q^{t - 1 - s} = \alpha \cdot \frac{1 - q^t}{1 - q} = 1 - q^t.
\end{equation*}
Since $w(F_s) \ge W$ in every realization of every round $s$, taking expectations gives $w^\top \E[\chi_{F_s}] = \E[w(F_s)] \ge W$, and therefore
\begin{equation*}
    w^\top z_t = \alpha \sum_{s = 0}^{t - 1} q^{t - 1 - s} \E[w(F_s)] \ge (1 - q^t) W.
\end{equation*}
On the other hand, because $z_t \in P(\F) = \conv\{\chi_I : I \in \F\}$ and $w(I) \le W$ for every $I \in \F$, we have $w^\top z_t \le W$.
Combining the two inequalities yields
\begin{equation} \label{eq:profit_gap}
    0 \le W - w^\top z_t \le q^t W.
\end{equation}

We now bound $\|z_t - \chi_{I^*}\|_1$ in two ways.
First, since $z_t \in P(\F)$, we may write $z_t$ as a convex combination of incidence vectors of feasible sets:
\begin{equation*}
    z_t = \sum_{I \in \F} \lambda_I \chi_I, \qquad \text{where } \lambda_I \ge 0 \text{ and } \sum_{I \in \F} \lambda_I = 1.
\end{equation*}
Because $w$ is integral and $I^*$ is the unique maximizer of $w$ in $\F$, every other feasible set $I \in \F \setminus \{I^*\}$ satisfies $W - w(I) \ge 1$.
Using~\eqref{eq:profit_gap}, we obtain
\begin{equation*}
    \sum_{I \in \F \setminus \{I^*\}} \lambda_I
    \le \sum_{I \in \F \setminus \{I^*\}} \lambda_I \bigl(W - w(I)\bigr)
    = W - w^\top z_t
    \le q^t W.
\end{equation*}
Writing $z_t - \chi_{I^*} = \sum_{I \in \F \setminus \{I^*\}} \lambda_I (\chi_I - \chi_{I^*})$ and applying the triangle inequality together with $\|\chi_I - \chi_{I^*}\|_1 = |I \triangle I^*| \le |B|$, it follows that
\begin{equation} \label{eq:l1_upper}
    \|z_t - \chi_{I^*}\|_1
    \le \sum_{I \in \F \setminus \{I^*\}} \lambda_I \|\chi_I - \chi_{I^*}\|_1
    \le |B| \sum_{I \in \F \setminus \{I^*\}} \lambda_I
    \le |B| q^t W.
\end{equation}

Second, we evaluate $\|z_t - \chi_{I^*}\|_1$ using the explicit representation~\eqref{eq:zt_membership}.
Observe that $z_t$ can be written as a convex combination in $[0, 1]^B$ by assigning the remaining probability mass $q^t$ to $\chi_\emptyset = 0$:
\begin{equation*}
    z_t = q^t \chi_\emptyset + \sum_{s = 0}^{t - 1} \alpha q^{t - 1 - s} \E[\chi_{F_s}].
\end{equation*}
Crucially, because $\chi_{I^*} \in \{0, 1\}^B$ is a binary vector, the $\ell_1$-distance to $\chi_{I^*}$,
\begin{equation*}
    x \longmapsto \|x - \chi_{I^*}\|_1 = \sum_{e \in I^*} (1 - x_e) + \sum_{e \in B \setminus I^*} x_e,
\end{equation*}
is an \emph{affine} function on the entire unit cube $[0, 1]^B$.
Applying this affine function to the convex combination above (and to each expectation $\E[\chi_{F_s}]$ over binary vectors $\chi_{F_s} \in \{0, 1\}^B$) gives
\begin{equation*}
    \|z_t - \chi_{I^*}\|_1
    = q^t \|\chi_\emptyset - \chi_{I^*}\|_1 + \sum_{s = 0}^{t - 1} \alpha q^{t - 1 - s} \E\bigl[\|\chi_{F_s} - \chi_{I^*}\|_1\bigr].
\end{equation*}
Every term on the right-hand side is nonnegative, and the last term ($s = t - 1$) has coefficient $\alpha q^0 = \alpha$.
Note that while the first representation of $z_t$ used only feasible sets in $\F$, this second representation may involve infeasible candidates $F_s \notin \F$, yet their nonnegative distances to $\chi_{I^*}$ cannot cancel.
Therefore,
\begin{equation} \label{eq:l1_lower}
    \alpha \Pr[F_{t - 1} \neq I^*]
    \le \alpha \E\bigl[|F_{t - 1} \triangle I^*|\bigr]
    = \alpha \E\bigl[\|\chi_{F_{t - 1}} - \chi_{I^*}\|_1\bigr]
    \le \|z_t - \chi_{I^*}\|_1.
\end{equation}
Combining~\eqref{eq:l1_upper} and~\eqref{eq:l1_lower} and dividing by $\alpha > 0$ yields $\Pr[F_{t - 1} \neq I^*] \le |B| q^t W / \alpha$.
\end{proof}

\subsection{Establishing polytope membership via randomized state updates} \label{subsec:membership}

To apply Lemma~\ref{lem:last_candidate}, we need to certify that $z_t \in P(\F)$ without ever explicitly computing $z_t$.
The next lemma shows that maintaining a random feasible state vector with a coordinatewise drift toward $\chi_{F_s}$ suffices.

\begin{lemma}[Polytope membership from randomized updates] \label{lem:membership}
Let $0 < \alpha \le 1$ and $q = 1 - \alpha$, and let $B' \subseteq B$ be a fixed subset (block) of coordinates.
Let $Q \subseteq \bR_{\ge 0}^{B'}$ be a convex, downward-closed polytope, and let $X_0, X_1, \dots, X_t$ be random vectors taking values in a finite subset of $Q$.
For each round $s \in \{0, 1, \dots, t - 1\}$, let $\cH_s$ denote the history of the algorithm up to and including the determination of $X_s$ and the candidate $F_s \subseteq B$, prior to sampling the update from $X_s$ to $X_{s + 1}$.
Suppose that for every $s \in \{0, 1, \dots, t - 1\}$,
\begin{equation} \label{eq:state_drift}
    \E[X_{s + 1} \mid \cH_s] \ge q X_s + \alpha (\chi_{F_s})|_{B'},
\end{equation}
where $(\chi_{F_s})|_{B'}$ denotes the restriction of $\chi_{F_s}$ to coordinates in $B'$.
Then the restriction $(z_t)|_{B'}$ of the vector $z_t$ in~\eqref{eq:zt_membership} belongs to $Q$.
\end{lemma}

\begin{proof}
Taking total expectations on both sides of~\eqref{eq:state_drift} gives, for every $s \in \{0, \dots, t - 1\}$,
\begin{equation*}
    \E[X_{s + 1}] \ge q \E[X_s] + \alpha \E\bigl[(\chi_{F_s})|_{B'}\bigr].
\end{equation*}
We claim by induction on $r \in \{0, 1, \dots, t\}$ that
\begin{equation*}
    \E[X_r] \ge q^r \E[X_0] + \alpha \sum_{s = 0}^{r - 1} q^{r - 1 - s} \E\bigl[(\chi_{F_s})|_{B'}\bigr].
\end{equation*}
The base case $r = 0$ is trivial (with the empty sum equal to $0$).
Assuming the inequality holds for $r$, we obtain for $r + 1$:
\begin{align*}
    \E[X_{r + 1}]
    &\ge q \E[X_r] + \alpha \E\bigl[(\chi_{F_r})|_{B'}\bigr] \\
    &\ge q^{r + 1} \E[X_0] + \alpha \sum_{s = 0}^{r - 1} q^{r - s} \E\bigl[(\chi_{F_s})|_{B'}\bigr] + \alpha \E\bigl[(\chi_{F_r})|_{B'}\bigr] \\
    &= q^{r + 1} \E[X_0] + \alpha \sum_{s = 0}^{r} q^{(r + 1) - 1 - s} \E\bigl[(\chi_{F_s})|_{B'}\bigr],
\end{align*}
completing the induction.
Setting $r = t$ and using $X_0 \ge 0$ (as $Q \subseteq \bR_{\ge 0}^{B'}$) and $(z_t)|_{B'} \ge 0$, we obtain
\begin{equation*}
    0 \le (z_t)|_{B'} \le q^t \E[X_0] + (z_t)|_{B'} \le \E[X_t].
\end{equation*}
Since $X_t$ takes values in a finite subset of the convex set $Q$, its expectation $\E[X_t]$ is a finite convex combination of points in $Q$, hence $\E[X_t] \in Q$.
Finally, because $Q$ is downward closed and $0 \le (z_t)|_{B'} \le \E[X_t]$, it follows that $(z_t)|_{B'} \in Q$.
\end{proof}

\begin{remark}[Simultaneous membership] \label{rem:simultaneous_membership}
A crucial feature of Lemma~\ref{lem:membership} is that if several state vectors $X_s^{(1)}, \dots, X_s^{(r)}$ (possibly on the same coordinates or on different blocks of coordinates) each satisfy~\eqref{eq:state_drift} with the \emph{same} step size $\alpha$ and the \emph{same} candidate sequence $F_s$, then $z_t$ belongs simultaneously to all of their corresponding polytopes, even if the state vectors are arbitrarily correlated.
In particular, for graphic matroid intersection ($B' = B$), maintaining two states in $P(\I_1)$ and $P(\I_2)$ with the same $\alpha$ yields $z_t \in P(\I_1) \cap P(\I_2) = P(\I_1 \cap \I_2)$.
We never need to compute or store $z_t$.
\end{remark}

\subsection{Weight isolation and trial length} \label{subsec:isolation}

Lemma~\ref{lem:last_candidate} requires that the optimal set $I^* \in \F$ be unique.
We ensure uniqueness by applying the isolation lemma of Mulmuley, Vazirani, and Vazirani~\cite{mulmuley1987matching} to the input profits before running a trial.

Let $N \ge \max\{2, |B|\}$ be a global size bound, and suppose the original integer profits $a_e$ ($e \in B$) are nonnegative and bounded by $N^{O(1)}$.
For a fixed positive integer parameter $b \ge 1$, let $R$ be the least power of two satisfying
\begin{equation} \label{eq:R_choice}
    R \ge 2 N^{b + 1}.
\end{equation}
Note that $R < 4 N^{b + 1}$ is polynomial in $N$.
Independently sample an integer $\xi_e$ uniformly at random from $\{1, \dots, R\}$ for each $e \in B$, and define the perturbed profits
\begin{equation} \label{eq:perturbation}
    w_e = (N R + 1) a_e + \xi_e \qquad \text{for every } e \in B.
\end{equation}
Given a step size $\alpha \in (0, 1]$ with $\alpha^{-1} = O(\log N)$ and an integral bound $U$ polynomial in $N$ satisfying $U \ge \max\{1, \sum_{e \in B} w_e\}$, we set the number of rounds in a trial to be
\begin{equation} \label{eq:trial_length}
    t = \left\lceil \alpha^{-1} \log\left(\frac{2 N^{b + 1} U}{\alpha}\right) \right\rceil.
\end{equation}
Observe that $t = O(\alpha^{-1} \log N) = O(\log^2 N)$ and that $t$ can be computed exactly using integer bit lengths (rounding up only strengthens the probability bound below).

\begin{lemma}[Isolation and trial success probability] \label{lem:isolation_trial}
Let $\F \subseteq 2^B$ with $\emptyset \in \F$, let $N \ge \max\{2, |B|\}$, and let $a \in \bZ_{\ge 0}^B$ with $\max_e a_e \le N^{O(1)}$.
Sample perturbed profits $w$ by~\eqref{eq:R_choice}--\eqref{eq:perturbation} and keep $w$ fixed throughout a $t$-round trial with $t$ given by~\eqref{eq:trial_length}.
Then:
\begin{enumerate}[(i)]
    \item \emph{(Preservation of strict comparisons.)} For all subsets $X, Y \subseteq B$, if $a(X) > a(Y)$ then $w(X) > w(Y)$. In particular, every maximizer of $w$ in $\F$ is also a maximizer of $a$ in $\F$.
    \item \emph{(Success probability.)} Suppose that for every fixed realization of $w$, the $t$-round algorithm uses fresh random coins (independent of $\xi$) to produce candidates $F_0, \dots, F_{t - 1} \subseteq B$ satisfying $w(F_s) \ge \max_{I \in \F} w(I)$ in every realization of every round, and satisfying~\eqref{eq:zt_membership} (where the expectation is over the algorithm's update coins given $w$).
    Then, with probability at least $1 - N^{-b}$, the perturbed profits $w$ have a unique maximizer $I^*$ in $\F$ and the last candidate satisfies $F_{t - 1} = I^*$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove~(i).
Take any $X, Y \subseteq B$ with $a(X) > a(Y)$.
Because $a$ is integral, $a(X) - a(Y) \ge 1$.
Since $1 \le \xi_e \le R$ for every $e \in B$ and $|B| \le N$, we have $|\xi(X) - \xi(Y)| \le |B| R \le N R$.
Hence
\begin{equation*}
    w(X) - w(Y) = (N R + 1)\bigl(a(X) - a(Y)\bigr) + \xi(X) - \xi(Y) \ge (N R + 1) - N R = 1 > 0.
\end{equation*}

We next prove~(ii).
Let $\mathcal{E}_{\mathrm{iso}}$ denote the event that $w$ has a unique maximizer in $\F$.
We first show by the isolation lemma~\cite{mulmuley1987matching} that
\begin{equation} \label{eq:iso_fail}
    \Pr[\neg \mathcal{E}_{\mathrm{iso}}] \le \frac{|B|}{R} \le \frac{N}{2 N^{b + 1}} = \frac{1}{2 N^b}.
\end{equation}
Indeed, if $\neg \mathcal{E}_{\mathrm{iso}}$ occurs, then there exist two distinct maximizers $I_1, I_2 \in \F$ of $w$, which must differ on at least one element $e \in I_1 \triangle I_2$.
For each $e \in B$, let $\mathcal{E}_e$ be the event that there exist two maximizers of $w$ in $\F$, one containing $e$ and one avoiding $e$.
Condition on all perturbations $\{\xi_{e'} : e' \neq e\}$, and define
\begin{equation*}
    M_0 = \max\{w(I) : I \in \F,\ e \notin I\}, \qquad
    M_1 = \max\{w(I) - \xi_e : I \in \F,\ e \in I\}
\end{equation*}
(with the convention $\max \emptyset = -\infty$).
Both $M_0$ and $M_1$ are completely determined by $\{\xi_{e'} : e' \neq e\}$.
If $\mathcal{E}_e$ occurs, then the best set containing $e$ must tie the best set avoiding $e$, which forces $M_1 + \xi_e = M_0$, i.e., $\xi_e = M_0 - M_1$.
Since $\xi_e$ is drawn uniformly from $\{1, \dots, R\}$ independently of $\{\xi_{e'} : e' \neq e\}$, we have $\Pr[\mathcal{E}_e] \le 1 / R$.
Taking a union bound over all $e \in B$ yields $\Pr[\neg \mathcal{E}_{\mathrm{iso}}] \le \sum_{e \in B} \Pr[\mathcal{E}_e] \le |B| / R$, establishing~\eqref{eq:iso_fail}.

Now condition on any fixed realization of $\xi$ (and hence of $w$) for which $\mathcal{E}_{\mathrm{iso}}$ holds, and let $I^* \in \F$ be the unique maximizer of $w$ in $\F$ with $W = w(I^*)$.
Because the conditioning fixes only the profits $w$, all update coins used during the $t$ rounds remain fresh and independent.
By assumption, the hypotheses of Lemma~\ref{lem:last_candidate} hold for this fixed $w$.
Using $q = 1 - \alpha \le e^{-\alpha}$, $W \le \sum_{e \in B} w_e \le U$, and the fact that $\log x = \ln x / \ln 2 > \ln x$ for all $x > 1$ (since $\ln 2 < 1$), we obtain from~\eqref{eq:trial_length} that
\begin{equation*}
    q^t \le e^{-\alpha t} \le \exp\!\left(-\log\!\left(\frac{2 N^{b + 1} U}{\alpha}\right)\right)
    < \exp\!\left(-\ln\!\left(\frac{2 N^{b + 1} U}{\alpha}\right)\right)
    = \frac{\alpha}{2 N^{b + 1} U}.
\end{equation*}
Applying Lemma~\ref{lem:last_candidate} conditioned on $w$ therefore gives
\begin{equation*}
    \Pr[F_{t - 1} \neq I^* \mid w]
    \le \frac{|B| q^t W}{\alpha}
    \le \frac{N U}{\alpha} \cdot \frac{\alpha}{2 N^{b + 1} U}
    = \frac{1}{2 N^b}.
\end{equation*}
Averaging over all $w \in \mathcal{E}_{\mathrm{iso}}$ and combining with~\eqref{eq:iso_fail}, the total probability of failure is at most
\begin{equation*}
    \Pr[\neg \mathcal{E}_{\mathrm{iso}}] + \Pr[\mathcal{E}_{\mathrm{iso}} \text{ and } F_{t - 1} \neq I^*]
    \le \frac{1}{2 N^b} + \frac{1}{2 N^b} = \frac{1}{N^b}. \qedhere
\end{equation*}
\end{proof}

\begin{remark}[Las Vegas optimality even when isolation fails] \label{rem:las_vegas_cert}
Whenever we can deterministically verify that the last candidate $F_{t - 1}$ is feasible ($F_{t - 1} \in \F$), it is automatically guaranteed to be optimal for the original profits $a$, even if isolation failed.
Indeed, the relaxation property guarantees $w(F_{t - 1}) \ge \max_{I \in \F} w(I)$, so no $I \in \F$ can satisfy $a(I) > a(F_{t - 1})$ by Lemma~\ref{lem:isolation_trial}(i).
In graphic matroid intersection (Section~\ref{sec:intersection}), we verify $F_{t - 1} \in \F$ immediately by two linear-time forest tests.
In $k$-forest packing (Section~\ref{sec:packing}), this verification is deferred until the recursive splitting procedure has produced all individual forests.
\end{remark}

% ============================================================================
% routing.tex
% ============================================================================
\section{A Centroid-Based Routing Network for Graphic Matroids} \label{sec:routing}

In this section, we construct the unit-capacity routing network $\N(T)$ for a single loopless undirected multigraph $G = (V, E)$ with respect to a reference spanning forest $T$.
We prove three core properties:
\begin{enumerate}[(1)]
    \item $\N(T)$ is acyclic, has $O(m \log(2m))$ vertices and arcs, and allows linear-time construction and routing decoding (Lemma~\ref{lem:network_size});
    \item every forest $I$ of $G$ is routable in $\N(T)$, deduced from a general Cut Bound Lemma (Lemma~\ref{lem:cut_bound}, Corollary~\ref{cor:forest_routable}); and
    \item any integral routing of a (possibly cyclic) set $F$ partitions into $K = O(\log(2N))$ classes whose members exchange simultaneously into $T$ while preserving acyclicity (Lemma~\ref{lem:simultaneous_exchange}, Corollary~\ref{cor:unit_update}).
\end{enumerate}
A scaled version $\N_d(T)$ of this network will be developed in Section~\ref{sec:packing} for packing $k$ forests.

\subsection{Construction of the routing network} \label{subsec:routing_construction}

Let $G = (V, E)$ be a loopless undirected multigraph with $m = |E| \ge 1$ edge labels and no isolated vertices (so $|V| \le 2m$), and let $N \ge \max\{2, m\}$ be a global size bound.
Fix a spanning forest $T$ of $G$ containing one spanning tree per connected component of $G$.
For each edge $e = uv \in E$, recall that $P_T(e) \subseteq T$ denotes the unique $u$--$v$ path in $T$.

\subparagraph*{Centroid decomposition.}
We recursively decompose each connected component (tree) of $T$ by centroids as follows.
A \emph{region} $R$ is a connected subtree of $T$ arising at some level of the recursion; the initial regions at level $0$ are the connected components of $T$ having at least two vertices.
For any region $R$ with $|V(R)| \ge 2$, choose a \emph{centroid} vertex $c \in V(R)$ whose deletion splits $R$ into connected components each having at most $|V(R)| / 2$ vertices.
(Every tree admits such a centroid, computable in $O(|V(R)|)$ time via subtree sizes.)
We call the connected components of $R - c$ together with the singleton $\{c\}$ the \emph{branches} of $R$.
We assign these branches arbitrary distinct positive integer indices (say $1, 2, \dots$), and recursively decompose each nonsingleton branch (i.e., each component of $R - c$ with at least two vertices) at the next level.

Because every recursive call at level $\ell$ operates on a subtree of size at most $|V| / 2^\ell \le 2N / 2^\ell$, any region $R$ with $|V(R)| \ge 2$ satisfies $2 \le 2N / 2^\ell$, i.e., $\ell \le \lfloor \log N \rfloor$.
Therefore, the total number of recursion levels containing nonsingleton regions is at most
\begin{equation} \label{eq:D_bound}
    D := 1 + \lceil \log(2N) \rceil.
\end{equation}

\subparagraph*{Assigning labels to regions.}
Take any edge label $e = uv \in E$.
Since $G$ is loopless ($u \neq v$) and $T$ spans each connected component of $G$, $u$ and $v$ lie in the same level-$0$ region.
Descending the recursion, whenever $u$ and $v$ fall into the same branch of a region $R$, that branch contains at least two vertices ($u$ and $v$) and is therefore a nonsingleton component of $R - c$ on which the decomposition recurses.
Since region sizes halve at every level, there is a unique region $R(e)$ in which $u$ and $v$ first belong to different branches.
Let $\ell(e) \in \{0, \dots, D - 1\}$ denote the level of $R(e)$, and let $c$ be its centroid.
Because $R(e)$ is a connected subtree of $T$ containing both $u$ and $v$, the fundamental path $P_T(e)$ lies entirely inside $R(e)$; and because every branch other than $\{c\}$ is a connected component of $R(e) - c$, the centroid $c$ necessarily lies on $P_T(e)$.

For each region $R$ with centroid $c$, we locally root the tree $R$ at $c$, and for every vertex $x \in V(R) \setminus \{c\}$, we let $p_R(x)$ denote the parent of $x$ in this rooted tree.

\subparagraph*{The network $\N(T)$.}
We now define the directed flow network $\N(T)$ (illustrated in Figure~\ref{fig:routing_gadget}):
\begin{itemize}
    \item \emph{Nodes:}
    \begin{enumerate}[(1)]
        \item a single global sink node $t$;
        \item a global \emph{output node} $o_f$ for each tree edge $f \in T$;
        \item an \emph{input node} $i_e$ for each edge label $e \in E$; and
        \item for each region $R$ with centroid $c$ and each vertex $x \in V(R) \setminus \{c\}$, a pair of nodes $(R, x)^{\innode}$ (gate entry) and $(R, x)^{\out}$ (gate exit).
    \end{enumerate}
    \item \emph{Arcs and capacities:}
    \begin{enumerate}[(1)]
        \item \emph{Output arcs:} for each $f \in T$, add an arc $(o_f, t)$ of capacity $1$.
        \item \emph{Gates:} for each region $R$ and each $x \in V(R) \setminus \{c\}$, add an arc $\bigl((R, x)^{\innode}, (R, x)^{\out}\bigr)$ of capacity $1$.
        \item \emph{Input connectors:} for each label $e = uv \in E$ assigned to region $R = R(e)$ with centroid $c$, add an arc $\bigl(i_e, (R, w)^{\innode}\bigr)$ of capacity $N + 1$ for each endpoint $w \in \{u, v\} \setminus \{c\}$.
        \item \emph{Gate connectors:} for each region $R$ and each $x \in V(R) \setminus \{c\}$, let $f = x p_R(x) \in T$ be the parent tree edge of $x$ in $R$.
        Add a connector arc $\bigl((R, x)^{\out}, o_f\bigr)$ of capacity $N + 1$.
        Moreover, if $p_R(x) \neq c$, add a second connector arc $\bigl((R, x)^{\out}, (R, p_R(x))^{\innode}\bigr)$ of capacity $N + 1$.
    \end{enumerate}
\end{itemize}
All arcs in items~(3) and~(4) are collectively called \emph{connectors}.

\begin{definition}[Routable set and unit routing] \label{def:routable}
A label subset $F \subseteq E$ is \emph{routable} in $\N(T)$ if there exists a nonnegative integral flow in $\N(T)$ that sends $1$ unit of flow out of $i_e$ for each $e \in F$, sends $0$ out of $i_e$ for each $e \in E \setminus F$, satisfies flow conservation at all intermediate nodes, and delivers $|F|$ units into the sink $t$.
We call such a flow an \emph{integral unit routing} of $F$ in $\N(T)$.
\end{definition}

Before analyzing the size and cut properties of $\N(T)$, we record two immediate structural consequences of the unit-capacity gate construction.

\begin{observation}[Injective outputs and prefix disjointness] \label{obs:prefix_disjoint}
In any integral unit routing of $F \subseteq E$ in $\N(T)$, the flow decomposes uniquely into $|F|$ directed paths, one from each $i_e$ ($e \in F$) to $t$, with the following properties:
\begin{enumerate}[(i)]
    \item Each $e = uv \in F$ chooses a starting endpoint $u(e) \in \{u, v\} \setminus \{c\}$ in $R = R(e)$ and exits at a unique tree edge $f(e) = x p_R(x)$ lying on the path from $u(e)$ to $c$ in $R$ (and hence on $P_T(e)$).
    \item The assignment $f : F \to T$ is injective, because every shared output arc $(o_f, t)$ has capacity $1$.
    \item Within any single region $R$, the tree paths from $u(e)$ up to and including $f(e)$ over all $e \in F$ with $R(e) = R$ are pairwise edge-disjoint.
\end{enumerate}
\end{observation}

\begin{proof}
Because every gate entry $(R, y)^{\innode}$ has only a single outgoing arc---the unit-capacity gate to $(R, y)^{\out}$---at most one unit of flow can traverse any gate, and similarly at most one unit can traverse any output arc $(o_f, t)$.
Since $\N(T)$ is acyclic (proved in Lemma~\ref{lem:network_size} below) and the flow is integral, each unit leaving $i_e$ ($e \in F$) follows a unique path $i_e \to (R, x_0)^{\innode} \to (R, x_0)^{\out} \to \cdots \to (R, x_r)^{\innode} \to (R, x_r)^{\out} \to o_f \to t$, where $x_0 = u(e) \in \{u, v\} \setminus \{c\}$, $x_{j + 1} = p_R(x_j)$ for $0 \le j < r$, and $f = f(e) = x_r p_R(x_r)$.
No two paths can share a gate or an output arc.
In particular, $f$ is injective, and for every tree edge $y p_R(y)$ on the prefix of $P_T(e)$ from $u(e)$ through $f(e)$, the route of $e$ traverses the gate $(R, y)$ (whether it exits at $y p_R(y)$ or continues upward to $p_R(y)$).
Hence no two labels assigned to the same region $R$ can have overlapping prefixes.
\end{proof}

Note that gates for a given tree edge $f \in T$ at \emph{different} recursion levels are distinct, whereas the global output node $o_f$ and output arc $(o_f, t)$ are shared across all levels.

\begin{observation}[Identity assignment for selected tree edges] \label{obs:tree_edge_identity}
In any integral unit routing of $F \subseteq E$ in $\N(T)$, every selected tree edge $e \in F \cap T$ must be assigned to itself, i.e., $f(e) = e$.
\end{observation}

\begin{proof}
Let $e = uv \in F \cap T$.
Because $u$ and $v$ are adjacent in $T$, deleting any vertex other than $u$ or $v$ leaves $u$ and $v$ in the same connected component.
Hence in the unique region $R = R(e)$ where $u$ and $v$ first fall into different branches, one endpoint---say $v$---must be the centroid $c$ of $R$, and the other endpoint $u$ is a child of $c$ in the locally rooted tree $R$, so $p_R(u) = c$.
Therefore, $i_e$ has only a single outgoing connector $\bigl(i_e, (R, u)^{\innode}\bigr)$, and $(R, u)^{\out}$ has no upward gate connector (since $p_R(u) = c$), leaving only the connector to $o_f$ for $f = u p_R(u) = uc = e$.
Thus any route from $i_e$ to $t$ must exit at $f(e) = e$.
\end{proof}

We now verify the size, acyclicity, construction time, and decoding time of $\N(T)$.

\begin{lemma}[Size, construction, and decoding] \label{lem:network_size}
On a loopless graph $G = (V, E)$ without isolated vertices ($|V| \le 2m$), the network $\N(T)$ is acyclic, has $O(m \log(2m))$ vertices and arcs, and can be constructed in $O(m \log(2m))$ time.
Furthermore, any integral unit routing of $F \subseteq E$ in $\N(T)$ can be decoded (yielding $u(e)$ and $f(e)$ for every $e \in F$) in linear time in the network size.
\end{lemma}

\begin{proof}
\emph{Acyclicity.}
Every arc leaving an input node enters a gate entry; every gate moves from $(R, x)^{\innode}$ to $(R, x)^{\out}$; every gate connector either advances from $(R, x)^{\out}$ to $(R, p_R(x))^{\innode}$ (strictly decreasing the distance to the local root $c$ in $R$) or moves to an output node $o_f$; and every output arc goes directly to the sink $t$, which has outdegree zero.
Thus $\N(T)$ contains no directed cycles.

\emph{Size and construction time.}
At any fixed recursion level $\ell$, the regions are pairwise vertex-disjoint subtrees of $T$, so their total number of vertices is at most $|V| \le 2m$.
Because we recurse only on nonsingleton components whose sizes halve at every level, the actual number of levels is at most $1 + \lfloor \log(2m) \rfloor = O(\log(2m))$.
Across all levels, there are at most $O(|V| \log(2m)) = O(m \log(2m))$ pairs $(R, x)$, contributing $O(m \log(2m))$ gate nodes, gate arcs, and gate connectors.
Adding $m$ input nodes, at most $2m$ input connectors, $|T| < |V| \le 2m$ output nodes and output arcs, and the sink $t$ gives $O(m \log(2m))$ vertices and arcs in total.

To construct $\N(T)$ in $O(m \log(2m))$ time, we process the centroid decomposition level by level.
In a region $R$, one linear-time DFS computes subtree sizes and identifies a centroid $c$ in $O(|V(R)|)$ time; a second scan rooted at $c$ records branch indices and parent pointers $p_R(x)$, and creates the local gates and gate connectors.
Simultaneously, for each label $e = uv$ currently passed to $R$, we compare the branch indices of $u$ and $v$ in $O(1)$ time: if they differ, we assign $e$ to $R$ and create its input connectors; if they agree, we pass $e$ down to the unique child branch containing both $u$ and $v$.
Thus each level processes every vertex and label at most once in $O(m)$ time, and building only the actual levels of the decomposition takes $O(m \log(2m))$ total time.

\emph{Linear-time decoding.}
Given an integral unit routing of $F$, for each $e \in F$ we follow the unique outgoing arc carrying flow $1$ starting from $i_e$ until reaching an output node $o_f$ and then $t$, recording the first gate's vertex as $u(e)$ and $f$ as $f(e)$.
As noted in Observation~\ref{obs:prefix_disjoint}, every gate and output arc carries at most $1$ unit of flow, so no two paths share any gate or output node.
Hence each arc of $\N(T)$ is inspected at most once across all paths (after scanning the outgoing arcs of each visited gate exit, of which there are at most two, and the at most two outgoing connectors of each $i_e$), taking linear time in the size of $\N(T)$.
\end{proof}

\subsection{Cut bound and routability of every forest} \label{subsec:cut_bound}

We now show that every forest of $G$ is routable in $\N(T)$.
We establish this via a more general lower bound on cuts in $\N(T)$, which will also play a central role when extracting Nash-Williams dense subgraph certificates in Section~\ref{sec:certificates}.

\begin{lemma}[Cut bound] \label{lem:cut_bound}
Let $J \subseteq E$ be any set of edge labels, and consider a partition $(S_{\near}, S_{\far})$ of the vertex set of $\N(T)$ such that the sink $t$ lies in $S_{\far}$ and the input node $i_e$ lies in $S_{\near}$ for every $e \in J$.
If no connector arc goes from $S_{\near}$ to $S_{\far}$, then at least $r_G(J)$ gates and output arcs in total go from $S_{\near}$ to $S_{\far}$.
\end{lemma}

\begin{proof}
Construct an auxiliary undirected multigraph $H$ on the same vertex set $V$ as $G$ as follows:
\begin{itemize}
    \item For every output arc $(o_f, t)$ crossing from $S_{\near}$ to $S_{\far}$ (i.e., with $o_f \in S_{\near}$), add the tree edge $f$ to $H$.
    \item For every gate $\bigl((R, x)^{\innode}, (R, x)^{\out}\bigr)$ crossing from $S_{\near}$ to $S_{\far}$ (i.e., with $(R, x)^{\innode} \in S_{\near}$ and $(R, x)^{\out} \in S_{\far}$), add the \emph{shortcut edge} $xc$ to $H$, where $c$ is the centroid of $R$.
\end{itemize}
Each edge of $H$ corresponds bijectively to one crossing output arc or one crossing gate, so $|E(H)|$ equals the number of gates and output arcs crossing from $S_{\near}$ to $S_{\far}$.

We claim that for every label $e = uv \in J$, its endpoints $u$ and $v$ lie in the same connected component of $H$.
Fix $e = uv \in J$, and let $R = R(e)$ be the region assigned to $e$, with centroid $c$.
We show that $u$ is connected to $c$ in $H$; by symmetry, $v$ is also connected to $c$ in $H$, and hence $u$ and $v$ are connected in $H$.

If $u = c$, the claim is immediate.
Otherwise, $u \neq c$, so the input connector $\bigl(i_e, (R, u)^{\innode}\bigr)$ exists in $\N(T)$.
Since $i_e \in S_{\near}$ and no connector crosses from $S_{\near}$ to $S_{\far}$, we have $(R, u)^{\innode} \in S_{\near}$.
We now walk upward from $x = u$ toward $c$ in the locally rooted tree $R$, maintaining the invariant that $(R, x)^{\innode} \in S_{\near}$ and $u$ is connected to $x$ in $H$:
\begin{itemize}
    \item \emph{Case 1: $(R, x)^{\out} \in S_{\far}$.}
    Then the gate $\bigl((R, x)^{\innode}, (R, x)^{\out}\bigr)$ crosses from $S_{\near}$ to $S_{\far}$, so the shortcut edge $xc$ belongs to $H$.
    This directly connects $x$ (and hence $u$) to $c$ in $H$, and we stop.
    \item \emph{Case 2: $(R, x)^{\out} \in S_{\near}$.}
    Let $f = x p_R(x) \in T$.
    Since the gate connector $\bigl((R, x)^{\out}, o_f\bigr)$ cannot cross the cut, we have $o_f \in S_{\near}$.
    Because $t \in S_{\far}$, the output arc $(o_f, t)$ crosses from $S_{\near}$ to $S_{\far}$, so the tree edge $f = x p_R(x)$ belongs to $H$.
    Thus $u$ is connected to $p_R(x)$ in $H$.
    If $p_R(x) = c$, we have reached $c$ and stop.
    Otherwise, $p_R(x) \neq c$, so the upward gate connector $\bigl((R, x)^{\out}, (R, p_R(x))^{\innode}\bigr)$ exists in $\N(T)$ and cannot cross the cut, giving $(R, p_R(x))^{\innode} \in S_{\near}$.
    We then repeat the step with $x \leftarrow p_R(x)$, which is strictly closer to $c$ in $R$.
\end{itemize}
Because $R$ is finite, this upward walk terminates and connects $u$ to $c$ in $H$.

Since $u$ and $v$ are connected in $H$ for every $uv \in J$, every connected component of $(V, J)$ is contained inside a connected component of $H = (V, E(H))$.
Consequently, $\cc(H) \le \cc(V, J)$, and interpreting graphic rank on the common vertex set $V$ gives
\begin{equation*}
    |E(H)| \ge r_H\bigl(E(H)\bigr) = |V| - \cc(H) \ge |V| - \cc(V, J) = r_G(J).
\end{equation*}
Since $|E(H)|$ counts the crossing gates and output arcs, the lemma follows.
\end{proof}

\begin{corollary}[Every forest is routable] \label{cor:forest_routable}
Every forest $I$ of $G$ is routable in $\N(T)$.
\end{corollary}

\begin{proof}
Augment $\N(T)$ with a fresh source node $s$ and a unit-capacity arc $(s, i_e)$ for each $e \in I$.
Consider any $s$--$t$ cut $(S_{\near}, S_{\far})$ with $s \in S_{\near}$ and $t \in S_{\far}$.
If any connector arc crosses from $S_{\near}$ to $S_{\far}$, then the cut capacity is at least $N + 1 > m \ge |I|$.
Otherwise, let $J = \{e \in I : i_e \in S_{\near}\}$.
The $|I| - |J|$ unit arcs $(s, i_e)$ for $e \in I \setminus J$ cross from $S_{\near}$ to $S_{\far}$, and Lemma~\ref{lem:cut_bound} guarantees that at least $r_G(J)$ unit-capacity gates and output arcs also cross.
Because $J \subseteq I$ is a forest, $r_G(J) = |J|$, so the total capacity of the cut is at least $(|I| - |J|) + |J| = |I|$.
By the max-flow min-cut theorem and integrality of capacities, there exists an integral $s$--$t$ flow of value $|I|$.
Removing $s$ yields an integral unit routing of $I$ in $\N(T)$.
\end{proof}

It is important to note that the converse of Corollary~\ref{cor:forest_routable} does \emph{not} hold: $\N(T)$ is genuinely a relaxation, and a routable set $F$ may contain cycles even on four vertices.

\begin{example}[A dependent set that routes in $\N(T)$] \label{ex:nonforest}
Let $T$ be a $4$-vertex star with center $c$ and leaves $x_1, x_2, x_3$, and let $F$ be the triangle $\{x_1 x_2, x_2 x_3, x_3 x_1\}$ on the leaves (see Figure~\ref{fig:star_triangle}).
In the centroid decomposition of $T$, the center $c$ is the centroid at level $0$, and each edge $e_j = x_j x_{j+1}$ (indices modulo $3$) is assigned to this level-$0$ region.
Routing each triangle edge $e_j$ from its starting leaf $x_j$ through the local gate $(R, x_j)$ directly to the spoke output $o_{c x_j}$ uses three distinct gates and three distinct outputs.
Thus the cycle $F$ is routable in $\N(T)$, even though $r_G(F) = 2 < 3 = |F|$.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw=black, fill=white, inner sep=1.7pt, minimum size=5.5pt},
    lbl/.style={font=\small}
]
    \node[vtx, fill=black!15, label=below:$c$] (c) at (0, 0) {};
    \node[vtx, label=above:$x_1$] (x1) at (90:1.75) {};
    \node[vtx, label=below left:$x_2$] (x2) at (210:1.75) {};
    \node[vtx, label=below right:$x_3$] (x3) at (330:1.75) {};

    \draw[very thick, green!50!black] (c) -- node[pos=0.42, right=2pt, font=\scriptsize] {$f_1$} (x1);
    \draw[very thick, green!50!black] (c) -- node[pos=0.48, below right=0pt, font=\scriptsize] {$f_2$} (x2);
    \draw[very thick, green!50!black] (c) -- node[pos=0.48, below left=0pt, font=\scriptsize] {$f_3$} (x3);

    \draw[very thick, red!75!black, ->] (x1) -- node[above left=-1pt, font=\small] {$e_1$} (x2);
    \draw[very thick, red!75!black, ->] (x2) -- node[below=1pt, font=\small] {$e_2$} (x3);
    \draw[very thick, red!75!black, ->] (x3) -- node[above right=-1pt, font=\small] {$e_3$} (x1);
\end{tikzpicture}
\caption{Illustration of Example~\ref{ex:nonforest}. Green edges form the spanning star $T$ centered at centroid $c$; red edges form a cycle $F = \{e_1, e_2, e_3\}$ on the leaves. Directing the triangle cyclically routes each $e_j$ from its tail $x_j$ to the distinct spoke $f_j = c x_j$ using distinct local gates, showing that $\N(T)$ can route dependent sets.}
\label{fig:star_triangle}
\end{figure}

\subsection{Simultaneous exchanges and randomized forest updates} \label{subsec:simultaneous_exchanges}

Despite Example~\ref{ex:nonforest}, local gates are strong enough to guarantee that any integral routing of $F$ can be decomposed into $O(\log(2N))$ classes, each of which can be exchanged simultaneously into $T$ to produce a valid spanning forest.

Fix any integral unit routing of $F \subseteq E$ in $\N(T)$.
For each label $e \in F$, write $e = uv$ where $u = u(e)$ is its starting endpoint in $R(e)$ and $v$ is its other endpoint.
Let $\ell(e) \in \{0, \dots, D - 1\}$ be the recursion level of $R(e)$, and let $a(e), b(e)$ be the branch indices of $u$ and $v$ in $R(e)$, respectively.
Because $u$ and $v$ lie in different branches of $R(e)$, we have $a(e) \neq b(e)$, so $\sign(b(e) - a(e)) \in \{+1, -1\}$.
We assign each $e \in F$ to the \emph{exchange class}
\begin{equation*}
    \bigl(\ell(e),\; \sign(b(e) - a(e))\bigr).
\end{equation*}
There are at most $2D$ nonempty classes.
Let $K$ be the least power of two satisfying
\begin{equation} \label{eq:K_choice}
    K \ge 2D = 2\bigl(1 + \lceil \log(2N) \rceil\bigr),
\end{equation}
and pad the collection with empty classes so that we always have exactly $K = O(\log(2N))$ classes throughout the algorithm.
For any class $C \subseteq F$, write $f(C) = \{f(e) : e \in C\} \subseteq T$.

\begin{lemma}[Simultaneous exchanges] \label{lem:simultaneous_exchange}
For every exchange class $C \subseteq F$, the edge set
\begin{equation*}
    T_C = (T \setminus f(C)) \cup C
\end{equation*}
is a spanning forest of $G$.
\end{lemma}

\begin{proof}
Fix a nonempty class $C$ with level $\ell$ and sign $\sigma \in \{+1, -1\}$.
All regions at level $\ell$ are pairwise vertex-disjoint subtrees of $T$, and for every label $e \in C$ assigned to a region $R$ at level $\ell$, the fundamental path $P_T(e)$ lies entirely within $R$ (and hence so does $f(e)$).
Thus the exchanges occurring inside distinct regions at level $\ell$ operate on disjoint subtrees of $T$ and can be carried out independently.

Fix one region $R$ at level $\ell$ with centroid $c$, rooted locally at $c$, and let $C_R = \{e \in C : R(e) = R\}$.
For every tree edge $f = x p_R(x)$ of $R$, its child endpoint $x \neq c$ belongs to a unique branch (connected component of $R - c$); we regard $f$ as belonging to that branch, and define the \emph{depth} of $f$ to be the tree distance in $R$ from $c$ to its child endpoint $x$.

Order the labels of $C_R$ as $e_1, e_2, \dots, e_r$ according to the following rule:
\begin{itemize}
    \item If $\sigma = +1$, order starting branches $a(e)$ in \emph{increasing} order; if $\sigma = -1$, order starting branches $a(e)$ in \emph{decreasing} order.
    \item Within each starting branch, order labels in \emph{decreasing} order of the depth of $f(e)$ (breaking ties arbitrarily).
\end{itemize}
Starting from $T^{(0)} = T$, perform the single-edge exchanges sequentially: for $j = 1, \dots, r$, set
\begin{equation*}
    T^{(j)} = \bigl(T^{(j - 1)} \setminus \{f(e_j)\}\bigr) \cup \{e_j\}.
\end{equation*}

We claim that when $e_j = u_j v_j$ (with starting endpoint $u_j$) is processed, \emph{no earlier assigned edge $f(e_i)$ ($i < j$) lies on the original fundamental path $P_T(e_j)$}.
Split $P_T(e_j)$ into three edge-disjoint parts and examine each part in turn:
\begin{enumerate}[(1)]
    \item \emph{The prefix from $u_j$ up to and including $f(e_j)$.}
    By Observation~\ref{obs:prefix_disjoint}(iii), the prefixes from starting endpoints through assigned edges are pairwise edge-disjoint within region $R$.
    In particular, for every $i \neq j$, the edge $f(e_i)$ lies on the prefix of $e_i$ and therefore cannot lie on the prefix of $e_j$.
    \item \emph{The remainder of the path from $f(e_j)$ upward to the centroid $c$.}
    Every tree edge $f'$ on this subpath belongs to the same branch $a(e_j)$ as $u_j$ and has strictly smaller depth than $f(e_j)$.
    If $f(e_i) = f'$ for some $e_i \in C_R$, then $u_i$ must also belong to branch $a(e_j)$ (since the route from $u_i$ to $f(e_i)$ stays within a single branch of $R - c$), so $a(e_i) = a(e_j)$.
    By our decreasing-depth ordering within a starting branch, $e_i$ must be processed \emph{after} $e_j$, so $i > j$.
    \item \emph{The subpath from the centroid $c$ to $v_j$ (empty if $v_j = c$).}
    Every tree edge $f'$ on this subpath belongs to branch $b(e_j)$.
    If $f(e_i) = f'$ for some $e_i \in C_R$, then $a(e_i) = b(e_j)$.
    When $\sigma = +1$, we have $b(e_j) > a(e_j)$, so $a(e_i) > a(e_j)$ and $e_i$ is processed \emph{after} $e_j$ (increasing branch order).
    When $\sigma = -1$, we have $b(e_j) < a(e_j)$, so $a(e_i) < a(e_j)$ and $e_i$ is again processed \emph{after} $e_j$ (decreasing branch order).
    Hence $i > j$.
\end{enumerate}

Thus, for every $j \in \{1, \dots, r\}$, the entire original path $P_T(e_j)$ remains intact inside $T^{(j - 1)}$.
If $e_j \in T$, then $f(e_j) = e_j$ by Observation~\ref{obs:tree_edge_identity}, so step~$j$ leaves $T^{(j - 1)}$ unchanged.
If $e_j \notin T$, then since the labels $e_1, \dots, e_r \in C_R$ are distinct, $e_j \notin T^{(j - 1)}$; deleting $f(e_j) \in P_T(e_j)$ from the spanning forest $T^{(j - 1)}$ separates $u_j$ from $v_j$ within its connected component, and inserting $e_j = u_j v_j$ reconnects them.
Hence $T^{(j)}$ remains a spanning forest of $G$ at every step.

Finally, we verify that the resulting spanning forest $T^{(r)}$ (after doing this across all regions of class $C$) equals $(T \setminus f(C)) \cup C$.
Could an edge $e_i$ added at step $i$ ever be deleted at a later step $j > i$, i.e., could $e_i = f(e_j)$?
Because $f(e_j) \in T$, this would imply $e_i \in C \cap T$, whence $f(e_i) = e_i = f(e_j)$ by Observation~\ref{obs:tree_edge_identity}, contradicting injectivity of $f$ (Observation~\ref{obs:prefix_disjoint}(ii)).
Thus no added label is ever removed at a later step, so the final spanning forest is precisely $T_C = (T \setminus f(C)) \cup C$.
\end{proof}

\begin{remark}[Relation to triangular exchange conditions]
After discarding identity exchanges ($e \in C \cap T$, for which $f(e) = e$) and reversing the ordering $e_1, \dots, e_r$ within each region, the triangular condition proved above---that $f(e_i) \notin P_T(e_j)$ for all $i < j$---coincides with the triangular forest-exchange condition of Saranurak, Xie, and Zhou~\cite[Lemma~3.2]{saranurak2026incremental} and Zhou~\cite[Lemma~A.1]{zhou2026minimum}, which is itself a graphic specialization of Krogdahl's unique-matching sufficient condition for simultaneous matroid exchanges~\cite{krogdahl1977dependence}.
The key contribution of our routing network $\N(T)$ is not this exchange criterion itself, but rather that the centroid decomposition and directional gate signs automatically partition \emph{every} integral routing into $O(\log(2N))$ classes, each admitting such a triangular ordering.
\end{remark}

Summing the incidence vectors of $T_C$ across all $K$ classes immediately yields our coordinatewise update guarantee.

\begin{corollary}[Unit-capacity randomized forest update] \label{cor:unit_update}
Given a spanning forest $T$ and any integral unit routing of $F \subseteq E$ in $\N(T)$, the $K$ spanning forests $T_C = (T \setminus f(C)) \cup C$ satisfy
\begin{equation} \label{eq:class_sum_identity}
    \sum_{C} \chi_{T_C} = K \chi_T + \chi_F - \chi_{f(F)}.
\end{equation}
Consequently, choosing a class $C$ uniformly at random among all $K$ classes and setting $T' = T_C$ produces a spanning forest $T'$ of $G$ satisfying
\begin{equation} \label{eq:unit_drift}
    \E[\chi_{T'} \mid T, \text{routing}] \ge (1 - \alpha)\chi_T + \alpha \chi_F, \qquad \alpha = \frac{1}{K} = \Omega\!\left(\frac{1}{\log(2N)}\right).
\end{equation}
\end{corollary}

\begin{proof}
We first verify that for every class $C$ and every label $e \in E$,
\begin{equation} \label{eq:single_class_chi}
    \chi_{T_C}(e) = \chi_T(e) + \chi_C(e) - \chi_{f(C)}(e).
\end{equation}
Recall that $f(C) \subseteq T$, and by Observation~\ref{obs:tree_edge_identity} and injectivity of $f$, a label $e \in C$ satisfies $e \in f(C)$ if and only if $e \in C \cap T$.
Checking all four possibilities for $(e \in T, e \in C)$:
\begin{itemize}
    \item If $e \in C \cap T$, then $e \in f(C)$ and $e \in T_C$: both sides of~\eqref{eq:single_class_chi} equal $1 = 1 + 1 - 1$.
    \item If $e \in C \setminus T$, then $e \notin f(C)$ and $e \in T_C$: both sides equal $1 = 0 + 1 - 0$.
    \item If $e \in T \setminus C$, then $e \in T_C$ iff $e \notin f(C)$: both sides equal $1 - \chi_{f(C)}(e)$.
    \item If $e \notin T \cup C$, then $e \notin f(C)$ and $e \notin T_C$: both sides equal $0$.
\end{itemize}
Because the $K$ classes partition $F$, we have $\sum_C \chi_C = \chi_F$; and because $f : F \to T$ is injective, the sets $f(C)$ partition $f(F)$, so $\sum_C \chi_{f(C)} = \chi_{f(F)}$.
Summing~\eqref{eq:single_class_chi} over all $K$ classes gives~\eqref{eq:class_sum_identity}.
Dividing by $K$ and using $\chi_{f(F)} \le \chi_T$ (as $f(F) \subseteq T$) yields
\begin{equation*}
    \E[\chi_{T'} \mid T, \text{routing}]
    = \frac{1}{K} \sum_{C} \chi_{T_C}
    = \chi_T + \frac{1}{K}(\chi_F - \chi_{f(F)})
    \ge \left(1 - \frac{1}{K}\right)\chi_T + \frac{1}{K}\chi_F. \qedhere
\end{equation*}
\end{proof}

Notice that the update step in Corollary~\ref{cor:unit_update} uses neither the edge weights nor any feasibility test on $F$.

% ============================================================================
% intersection.tex
% ============================================================================
\section{Weighted Graphic Matroid Intersection} \label{sec:intersection}

In this section, we combine the relaxation-recovery framework of Section~\ref{sec:recovery} with the centroid-based routing network of Section~\ref{sec:routing} to prove the optimization claim of Theorem~\ref{thm:intersection} (restated below).
The construction of the accompanying integer price-split certificate $a_1 + a_2 = a$ is given in Section~\ref{subsec:price_split} using the final network and circulation retained by our algorithm.

\thmintersection*

\subparagraph*{Preprocessing.}
If $m = 0$, we return $F = \emptyset$ immediately.
Otherwise, set the global size bound $N = \max\{2, m\}$ using the original number of edge labels.
We first remove every label $e \in E$ that is a loop in $G_1$ or in $G_2$, or that has strictly negative weight $a_e < 0$.
Because being a common forest is hereditary and no forest can contain a loop, discarding such labels preserves an optimal common forest (we restore all discarded labels when constructing the price-split certificate in Section~\ref{subsec:price_split}).
Let $E' \subseteq E$ be the set of remaining labels; every $e \in E'$ is non-loop in both graphs and satisfies $a_e \ge 0$.
If $E' = \emptyset$, then $F = \emptyset$ is optimal and we return it immediately.
Otherwise, on each side $i \in \{1, 2\}$, we relabel incident vertices and omit isolated vertices in $(V_i, E')$ in $O(m \log(2m))$ time so that each remaining graph $G'_i = (V'_i, E')$ is loopless and has at most $2|E'| \le 2m$ vertices.
Denote the graphic matroids of $G'_1$ and $G'_2$ by $\M_1 = (E', \I_1)$ and $\M_2 = (E', \I_2)$, and let $P_1 = P(\I_1)$ and $P_2 = P(\I_2)$ be their forest polytopes.

\subparagraph*{Optimizing one relaxation.}
Fix perturbed integer profits $w_e$ ($e \in E'$) and current spanning forests $T_1$ of $G'_1$ and $T_2$ of $G'_2$.
We construct the coupled flow network $\N(T_1, T_2)$ as illustrated in Figure~\ref{fig:couplings}(a):
\begin{itemize}
    \item Build $\N(T_1)$ for $G'_1$, reverse the direction of every arc (keeping all capacities unchanged), and rename its terminal from $t$ to $s$; denote this reversed network by $\N(T_1)^{\rev}$, and denote its input node for $e \in E'$ by $i_e^1$.
    \item Build $\N(T_2)$ for $G'_2$ in its forward direction with terminal $t$, and denote its input node for $e \in E'$ by $i_e^2$.
    \item For each label $e \in E'$, add a central \emph{label arc} $(i_e^1, i_e^2)$ of capacity $1$ and cost $-w_e$.
    \item Assign cost $0$ to all arcs inside $\N(T_1)^{\rev}$ and $\N(T_2)$, and close the network with a single return arc $(t, s)$ of capacity $N + 1$ and cost $0$.
\end{itemize}

\begin{lemma}[Equivalence of circulations and simultaneous routings] \label{lem:intersection_relaxation}
In the coupled network $\N(T_1, T_2)$:
\begin{enumerate}[(i)]
    \item Every nonnegative integral circulation $g$ has cost $-w(F)$, where $F = \{e \in E' : g(i_e^1, i_e^2) = 1\}$ is simultaneously routable in $\N(T_1)$ and $\N(T_2)$.
    \item Conversely, for any set $F \subseteq E'$ simultaneously routable in $\N(T_1)$ and $\N(T_2)$, there exists a nonnegative integral circulation $g$ of cost $-w(F)$ with $g(i_e^1, i_e^2) = 1$ if and only if $e \in F$.
\end{enumerate}
In particular, an integral minimum-cost circulation in $\N(T_1, T_2)$ maximizes $w(F)$ over all sets simultaneously routable on both sides, and its optimum satisfies $w(F) \ge \max_{I \in \I_1 \cap \I_2} w(I)$.
\end{lemma}

\begin{proof}
Observe that removing the return arc $(t, s)$ leaves a directed acyclic graph: $\N(T_1)^{\rev}$ is acyclic with all arcs oriented away from $s$ toward the nodes $i_e^1$, all central arcs go from $i_e^1$ to $i_e^2$, and $\N(T_2)$ is acyclic with all arcs oriented from $i_e^2$ toward $t$ (by Lemma~\ref{lem:network_size}).

For~(i), let $g$ be any nonnegative integral circulation in $\N(T_1, T_2)$, and let $F = \{e \in E' : g(i_e^1, i_e^2) = 1\}$.
Since only the central label arcs carry nonzero costs (namely $-w_e$ on $(i_e^1, i_e^2)$), the cost of $g$ is $-w(F)$.
Because no arc other than $(i_e^1, i_e^2)$ leaves $i_e^1$ or enters $i_e^2$, the restriction of $g$ to $\N(T_2)$ sends $1$ unit out of $i_e^2$ for each $e \in F$, $0$ out of $i_e^2$ for $e \notin F$, and $|F|$ units into $t$, forming an integral unit routing of $F$ in $\N(T_2)$.
Symmetrically, reversing the restriction of $g$ to $\N(T_1)^{\rev}$ yields an integral unit routing of $F$ in $\N(T_1)$.

For~(ii), given integral unit routings of $F$ in $\N(T_1)$ and in $\N(T_2)$, reverse the flow in $\N(T_1)$ to obtain a flow in $\N(T_1)^{\rev}$ sending $|F|$ units from $s$ to $\{i_e^1 : e \in F\}$, join it to the flow in $\N(T_2)$ by sending $1$ unit along $(i_e^1, i_e^2)$ for each $e \in F$, and return $|F|$ units along $(t, s)$ (which is feasible since $|F| \le |E'| \le N < N + 1$).
This produces a nonnegative integral circulation of cost $-w(F)$.

Finally, by Corollary~\ref{cor:forest_routable}, every common forest $I \in \I_1 \cap \I_2$ is routable in both $\N(T_1)$ and $\N(T_2)$, so the maximum of $w(F)$ over simultaneously routable sets is at least $\max_{I \in \I_1 \cap \I_2} w(I)$.
\end{proof}

\subparagraph*{The algorithm.}
Algorithm~\ref{alg:intersection} describes one fixed-length trial.
To obtain a Las Vegas algorithm, we simply repeat independent calls to Algorithm~\ref{alg:intersection} until a trial succeeds and returns a common forest $F$.

\begin{algorithm}[htbp]
    \caption{One trial for weighted graphic matroid intersection}
    \label{alg:intersection}
    \KwInput{Preprocessed loopless graphs $G'_1 = (V'_1, E')$, $G'_2 = (V'_2, E')$; weights $a \in \bZ_{\ge 0}^{E'}$; global bound $N = \max\{2, m\}$; failure parameter $b \ge 1$.}
    \KwOutput{An optimal common forest $F \subseteq E'$ (together with the last network and circulation), or \textsf{failure}.}
    Sample perturbed profits $w_e = (NR + 1)a_e + \xi_e$ for $e \in E'$ using~\eqref{eq:R_choice}--\eqref{eq:perturbation}. \label{line:int_perturb} \\
    Compute arbitrary initial spanning forests $T_1$ of $G'_1$ and $T_2$ of $G'_2$. \label{line:int_init} \\
    Set $D \gets 1 + \lceil \log(2N) \rceil$, let $K$ be the least power of two with $K \ge 2D$, set $\alpha \gets 1/K$, and set $t \gets \lceil \alpha^{-1} \log(2 N^{b + 1} U / \alpha) \rceil$ with $U = \max\{1, \sum_{e \in E'} w_e\}$. \label{line:int_params} \\
    \For{$s = 0$ \KwTo $t - 1$}{
        Build the coupled network $\N_{\mathrm{last}} \gets \N(T_1, T_2)$ and compute an integral minimum-cost circulation $g$ in $\N_{\mathrm{last}}$ using Theorem~\ref{thm:mincost_flow}. \label{line:int_flow} \\
        Decode the selected label set $F \subseteq E'$ and the two unit routings (maps $f_1, f_2$ and exchange classes) in $\N(T_1)$ and $\N(T_2)$ using Lemma~\ref{lem:network_size}. \label{line:int_decode} \\
        \For{$i \in \{1, 2\}$}{
            Draw a class $C_i$ independently and uniformly at random from the $K$ exchange classes on side $i$, and update $T_i \gets (T_i \setminus f_i(C_i)) \cup C_i$. \label{line:int_update}
        }
    }
    \If{the last candidate $F$ is a forest in both $G'_1$ and $G'_2$}{ \label{line:int_verify}
        \Return{$F$ (retaining the round-$(t - 1)$ network $\N_{\mathrm{last}}$ prior to the final update of $T_1, T_2$ and its circulation $g$)}
    }
    \Else{
        \Return{\textsf{failure}}
    }
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:intersection} (optimization claim)]
We prove both correctness and the running-time bounds (in expectation and with high probability).

\emph{Correctness and trial success probability.}
Fix any realization of the perturbed profits $w$ sampled in Line~\ref{line:int_perturb}.
By Lemma~\ref{lem:simultaneous_exchange}, the state $T_i$ remains a spanning forest of $G'_i$ at the start of every round $s \in \{0, \dots, t - 1\}$ for both $i \in \{1, 2\}$, so $\chi_{T_i} \in P_i$ in every round.
In round $s$, Lemma~\ref{lem:intersection_relaxation} guarantees that the decoded candidate $F_s$ satisfies $w(F_s) \ge \max_{I \in \I_1 \cap \I_2} w(I)$ in every realization.
Moreover, by Corollary~\ref{cor:unit_update}, the random update in Line~\ref{line:int_update} satisfies
\begin{equation*}
    \E[\chi_{T_i^{(s + 1)}} \mid \cH_s] \ge (1 - \alpha)\chi_{T_i^{(s)}} + \alpha \chi_{F_s} \qquad \text{for both } i \in \{1, 2\},
\end{equation*}
with the \emph{same} step size $\alpha = 1 / K$ and the \emph{same} candidate $F_s$.
Because each forest polytope $P_i$ is convex and downward closed, Lemma~\ref{lem:membership} (applied separately to $i = 1$ and $i = 2$, as noted in Remark~\ref{rem:simultaneous_membership}) implies that the vector $z_t$ defined in~\eqref{eq:zt_membership} satisfies
\begin{equation*}
    z_t \in P_1 \cap P_2 = P(\I_1 \cap \I_2),
\end{equation*}
where the equality is Edmonds' matroid intersection theorem (Theorem~\ref{thm:edmonds_polytope}).

Therefore, Lemma~\ref{lem:isolation_trial}(ii) applies directly to $\F = \I_1 \cap \I_2$ and shows that a single execution of Algorithm~\ref{alg:intersection} recovers the unique optimal common forest $I^*$ in the last round (and hence passes the verification in Line~\ref{line:int_verify}) with probability at least $1 - N^{-b}$.

Whenever Algorithm~\ref{alg:intersection} passes the two forest tests in Line~\ref{line:int_verify} and returns $F$, we know that $F \in \I_1 \cap \I_2$ is a valid common forest and that $w(F) \ge \max_{I \in \I_1 \cap \I_2} w(I)$ by Lemma~\ref{lem:intersection_relaxation}.
By Remark~\ref{rem:las_vegas_cert} and Lemma~\ref{lem:isolation_trial}(i), $F$ is guaranteed to maximize the original weights $a$ over all common forests---even if isolation failed.
(Equivalently, one may check feasibility after every round and accept the first candidate that is a forest on both sides.)

\emph{Running time.}
Since $a_e$ is polynomially bounded in $m$ and $R = O(N^{b + 1})$, all perturbed profits $w_e$ and $U$ are polynomially bounded in $m$ for any fixed constant $b \ge 1$.
Thus $K = O(\log(2m))$, $\alpha^{-1} = O(\log(2m))$, and the number of rounds per trial is $t = O(\log^2(2m))$.
In each round, Lemma~\ref{lem:network_size} guarantees that building $\N(T_1, T_2)$ and decoding the circulation take $O(m \log(2m))$ time, and the network has $O(m \log(2m))$ vertices and arcs with polynomially bounded integer capacities and costs.
Hence each minimum-cost circulation call in Line~\ref{line:int_flow} runs in $m^{1 + o(1)}$ time by Theorem~\ref{thm:mincost_flow}.
The forest tests in Line~\ref{line:int_verify} take $O(m)$ time by BFS/DFS.
Therefore, a single trial runs in $O(\log^2(2m)) \cdot m^{1 + o(1)} = m^{1 + o(1)}$ time.

Finally, for any fixed constant $c > 0$, choose $b = \lceil c \rceil$.
For $m \ge 2$, we have $N = m$, so the very first trial already succeeds with probability at least $1 - N^{-b} \ge 1 - m^{-c}$, establishing the $m^{1 + o(1)}$ running time with high probability.
Because independent trials are repeated until success and each trial succeeds with probability at least $1 - N^{-b} \ge 1/2$, the number of trials is a geometric random variable with expectation at most $2$.
Thus the expected running time is also $m^{1 + o(1)}$.
\end{proof}

% ============================================================================
% packing.tex
% ============================================================================
\section{Packing and Partitioning Forests} \label{sec:packing}

In this section, we prove Theorem~\ref{thm:packing} (restated below), giving an $m^{1 + o(1)}$-time Las Vegas algorithm that finds a maximum-weight (or minimum-cost maximum-cardinality) subset of edges partitionable into $k$ edge-disjoint forests, together with an explicit assignment of every selected edge to one of the $k$ forests.

\thmpacking*

Computing a maximum-weight subset of a $k$-fold graphic matroid union leaves a second essential task: explicitly assigning each selected edge to one of the $k$ constituent forests.
We solve \emph{both} tasks using the same divide-and-conquer primitive.
Given a set $S \subseteq E$ of labels and a budget $d \ge 2$ of forests, we split $d$ into $u = \lfloor d / 2 \rfloor$ and $v = d - u = \lceil d / 2 \rceil$, and seek disjoint subsets $A, B \subseteq S$ of maximum total profit such that $A$ can be partitioned into $u$ forests and $B$ into $v$ forests.
The top-level split determines the optimal edge set $F = A \cup B$ to keep; every subsequent split runs with unit profits and must assign every edge passed down from its parent, repeating over $O(\log k)$ levels until individual forests are recovered.

\subsection{Scaling a routing network without expanding it} \label{subsec:scaled_network}

Throughout the packing algorithm, we set the global size bound to
\begin{equation*}
    N = \max\{2, 2m\},
\end{equation*}
which accommodates the $2|S| \le 2m$ choice coordinates of any split problem.
As in Section~\ref{sec:routing}, let $D = 1 + \lceil \log(2N) \rceil$ and let $K$ be the least power of two with $K \ge 2D$.

\subparagraph*{The scaled routing network $\N_d(T)$.}
For a loopless graph $G_S = (V_S, S)$ without isolated vertices, a spanning forest $T$ of $G_S$, and a positive integer multiplicity $d \le m$, we define the \emph{scaled routing network} $\N_d(T)$ identically to $\N(T)$ in Section~\ref{sec:routing}, except that every gate arc and every output arc receives capacity $d$ instead of $1$.
All connector arcs keep capacity $N + 1$ as before.
A set $F \subseteq S$ is \emph{routable in $\N_d(T)$} if there exists a nonnegative integral flow $g$ in $\N_d(T)$ sending $1$ unit out of $i_e$ for each $e \in F$, $0$ out of $i_e$ for each $e \in S \setminus F$, and $|F|$ units into the sink $t$; we call $g$ an \emph{integral routing} of $F$ in $\N_d(T)$.

Observe that every label $e \in S$ is still used at most once.
If $F = I_1 \sqcup \cdots \sqcup I_d$ is a disjoint union of $d$ forests in $G_S$, then by Corollary~\ref{cor:forest_routable}, each $I_j$ has an integral unit routing $g^{(j)}$ in $\N(T)$.
Superposing $g = \sum_{j = 1}^d g^{(j)}$ sends $1$ unit from each $i_e$ ($e \in F$), places at most $d$ units on every gate and output arc, and places at most $|F| \le m < N + 1$ units on every connector arc.
Thus \emph{every union of $d$ edge-disjoint forests is routable in $\N_d(T)$}.

The state vector associated with $\N_d(T)$ is $d \chi_T \in d P(G_S)$.
To update $T$ from an integral routing $g$ in $\N_d(T)$ using Lemma~\ref{lem:simultaneous_exchange}, we first sample an unbiased \emph{unit} routing from $g$ without making any additional flow calls.
The following elementary halving procedure is a dyadic instance of flow rounding via binary expansion and Euler tours, following Cohen~\cite{cohen1995approximate} and Kang and Payor~\cite{kang2015flow}.

\begin{lemma}[Halving a circulation] \label{lem:halving}
Let $g$ be a nonnegative integral circulation on a directed multigraph $D = (V_D, A_D)$, and let $p$ be a power of two.
In $O(\log(2p))$ linear passes over $D$, one can sample a nonnegative integral circulation $h$ such that
\begin{equation*}
    \E[h_a] = \frac{g_a}{p} \qquad \text{and} \qquad h_a \le \left\lceil \frac{g_a}{p} \right\rceil \qquad \text{for every arc } a \in A_D.
\end{equation*}
\end{lemma}

\begin{proof}
We first treat a single halving step ($p = 2$).
Let $A_{\mathrm{odd}} = \{a \in A_D : g_a \text{ is odd}\}$, and let $H_{\mathrm{odd}}$ be the undirected multigraph on $V_D$ obtained by ignoring the orientations of arcs in $A_{\mathrm{odd}}$.
At every vertex $v \in V_D$, counting each self-loop at $v$ once in $\delta^+(v)$ and once in $\delta^-(v)$ (matching its degree contribution of $2$ in $H_{\mathrm{odd}}$), flow conservation $\sum_{a \in \delta^+(v)} g_a - \sum_{a \in \delta^-(v)} g_a = 0$ implies that
\begin{equation*}
    \deg_{H_{\mathrm{odd}}}(v)
    = \sum_{a \in \delta^+(v)} (g_a \bmod 2) + \sum_{a \in \delta^-(v)} (g_a \bmod 2)
    \equiv \sum_{a \in \delta^+(v)} g_a - \sum_{a \in \delta^-(v)} g_a
    = 0 \pmod{2}.
\end{equation*}
Hence every connected component of $H_{\mathrm{odd}}$ is Eulerian and admits an Euler tour computable in linear time.
Choose an arbitrary orientation of the Euler tour in each connected component of $H_{\mathrm{odd}}$, and define $\delta \in \{-1, 0, +1\}^{A_D}$ by setting
\begin{equation*}
    \delta_a =
    \begin{cases}
        +1 & \text{if } a \in A_{\mathrm{odd}} \text{ agrees with the tour orientation}, \\
        -1 & \text{if } a \in A_{\mathrm{odd}} \text{ opposes the tour orientation}, \\
        0  & \text{if } g_a \text{ is even}.
    \end{cases}
\end{equation*}
We check that $\delta$ is a signed circulation: any self-loop $a = (v, v)$ contributes $\delta_a$ to both $\sum_{a \in \delta^+(v)} \delta_a$ and $\sum_{a \in \delta^-(v)} \delta_a$ (net $0$), and each visit of an oriented tour to a vertex $v$ via non-loop edges enters along one undirected edge (contributing $+1$ to net inflow at $v$, whether the original arc enters $v$ with $\delta = +1$ or leaves $v$ with $\delta = -1$) and leaves along one undirected edge (contributing $+1$ to net outflow at $v$).
Hence $\sum_{a \in \delta^+(v)} \delta_a - \sum_{a \in \delta^-(v)} \delta_a = 0$ at every $v \in V_D$.

Now draw a fair coin and set $g' = (g + \delta) / 2$ or $g' = (g - \delta) / 2$, each with probability $1/2$.
Because $\delta_a \equiv g_a \pmod{2}$ on every arc, $g'$ is integral; because $\delta_a = 0$ whenever $g_a = 0$ and $|\delta_a| \le 1$, $g'$ is nonnegative and satisfies $g'_a \le \lceil g_a / 2 \rceil$ on every arc; because both $g$ and $\delta$ are circulations, $g'$ is a circulation; and $\E[g'] = \frac{1}{2}\bigl((g + \delta)/2 + (g - \delta)/2\bigr) = g / 2$.

For a general power of two $p = 2^r$, iterating this halving step $r = \log p$ times with fresh independent fair coins gives a nonnegative integral circulation $h$ with $\E[h] = g / p$ in $O(\log(2p))$ linear passes.
The upper bound $h_a \le \lceil g_a / p \rceil$ follows by induction on $r$ using the identity $\lceil \lceil x \rceil / 2 \rceil = \lceil x / 2 \rceil$ for all $x \in \bR$.
\end{proof}

Applying Lemma~\ref{lem:halving} to a scaled routing $g$ in $\N_d(T)$ yields our scaled randomized forest update with a step size $\alpha$ \emph{independent of $d$}.

\begin{lemma}[Scaled update] \label{lem:scaled_update}
Given a spanning forest $T$ of $G_S$, a positive integer $d$, and an integral routing $g$ of $F \subseteq S$ in $\N_d(T)$, one can sample a spanning forest $T'$ of $G_S$ satisfying
\begin{equation} \label{eq:scaled_drift}
    \E[d \chi_{T'} \mid T, g] \ge (1 - \alpha) d \chi_T + \alpha \chi_F, \qquad \alpha = \frac{1}{2K}.
\end{equation}
The update uses $O(\log(2d))$ linear passes over $\N_d(T)$, no flow optimization, and an exact coin draw taking less than $2$ random draws in expectation (and $O(\log N)$ draws over polynomially many calls with high probability).
\end{lemma}

\begin{proof}
Close $g$ into a nonnegative integral circulation by adding a fresh source $s_0$, an arc $(s_0, i_e)$ carrying flow $1$ for each $e \in F$, and a return arc $(t, s_0)$ carrying flow $|F|$.
Let $p = 2^{\lceil \log d \rceil}$, so that $d \le p < 2d$ (and hence $1/2 \le p / (2d) < 1$).
Apply Lemma~\ref{lem:halving} with parameter $p$ to sample a nonnegative integral circulation $h$, and then remove $s_0$ and its incident arcs.

Because $g_a \le d \le p$ on every gate and output arc of $\N_d(T)$, Lemma~\ref{lem:halving} ensures that $h_a \le \lceil d / p \rceil = 1$ on every gate and output arc.
Similarly, on each arc $(s_0, i_e)$ ($e \in F$), $g_a = 1 \le p$ implies $h(s_0, i_e) \in \{0, 1\}$.
Setting $Y = \{e \in F : h(s_0, i_e) = 1\}$, the restriction of $h$ to $\N(T)$ is a valid integral \emph{unit} routing of $Y$ in $\N(T)$, which we decode in linear time by Lemma~\ref{lem:network_size}.
Let $g^{\out} \in \bZ_{\ge 0}^S$ denote the vector of original output-arc loads in $g$ (i.e., $g^{\out}_f = g(o_f, t)$ for $f \in T$ and $g^{\out}_e = 0$ for $e \in S \setminus T$).
Note that $g^{\out} \le d \chi_T$ coordinatewise because each output arc $(o_f, t)$ has capacity $d$.
Since $\E[h] = g / p$, the sampled unit routing of $Y$ (with assigned outputs $f(Y) \subseteq T$) satisfies
\begin{equation*}
    \E[\chi_Y \mid T, g] = \frac{\chi_F}{p}, \qquad \E[\chi_{f(Y)} \mid T, g] = \frac{g^{\out}}{p},
\end{equation*}
where the second equality holds because $f \in f(Y)$ if and only if $h(o_f, t) = 1$.

Now flip an independent coin that lands heads with exact probability $p / (2d) \in [1/2, 1)$.
If heads, draw one of the $K$ exchange classes $C$ of the unit routing of $Y$ uniformly at random and set $T' = (T \setminus f(C)) \cup C$ (which is a spanning forest by Lemma~\ref{lem:simultaneous_exchange}); if tails, keep $T' = T$.
Conditioning on $T$ and $g$ (which we suppress from the notation below), Corollary~\ref{cor:unit_update} gives
\begin{align*}
    \E[d \chi_{T'}]
    &= d \chi_T + d \cdot \frac{p}{2d} \cdot \frac{1}{K} \E[\chi_Y - \chi_{f(Y)}] \\
    &= d \chi_T + \frac{d}{K} \cdot \frac{p}{2d} \cdot \frac{\chi_F - g^{\out}}{p} \\
    &= d \chi_T + \frac{\chi_F - g^{\out}}{2K}
    \ge d \chi_T + \frac{\chi_F - d \chi_T}{2K}
    = \left(1 - \frac{1}{2K}\right) d \chi_T + \frac{1}{2K} \chi_F,
\end{align*}
where the inequality uses $g^{\out} \le d \chi_T$.
This establishes~\eqref{eq:scaled_drift}.
Note how the extra coin of probability $p / (2d)$ cancels $p$ and makes the step size $\alpha = 1 / (2K)$ identical for \emph{all} multiplicities $d$, including the two unequal halves of an odd budget.

\emph{Implementing the exact coin.}
Because $2p$ is a power of two, we sample an exact coin of probability $p / (2d)$ by repeatedly drawing a uniformly random integer $r \in \{0, 1, \dots, 2p - 1\}$ (using $\log(2p)$ uniform random bits): if $r \ge 2d$, we redraw; otherwise we output heads if $r < p$ and tails if $p \le r < 2d$.
Conditioned on termination, $r$ is uniform in $\{0, \dots, 2d - 1\}$, so the heads probability is exactly $p / (2d)$.
Each draw terminates without redrawing with probability $2d / (2p) = d / p > 1/2$.
Hence the number of draws per call has expectation less than $2$, and exceeds $s$ with probability less than $2^{-s}$; by a union bound over polynomially many calls, the maximum number of draws across all calls is $O(\log N)$ with high probability.
\end{proof}

\subsection{The two choices of an edge and the split procedure} \label{subsec:split}

Consider a subproblem $(S, d)$ with a label subset $S \subseteq E$ and budget $d \ge 2$ (assuming $|S| > d$).
Let $u = \lfloor d / 2 \rfloor \ge 1$ and $v = d - u = \lceil d / 2 \rceil \ge 1$.
Let $G_S$ be the loopless graph on $S$ (with isolated vertices omitted), and let $P = P(\I(G_S))$ be its forest polytope.
We introduce two choice coordinates $(e, L)$ and $(e, R)$ for each edge $e \in S$, forming a ground set $B_S = S \times \{L, R\}$ of size $2|S| \le 2m \le N$.
A choice set---equivalently, a pair of subsets $(A, B)$ of $S$---is called \emph{legal} if $A \cap B = \emptyset$, $A$ can be partitioned into $u$ edge-disjoint forests in $G_S$, and $B$ can be partitioned into $v$ edge-disjoint forests in $G_S$.
Let $\F(S, d) \subseteq 2^{B_S}$ denote the family of legal choices (identifying $(A, B)$ with its incidence vector $(\chi_A, \chi_B) \in \{0, 1\}^S \times \{0, 1\}^S$).

\begin{lemma}[Split polytope] \label{lem:split_polytope}
The convex hull of legal choices is
\begin{equation} \label{eq:split_polytope}
    P\bigl(\F(S, d)\bigr) = \bigl\{ (x, y) \in \bR^S \times \bR^S : x \in u P,\; y \in v P,\; x_e + y_e \le 1 \text{ for all } e \in S \bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
For the inclusion $\subseteq$, let $(A, B)$ be any legal choice.
Writing $A = I_1 \sqcup \cdots \sqcup I_u$ as a disjoint union of $u$ forests gives $\chi_A = \sum_{j = 1}^u \chi_{I_j} = u \cdot \bigl(\frac{1}{u}\sum_{j = 1}^u \chi_{I_j}\bigr) \in u P$, and similarly $\chi_B \in v P$.
Because $A \cap B = \emptyset$, we have $\chi_A(e) + \chi_B(e) \le 1$ for every $e \in S$.
Since the right-hand side of~\eqref{eq:split_polytope} is convex, it contains $P(\F(S, d))$.

For the reverse inclusion $\supseteq$, let $(x, y)$ belong to the right-hand side of~\eqref{eq:split_polytope}.
For the proof only, consider an auxiliary ground set $\widetilde{S} = S \times \{1, \dots, u + v\}$ consisting of $u + v$ disjoint copies of $S$.
Define $\tilde{z} \in [0, 1]^{\widetilde{S}}$ by setting $\tilde{z}_{(e, j)} = x_e / u$ for $1 \le j \le u$ and $\tilde{z}_{(e, j)} = y_e / v$ for $u + 1 \le j \le u + v$.
Consider two matroids on $\widetilde{S}$:
\begin{itemize}
    \item Let $\M_1 = (\widetilde{S}, \I_1)$ be the direct sum of $u + v$ copies of the graphic matroid of $G_S$.
    Since $x / u \in P$ and $y / v \in P$, we have $\tilde{z} \in P^{u + v} = P(\I_1)$.
    \item Let $\M_2 = (\widetilde{S}, \I_2)$ be the partition matroid allowing at most one copy of each label $e \in S$ across all $u + v$ copies.
    For every $e \in S$, $\sum_{j = 1}^{u + v} \tilde{z}_{(e, j)} = u (x_e / u) + v (y_e / v) = x_e + y_e \le 1$ and $\tilde{z} \ge 0$, so $\tilde{z} \in P(\I_2)$.
\end{itemize}
By Edmonds' matroid intersection theorem (Theorem~\ref{thm:edmonds_polytope}), $\tilde{z} \in P(\I_1) \cap P(\I_2) = P(\I_1 \cap \I_2)$, so we can write $\tilde{z} = \sum_r \lambda_r \chi_{Z_r}$ as a convex combination of common independent sets $Z_r \in \I_1 \cap \I_2$.
For each $Z_r$, project the first $u$ copies to $A_r = \{e \in S : \exists j \le u,\ (e, j) \in Z_r\}$ and the last $v$ copies to $B_r = \{e \in S : \exists j > u,\ (e, j) \in Z_r\}$.
Because $Z_r \in \I_2$, each $e \in S$ appears in at most one copy, so $A_r \cap B_r = \emptyset$, $\chi_{A_r}(e) = \sum_{j = 1}^u \chi_{Z_r}(e, j)$, and $\chi_{B_r}(e) = \sum_{j = u + 1}^{u + v} \chi_{Z_r}(e, j)$; and because $Z_r \in \I_1$, $(A_r, B_r)$ is a legal choice.
Summing over $r$ yields $(x, y) = \sum_r \lambda_r (\chi_{A_r}, \chi_{B_r}) \in P(\F(S, d))$.
\end{proof}

\subparagraph*{The split network.}
As illustrated in Figure~\ref{fig:couplings}(b), we maintain two spanning forests $T_L, T_R$ of $G_S$.
Given perturbed choice profits $w_{e, L}, w_{e, R}$ for every $e \in S$, construct the \emph{split network} $\N_{\mathrm{split}}(T_L, T_R; u, v)$ as follows:
\begin{itemize}
    \item Build two forward scaled networks $\N_u(T_L)$ and $\N_v(T_R)$ sharing a single global sink $t$, with input nodes $i_e^L$ and $i_e^R$ for each $e \in S$.
    \item Create a source node $s$, and for each $e \in S$, create a choice node $j_e$ with a unit-capacity arc $(s, j_e)$ of cost $0$.
    \item From each $j_e$, add two \emph{choice arcs} $(j_e, i_e^L)$ of cost $-w_{e, L}$ and $(j_e, i_e^R)$ of cost $-w_{e, R}$, both with capacity $N + 1$.
    (The incoming unit arc $(s, j_e)$ ensures that at most $1$ unit of flow can leave $j_e$ in total, so each $e$ is assigned to $L$, to $R$, or to neither.)
    \item Set all remaining arc costs to $0$ and close the network with a return arc $(t, s)$ of capacity $N + 1$ and cost $0$.
\end{itemize}

\begin{remark}[Why independent perturbations on the two choices are essential] \label{rem:independent_perturb}
Given original nonnegative integer profits $a_e$ ($e \in S$), we assign original profit $a_{e, L} = a_{e, R} = a_e$ to both choices of $e$, and then perturb all $2|S|$ choices \emph{independently} via~\eqref{eq:perturbation}:
\begin{equation*}
    w_{e, L} = (NR + 1)a_e + \xi_{e, L}, \qquad w_{e, R} = (NR + 1)a_e + \xi_{e, R}.
\end{equation*}
If both choices of $e$ shared a single perturbation $\xi_e$, then two different legal splits $(A, B)$ and $(A', B')$ of the \emph{same} optimal subset $F = A \cup B = A' \cup B'$ would receive the exact same perturbed profit, causing isolation to fail.
Perturbing $(e, L)$ and $(e, R)$ independently isolates a unique optimal legal split $(A^*, B^*) \in \F(S, d)$.
\end{remark}

Algorithm~\ref{alg:split} formalizes the fixed-length procedure $\Split(S, d, a)$.
Observe that in each round, Lemma~\ref{lem:scaled_update} operates directly on the aggregate branch flows $g_L$ and $g_R$; we never trace $g_L$ or $g_R$ into $u$ or $v$ paths, as only the sampled \emph{unit} routing is traced into paths.

\begin{algorithm}[htbp]
    \caption{$\Split(S, d, a)$: Splitting a forest budget $d \ge 2$ into $\lfloor d/2 \rfloor$ and $\lceil d/2 \rceil$}
    \label{alg:split}
    \KwInput{Edge set $S \subseteq E$ ($|S| > d \ge 2$); nonnegative integer profits $a \in \bZ_{\ge 0}^S$; global bound $N = \max\{2, 2m\}$; failure parameter $b \ge 1$.}
    \KwOutput{Disjoint sets $A, B \subseteq S$ (together with the last split network and circulation).}
    Set $u \gets \lfloor d / 2 \rfloor$ and $v \gets d - u$. Discard isolated vertices of $G_S$. \\
    Independently sample $\xi_{e, L}, \xi_{e, R} \in \{1, \dots, R\}$ and set $w_{e, L}, w_{e, R}$ by~\eqref{eq:R_choice}--\eqref{eq:perturbation}. \label{line:split_perturb} \\
    Compute arbitrary initial spanning forests $T_L, T_R$ of $G_S$. \\
    Set $\alpha \gets 1 / (2K)$ and $t \gets \lceil \alpha^{-1} \log(2 N^{b + 1} U / \alpha) \rceil$ with $U = \max\{1, \sum_{e \in S} (w_{e, L} + w_{e, R})\}$. \label{line:split_params} \\
    \For{$s = 0$ \KwTo $t - 1$}{
        Build $\N_{\mathrm{last}} \gets \N_{\mathrm{split}}(T_L, T_R; u, v)$ and compute an integral minimum-cost circulation $g$ in $\N_{\mathrm{last}}$ using Theorem~\ref{thm:mincost_flow}. \label{line:split_flow} \\
        Read $A = \{e \in S : g(j_e, i_e^L) = 1\}$ and $B = \{e \in S : g(j_e, i_e^R) = 1\}$, along with the induced branch flows $g_L$ in $\N_u(T_L)$ and $g_R$ in $\N_v(T_R)$. \\
        Update $T_L$ from $(T_L, g_L)$ (multiplicity $u$) and $T_R$ from $(T_R, g_R)$ (multiplicity $v$) using Lemma~\ref{lem:scaled_update}. \label{line:split_update}
    }
    \Return{the last pair $(A, B)$ (together with the round-$(t - 1)$ split network $\N_{\mathrm{last}}$ prior to the final update of $T_L, T_R$ and its circulation $g$)}
\end{algorithm}

\begin{lemma}[Correctness of a single split] \label{lem:split_correctness}
$\Split(S, d, a)$ always returns disjoint subsets $A, B \subseteq S$.
With probability at least $1 - N^{-b}$, the perturbed choice profits have a unique maximizer $(A^*, B^*)$ in $\F(S, d)$ and $\Split(S, d, a)$ returns $(A^*, B^*)$ (which is in particular an optimal legal choice for $a$).
\end{lemma}

\begin{proof}
In every round, the unit capacity of $(s, j_e)$ ensures that $A$ and $B$ are disjoint (even when the probability guarantee fails).
Because every legal choice $(A', B') \in \F(S, d)$ has $A'$ routable in $\N_u(T_L)$ and $B'$ routable in $\N_v(T_R)$ with $A' \cap B' = \emptyset$, every legal choice yields a feasible integral circulation of cost $-w(A', B')$.
Hence the minimum-cost circulation in Line~\ref{line:split_flow} produces a candidate $(A_s, B_s)$ satisfying $w(A_s, B_s) \ge \max_{(A', B') \in \F(S, d)} w(A', B')$ in every realization of every round.

Fix any realization of $w$.
Write $z_t = (z_t^L, z_t^R) \in [0, 1]^S \times [0, 1]^S$ for the vector~\eqref{eq:zt_membership} on coordinates $B_S = S \times \{L, R\}$ with $\alpha = 1 / (2K)$.
In every round, $u \chi_{T_L} \in u P$ and $v \chi_{T_R} \in v P$, and by Lemma~\ref{lem:scaled_update}, both state vectors satisfy~\eqref{eq:state_drift} with the \emph{same} $\alpha = 1 / (2K)$ on their respective blocks $S \times \{L\}$ and $S \times \{R\}$.
Since $u P$ and $v P$ are convex and downward closed, Lemma~\ref{lem:membership} implies $z_t^L \in u P$ and $z_t^R \in v P$.
Furthermore, because $(\chi_{A_s})_e + (\chi_{B_s})_e \le 1$ for every round $s$ and $0 + 0 \le 1$ at the origin, the convex combination $z_t$ also satisfies $(z_t^L)_e + (z_t^R)_e \le 1$ for every $e \in S$.
By Lemma~\ref{lem:split_polytope}, $z_t \in P(\F(S, d))$.
Applying Lemma~\ref{lem:isolation_trial}(ii) concludes the proof.
\end{proof}

\subsection{Recovering all forest indices} \label{subsec:recovering_colors}

We now show how to assemble $\Split$ into our full $k$-forest packing algorithm for nonnegative polynomially bounded integer profits $a \in \bZ_{\ge 0}^E$ (Algorithm~\ref{alg:packing}).

First, handle elementary cases directly before calling Algorithm~\ref{alg:packing}:
discard all loops and all labels with $a_e < 0$, leaving $E' \subseteq E$.
If $E' = \emptyset$, return $k$ empty forests.
If $k = 1$, compute a maximum-weight forest of $(V, E')$ in $O(m \log(2m))$ time using Kruskal's greedy algorithm.
If $|E'| \le k$, place each edge of $E'$ into its own singleton forest (padding with empty forests to total $k$).
Thus we may assume $2 \le k < |E'|$.

In Algorithm~\ref{alg:packing}, each recursive request $(S, d)$ also inherits its own disjoint interval of $d$ forest indices from $\{1, \dots, k\}$.
Crucially, at every non-root depth $\delta \ge 1$, all remaining active requests $(S_1, d_1), \dots, (S_r, d_r)$ have pairwise disjoint label sets of total size $\sum_{j = 1}^r |S_j| \le m$, and we process them \emph{simultaneously} in a single disjoint-union circulation per round so that the total work per depth is $m^{1 + o(1)}$ and joint tie-breaking by the flow solver is handled cleanly.

\begin{algorithm}[htbp]
    \small
    \caption{One trial for packing at most $k$ forests (integer profits, $2 \le k < |E'|$)}
    \label{alg:packing}
    \KwInput{Preprocessed loopless graph $G' = (V', E')$; profits $a \in \bZ_{\ge 0}^{E'}$; budget $2 \le k < |E'|$; global bound $N = \max\{2, 2m\}$; failure parameter $b \ge 1$.}
    \KwOutput{A $k$-forest packing of an optimal subset $F \subseteq E'$ (plus the round-$(t - 1)$ root split network $\N_{\mathrm{last}}$ and circulation $g$), or \textsf{failure}.}
    Run $\Split(E', k, a)$ to obtain $(A, B)$ and save the round-$(t - 1)$ root split network $\N_{\mathrm{last}}$ (prior to the final update of $T_L, T_R$) and its circulation $g$. Set $F \gets A \cup B$. \label{line:pack_root} \\
    Initialize the current depth queue $\mathcal{L} \gets \{(A, \lfloor k / 2 \rfloor), (B, \lceil k / 2 \rceil)\}$ (each with its assigned forest-index interval). \\
    \While{$\mathcal{L}$ is nonempty}{
        Initialize the next depth queue $\mathcal{L}_{\mathrm{next}} \gets \emptyset$ and active split list $\mathcal{A} \gets \emptyset$. \\
        \For{each request $(S, d) \in \mathcal{L}$}{
            \If{$|S| \le d$}{
                Assign each edge of $S$ to a distinct singleton forest in its interval (and leave remaining forests in the interval empty). \label{line:pack_singleton}
            }
            \ElseIf{$d = 1$}{
                \If{$S$ is a forest in $G'$}{
                    Assign $S$ to its forest index. \label{line:pack_leaf}
                }
                \Else{
                    \Return{\textsf{failure}}
                }
            }
            \Else{
                Add $(S, d)$ to $\mathcal{A}$.
            }
        }
        \If{$\mathcal{A} = \{(S_1, d_1), \dots, (S_r, d_r)\}$ is nonempty}{
            Run $\Split(S_j, d_j, \mathbf{1})$ in parallel for all $j = 1, \dots, r$ with unit original profits, fresh independent perturbations across all $2\sum_j |S_j|$ choices, shared global parameters $K, R, t$ (using $U$ bounding the sum of all perturbed profits at this depth), and \emph{one} disjoint-union minimum-cost circulation per round (Theorem~\ref{thm:mincost_flow}). \label{line:pack_parallel} \\
            \For{$j = 1$ \KwTo $r$}{
                Let $(A_j, B_j)$ be the resulting pair for $(S_j, d_j)$. \\
                \If{$A_j \cup B_j \neq S_j$}{ \label{line:pack_omitted}
                    \Return{\textsf{failure}}
                }
                Add $(A_j, \lfloor d_j / 2 \rfloor)$ and $(B_j, \lceil d_j / 2 \rceil)$ to $\mathcal{L}_{\mathrm{next}}$ with split forest-index intervals.
            }
        }
        Set $\mathcal{L} \gets \mathcal{L}_{\mathrm{next}}$.
    }
    Verify deterministically that the $k$ output sets are pairwise disjoint, cover $F$, and are each a forest in $G'$. \label{line:pack_verify} \\
    \If{verification succeeds}{
        \Return{the $k$-forest packing of $F$ (together with the saved root network and circulation)}
    }
    \Else{
        \Return{\textsf{failure}}
    }
\end{algorithm}

To obtain our Las Vegas algorithm for integer profits, we repeat independent executions of Algorithm~\ref{alg:packing} until a trial succeeds.

\begin{proof}[Proof of Theorem~\ref{thm:packing} (integer profits)]
\emph{Correctness upon acceptance.}
Suppose Algorithm~\ref{alg:packing} passes the deterministic verification in Line~\ref{line:pack_verify} and returns a $k$-forest packing of $F = A \cup B$.
Grouping the first $\lfloor k/2 \rfloor$ output forests into $A$ and the remaining $\lceil k/2 \rceil$ into $B$ shows that the top-level split $(A, B)$ is a \emph{legal} choice in $\F(E', k)$.
Moreover, in the final round of the root call $\Split(E', k, a)$, $(A, B)$ attained the maximum perturbed profit over a relaxation containing all legal choices in $\F(E', k)$.
Since any packing of a subset $F' \subseteq E'$ into $k$ forests can be grouped into a legal split in $\F(E', k)$ of the same original profit $a(F')$, and since the perturbed profits preserve strict comparisons of $a$ (Lemma~\ref{lem:isolation_trial}(i)), no subset partitionable into $k$ forests can have strictly larger $a$-profit than $F$.
Thus the returned packing is guaranteed to be optimal regardless of any isolation failures at any depth.
(Observe also that a failed child request merely rejects the current trial; it does not mean the parent lacked a feasible partition.)

\emph{Trial success probability.}
Let $L = \lceil \log k \rceil \ge 1$ (since $k \ge 2$).
Index the recursion depths as follows: depth $\delta = 0$ corresponds to the root call $\Split(E', k, a)$ in Line~\ref{line:pack_root}, and for $\delta \ge 1$, depth $\delta$ corresponds to the $\delta$-th iteration of the \textbf{while} loop (if reached).
We claim by induction on $\delta$ that every request $(S, d)$ in $\mathcal{L}$ at the start of depth $\delta \ge 1$ satisfies $d \le \lceil k / 2^\delta \rceil$ (extending $d = k = \lceil k / 2^0 \rceil$ at depth $0$).
Indeed, if $d \le \lceil k / 2^\delta \rceil$, then both child budgets satisfy $\lfloor d / 2 \rfloor \le \lceil d / 2 \rceil \le \lceil \lceil k / 2^\delta \rceil / 2 \rceil = \lceil k / 2^{\delta + 1} \rceil$.
In particular, at depth $\delta = L = \lceil \log k \rceil$, every request in $\mathcal{L}$ has budget $d \le \lceil k / 2^{\lceil \log k \rceil} \rceil = 1$, so every request is handled by Line~\ref{line:pack_singleton} or Line~\ref{line:pack_leaf}, the active list $\mathcal{A}$ is empty, no call to $\Split$ occurs, $\mathcal{L}_{\mathrm{next}} = \emptyset$, and the \textbf{while} loop terminates.
Thus Algorithm~\ref{alg:packing} executes at most $L$ iterations of the \textbf{while} loop (depths $\delta = 1, \dots, L$), and invokes $\Split$ only at depths $\delta \in \{0, 1, \dots, L - 1\}$ (at most $L = \lceil \log k \rceil$ depths in total).

For each $\delta \in \{0, 1, \dots, L\}$, let $\mathcal{G}_\delta$ denote the event that the trial does not return \textsf{failure} at any depth $\le \delta$ and that every split executed at depths $0, 1, \dots, \delta$ returns an optimal legal choice for every active request at that depth.
(If the \textbf{while} loop terminates before depth $\delta$ without returning \textsf{failure}, $\mathcal{G}_\delta$ holds.)

At depth $0$, Lemma~\ref{lem:split_correctness} guarantees that the root split produces an optimal legal choice $(A, B) \in \F(E', k)$ with probability at least $1 - N^{-b}$, so $\Pr[\neg \mathcal{G}_0] \le N^{-b}$.

Now fix any depth $\delta \in \{1, \dots, L - 1\}$ and condition on any execution history prior to depth $\delta$ for which $\mathcal{G}_{\delta - 1}$ holds.
Under this event, every request $(S, d) \in \mathcal{L}$ admits a complete partition into $d$ edge-disjoint forests; in particular, its elementary cases ($|S| \le d$ in Line~\ref{line:pack_singleton} and $d = 1$ in Line~\ref{line:pack_leaf}) succeed deterministically, and for every active request $(S_j, d_j) \in \mathcal{A}$, every optimal unit-profit legal choice $(A_j, B_j) \in \F(S_j, d_j)$ uses \emph{every} label of $S_j$ (so $A_j \cup B_j = S_j$).
If $\mathcal{A} = \emptyset$, then $\mathcal{G}_\delta$ holds with probability $1$.
Otherwise, consider the combined parallel split in Line~\ref{line:pack_parallel} over $\mathcal{A} = \{(S_1, d_1), \dots, (S_r, d_r)\}$.
Because $S_1, \dots, S_r$ are pairwise disjoint subsets of $E'$, their total choice ground set $B_\delta = \bigsqcup_{j = 1}^r (S_j \times \{L, R\})$ has size $|B_\delta| = 2\sum_{j = 1}^r |S_j| \le 2m \le N$.
Let the joint target family be the Cartesian product
\begin{equation*}
    \F_\delta = \F(S_1, d_1) \times \cdots \times \F(S_r, d_r) \subseteq 2^{B_\delta}.
\end{equation*}
Because the convex hull of a Cartesian product of finite sets is the Cartesian product of their convex hulls, we have
\begin{equation*}
    P(\F_\delta) = P\bigl(\F(S_1, d_1)\bigr) \times \cdots \times P\bigl(\F(S_r, d_r)\bigr).
\end{equation*}
In each round, computing one minimum-cost circulation on the disjoint union of the $r$ split networks minimizes the sum of costs across all $r$ components, so it is simultaneously optimal in each component and its total negated cost is at least $\max_{I \in \F_\delta} w(I)$ in every realization.
Because every branch of every component uses the \emph{exact same} step size $\alpha = 1 / (2K)$, applying Lemma~\ref{lem:scaled_update} and Lemma~\ref{lem:membership} to the coordinate block of each component $j$ (followed by Lemma~\ref{lem:split_polytope}) shows that the $j$-th block of $z_t$ belongs to $P(\F(S_j, d_j))$ for every $j = 1, \dots, r$, and hence $z_t \in P(\F_\delta)$.
Applying Lemma~\ref{lem:isolation_trial}(ii) directly to $\F_\delta$ bounds the conditional probability that \emph{any} split at depth $\delta$ fails (even under arbitrary joint tie-breaking by the flow solver) by $N^{-b}$.
Averaging over all histories in $\mathcal{G}_{\delta - 1}$ gives $\Pr[\mathcal{G}_{\delta - 1} \setminus \mathcal{G}_\delta] \le N^{-b}$.

Finally, at depth $\delta = L$, conditioned on $\mathcal{G}_{L - 1}$, every remaining request $(S, d) \in \mathcal{L}$ satisfies $d = 1$ (or $|S| \le d$) and admits a $d$-forest partition, so $\mathcal{A} = \emptyset$, all leaf checks succeed deterministically, and Line~\ref{line:pack_verify} also succeeds deterministically.
Hence $\Pr[\mathcal{G}_{L - 1} \setminus \mathcal{G}_L] = 0$, and $\mathcal{G}_L$ implies trial acceptance.
Since $2 \le k < |E'| \le m$ (so $m \ge 3$ and $N = 2m \ge 6$), the telescoping union bound yields
\begin{equation*}
    \Pr[\text{trial fails}]
    \le \Pr[\neg \mathcal{G}_L]
    = \Pr[\neg \mathcal{G}_0] + \sum_{\delta = 1}^{L - 1} \Pr[\mathcal{G}_{\delta - 1} \setminus \mathcal{G}_\delta]
    \le L \cdot N^{-b}
    = \lceil \log k \rceil N^{-b}.
\end{equation*}
For any fixed constant $c > 0$, choosing $b = \lceil c \rceil + 2$ ensures (using $\lceil \log k \rceil \le \lceil \log m \rceil \le 2m$) that the trial failure probability is at most
\begin{equation*}
    \frac{\lceil \log m \rceil}{(2m)^{\lceil c \rceil + 2}}
    \le \frac{1}{(2m)^{\lceil c \rceil + 1}}
    \le \frac{1}{2 m^c},
\end{equation*}
which is in particular at most $1/2$.

\emph{Running time.}
At each of the at most $L = \lceil \log k \rceil$ split depths $\delta \in \{0, \dots, L - 1\}$, we omit isolated vertices separately in each request $(S_j, d_j)$ in $O(|S_j| \log(2|S_j|))$ time, so the total size of the disjoint-union split network is $\sum_j O(|S_j| \log(2|S_j|)) = O(m \log(2m))$.
Each split depth executes $t = O(\log^2(2m))$ rounds, making $O(\log^2(2m))$ calls to Theorem~\ref{thm:mincost_flow} on networks of size $O(m \log(2m))$ with polynomially bounded integer capacities and costs, plus $O(\log(2m))$ linear passes per round for Lemma~\ref{lem:scaled_update} (with no additional flow calls).
The final leaf-checking depth $\delta = L$ and Line~\ref{line:pack_verify} take $O(m)$ time.
Summing over all $L = O(\log(2k))$ split depths, the total deterministic flow and pass work in a single trial is $O(\log(2k) \log^2(2m)) \cdot m^{1 + o(1)} = m^{1 + o(1)}$.
Across a single trial, each split depth has at most $m$ active requests (since every active request has $|S_j| > d_j \ge 2$ and the sets $S_j$ are disjoint), so Lemma~\ref{lem:scaled_update} performs at most $M_{\mathrm{coin}} \le 2 m t L = O(m \log^3(2m))$ exact coin calls; each call takes fewer than $2$ draws in expectation, and by a union bound the probability that any call exceeds $\lceil \log(2 M_{\mathrm{coin}} m^c) \rceil = O(\log(2m))$ draws is at most $\frac{1}{2} m^{-c}$.
Combining this with the trial failure probability $\le \frac{1}{2} m^{-c}$, the very first trial succeeds within $m^{1 + o(1)}$ time with probability at least $1 - m^{-c}$.
Moreover, because independent trials are repeated until success and each trial has expected running time $m^{1 + o(1)}$ and succeeds with probability at least $1/2$, Wald's identity gives an expected running time of $m^{1 + o(1)}$.
\end{proof}

\subsection{Arbitrary real costs, real weights, and spanning tree packing} \label{subsec:real_costs}

We now complete the proof of Theorem~\ref{thm:packing} by extending from polynomially bounded integer profits to arbitrary real costs (accessed by unit-time pairwise comparisons) and arbitrary real weights (accessed by unit-time comparisons between weights and with $0$).

\begin{proof}[Proof of Theorem~\ref{thm:packing} (arbitrary real costs and weights)]
Recall from Section~\ref{sec:preliminaries} that the subsets of $E$ partitionable into $k$ edge-disjoint forests form the independent sets $\I^{(k)}$ of the $k$-fold union $\M^{(k)}$ of the graphic matroid of $G$~\cite[Chapters~42 and~51]{schrijver2003combinatorial}.
Let $r^{(k)}$ denote the rank function of $\M^{(k)}$.

\emph{Minimum total cost among maximum-cardinality packings.}
Given arbitrary real edge costs $c_e \in \bR$ ($e \in E$) accessed by pairwise comparison, sort the edges in $O(m \log(2m))$ time as $e_1, e_2, \dots, e_m$ so that $c(e_1) \le c(e_2) \le \cdots \le c(e_m)$ (breaking ties arbitrarily).
Following the rank-ordering integerization used by Gabow and Westermann~\cite[Section~3]{gabow1992forests} and Zhou~\cite[Section~6.2.2]{zhou2026minimum}, assign strictly positive integer profits
\begin{equation*}
    a(e_i) = m + 1 - i \qquad \text{for } i = 1, \dots, m,
\end{equation*}
which are bounded by $m$.
Let $E_j = \{e_1, \dots, e_j\}$ be the $j$-th prefix ($j = 1, \dots, m$).
For every subset $X \subseteq E$, summation by parts gives
\begin{equation*}
    a(X) = \sum_{e_i \in X} (m + 1 - i) = \sum_{j = 1}^{m} |X \cap E_j|.
\end{equation*}
Let $B^* \in \I^{(k)}$ be the basis of $\M^{(k)}$ constructed by the standard matroid greedy algorithm scanning $e_1, \dots, e_m$ in order.
By the matroid greedy property (Appendix~\ref{appendix:matroids}), $B^*$ attains the maximum possible rank on every prefix simultaneously: $|B^* \cap E_j| = r^{(k)}(E_j)$ for all $j = 1, \dots, m$.
On the other hand, every independent set $X \in \I^{(k)}$ satisfies $|X \cap E_j| \le r^{(k)}(E_j)$ for all $j = 1, \dots, m$, whence
\begin{equation*}
    a(X) = \sum_{j = 1}^{m} |X \cap E_j| \le \sum_{j = 1}^{m} r^{(k)}(E_j) = a(B^*).
\end{equation*}
Equality holds if and only if $|X \cap E_j| = r^{(k)}(E_j)$ for every $j = 1, \dots, m$, which uniquely determines $|X \cap \{e_j\}| = r^{(k)}(E_j) - r^{(k)}(E_{j - 1}) = |B^* \cap \{e_j\}|$ for every $j$ (with $E_0 = \emptyset$), forcing $X = B^*$.
Since the greedy basis $B^*$ minimizes the original real cost $c$ among all bases (i.e., maximum-cardinality independent sets) of $\M^{(k)}$, running the integer-profit algorithm with profits $a$ returns $B^*$ together with a $k$-forest partition of $B^*$ in $m^{1 + o(1)}$ time.

\emph{Maximum total real weight.}
Given arbitrary real weights $p_e \in \bR$ ($e \in E$) accessed by unit-time comparisons between weights and with $0$, first compare each $p_e$ against $0$ and discard all edges with $p_e < 0$ (which can never improve the weight of any packing), leaving $E_{\ge 0} \subseteq E$.
On $E_{\ge 0}$, define real costs $c_e = -p_e \le 0$ (comparing $c_e \le c_{e'}$ is equivalent to $p_e \ge p_{e'}$).
Because all remaining weights are nonnegative, every maximum-weight independent set in $\M^{(k)}|_{E_{\ge 0}}$ extends without loss of weight to a basis of $\M^{(k)}|_{E_{\ge 0}}$, and conversely every minimum-$c$-cost basis of $\M^{(k)}|_{E_{\ge 0}}$ maximizes $p$ over all independent sets of $\M^{(k)}$.
We then run the minimum-cost algorithm above on $(E_{\ge 0}, c)$ while retaining the \emph{original} global size bound $N = \max\{2, 2m\}$ (where $m = |E|$ is the input size before discarding negative-weight edges, handling elementary cases $|E_{\ge 0}| \le k$ or $k = 1$ deterministically).
Retaining $N = \max\{2, 2m\}$ ensures that even when $|E_{\ge 0}| \ll m$, the high-probability running time bound continues to hold with probability at least $1 - m^{-c}$ in terms of the original input size $m$.
This proves Theorem~\ref{thm:packing}.
\end{proof}

As an immediate application of Theorem~\ref{thm:packing}, we also obtain an almost-linear-time algorithm for constructive spanning-tree packing.

\begin{corollary}[Constructive spanning tree packing] \label{cor:tree_packing}
Given an undirected multigraph $G = (V, E)$ on $n \ge 2$ vertices with $m$ edges, a maximum-cardinality collection of edge-disjoint spanning trees of $G$ can be constructed in $m^{1 + o(1)}$ time (Las Vegas, in expectation and with high probability).
\end{corollary}

\begin{proof}
If $m < n - 1$, no spanning tree exists and we return $0$ spanning trees immediately.
Otherwise, $n \le m + 1$, and in an $n$-vertex graph $k$ edge-disjoint spanning trees exist if and only if the maximum size of a $k$-forest packing equals $k(n - 1)$, in which case every forest in an optimal packing has size $n - 1$ and is therefore a spanning tree.
Because existence of $k$ edge-disjoint spanning trees is monotone in $k \in \{0, 1, \dots, \lfloor m / (n - 1) \rfloor\}$, binary search over $k$ makes at most $\lceil \log(m + 1) \rceil \le m$ (for $m \ge 2$) calls to Theorem~\ref{thm:packing} with unit profits.
Since each call is Las Vegas, the sequence of binary search queries is deterministic; linearity of expectation gives expected time $m^{1 + o(1)}$, and a union bound over the at most $m$ calls (each run with failure exponent $c + 1$) preserves the $m^{1 + o(1)}$ time bound with probability at least $1 - m^{-c}$.
\end{proof}

% ============================================================================
% certificates.tex
% ============================================================================
\section{Optimality Certificates and Constructive Arboricity} \label{sec:certificates}

Both of our main algorithms yield deterministic optimality certificates directly from their final flows, allowing any verifier to check optimality without repeating the randomized algorithms.
For forest packing and constructive arboricity, we extract a dense vertex set from a minimum $s$--$t$ cut in the final root split network (Sections~\ref{subsec:dense_set} and~\ref{subsec:constructive_arb}).
For weighted graphic matroid intersection, we extract an integer price split $a_1 + a_2 = a$ from residual shortest-path potentials in the final coupled network (Section~\ref{subsec:price_split}).

\subsection{A dense vertex set from the final split} \label{subsec:dense_set}

Consider a loopless undirected multigraph $G = (V, E)$ with $m = |E| > 0$ edges and a forest budget $1 \le k \le m$.
Run the $k$-forest packing algorithm of Theorem~\ref{thm:packing} with unit original profits ($a_e = 1$ for all $e \in E$), keeping all $m$ edges of the loopless graph.
Let $F \subseteq E$ be the returned optimal edge set of size $h = |F|$.
The following lemma shows how to certify $h$---and, whenever $h < m$, produce a Nash-Williams dense vertex subset $U \subseteq V$---in linear time from the final root split flow.

\begin{lemma}[Dense vertex set certificate] \label{lem:dense_witness}
Let $G = (V, E)$ be a loopless multigraph with $m > 0$ edges, let $1 \le k \le m$, and let $h$ be the maximum cardinality of a $k$-forest packing in $G$.
\begin{enumerate}[(i)]
    \item If $k \ge 2$ and $h < m$ (so Algorithm~\ref{alg:packing} runs $\Split(E, k, \mathbf{1})$ at the root and retains its final split network and circulation $g^*$), then in $O(m \log(2m))$ deterministic time one can find a subset $J \subseteq E$ satisfying
    \begin{equation} \label{eq:packing_minmax_cert}
        h = m - |J| + k r_G(J),
    \end{equation}
    which certifies that $h$ is the optimum cardinality of a $k$-forest packing.
    \item For every $1 \le k \le m$ with $h < m$, one can find in $O(m \log(2m))$ deterministic time (given the saved root flow when $k \ge 2$, or directly when $k = 1$) a vertex subset $U \subseteq V$ with $|U| \ge 2$ such that
    \begin{equation} \label{eq:nw_witness}
        |E(G[U])| > k(|U| - 1).
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We first handle the elementary case $k = 1$ for~(ii).
When $k = 1$ and $h < m$, the graph $G$ is not a forest, so $G$ contains a cycle.
Running BFS/DFS in $O(m)$ time locates a connected component of $G$ containing a cycle; its vertex set $U$ satisfies $|U| \ge 2$ (as $G$ is loopless) and $|E(G[U])| \ge |U| > 1 \cdot (|U| - 1)$.

Now suppose $k \ge 2$ and $h < m$ (hence $k < m$, since $m$ singleton forests would cover all $m$ edges).
Consider the round-$(t - 1)$ root split network $\N_{\mathrm{last}} = \N_{\mathrm{split}}(T_L, T_R; u, v)$ (with $u = \lfloor k/2 \rfloor$, $v = k - u$, retained prior to the final update of $T_L, T_R$) and its optimal integral circulation $g^*$ from the last round of $\Split(E, k, \mathbf{1})$ in Algorithm~\ref{alg:packing}.
Let $D_{\mathrm{st}}$ be the $s$--$t$ flow network obtained by removing the return arc $(t, s)$ from $\N_{\mathrm{split}}(T_L, T_R; u, v)$, and let $g^*_{\mathrm{st}}$ be the restriction of $g^*$ to $D_{\mathrm{st}}$, which is an integral $s$--$t$ flow of value $h$.

\emph{Claim: $g^*_{\mathrm{st}}$ is a maximum $s$--$t$ flow in $D_{\mathrm{st}}$.}
Suppose for contradiction that $D_{\mathrm{st}}$ admits an $s$--$t$ flow of value strictly greater than $h$.
By integrality of capacities, $D_{\mathrm{st}}$ admits an integral $s$--$t$ flow of value $h' \ge h + 1$.
Because only the $m$ unit arcs $(s, j_e)$ leave $s$, we have $h' \le m < N + 1$, and each node $j_e$ receives at most $1$ unit of flow.
Adding back the return arc $(t, s)$ (of capacity $N + 1 > h'$) with flow $h'$ yields a feasible integral circulation in $\N_{\mathrm{split}}(T_L, T_R; u, v)$ selecting a disjoint choice pair $(A', B')$ of total original unit profit $a(A', B') = |A'| + |B'| = h' > h = a(A, B)$.
By Lemma~\ref{lem:isolation_trial}(i), the perturbed profits preserve strict comparisons of $a$, so $w(A', B') > w(A, B)$, contradicting that $g^*$ is a minimum-cost circulation in $\N_{\mathrm{split}}(T_L, T_R; u, v)$.
This proves the claim.

By the max-flow min-cut theorem, we can find a minimum $s$--$t$ cut $(S_{\near}, S_{\far})$ in $D_{\mathrm{st}}$ of capacity $h$ in $O(m \log(2m))$ time by computing the set $S_{\near}$ of vertices reachable from $s$ in the residual network of $g^*_{\mathrm{st}}$.
Because the cut has capacity $h \le m < N + 1$, \emph{no choice arc and no connector arc crosses from $S_{\near}$ to $S_{\far}$}, as every such arc has capacity $N + 1$.

Define
\begin{equation*}
    J = \{e \in E : j_e \in S_{\near}\}.
\end{equation*}
We lower-bound the capacity of the cut $(S_{\near}, S_{\far})$ by counting three disjoint sets of crossing arcs:
\begin{enumerate}[(1)]
    \item For every $e \in E \setminus J$, we have $s \in S_{\near}$ and $j_e \in S_{\far}$, so the unit arc $(s, j_e)$ crosses the cut. These arcs contribute $m - |J|$.
    \item For every $e \in J$, since $j_e \in S_{\near}$ and neither choice arc $(j_e, i_e^L)$ nor $(j_e, i_e^R)$ crosses the cut, both $i_e^L$ and $i_e^R$ lie in $S_{\near}$.
    Restricting $(S_{\near}, S_{\far})$ to $\N_u(T_L)$ (which has the same underlying directed graph and connectors as $\N(T_L)$, with capacity $u$ on every gate and output arc), no connector crosses, $t \in S_{\far}$, and $i_e^L \in S_{\near}$ for all $e \in J$.
    Applying the Cut Bound Lemma (Lemma~\ref{lem:cut_bound}) to $\N(T_L)$ shows that at least $r_G(J)$ gates and output arcs cross in $\N_u(T_L)$.
    Since each gate and output arc in $\N_u(T_L)$ has capacity $u$, they contribute at least $u r_G(J)$.
    \item Symmetrically, applying Lemma~\ref{lem:cut_bound} to $\N_v(T_R)$ shows that crossing gates and output arcs in $\N_v(T_R)$ contribute at least $v r_G(J)$.
\end{enumerate}
Summing these three disjoint contributions yields
\begin{equation} \label{eq:cut_lower}
    h = \capf(S_{\near}, S_{\far}) \ge (m - |J|) + u r_G(J) + v r_G(J) = m - |J| + k r_G(J).
\end{equation}
Conversely, every $k$-forest packing in $G$ contains at most $r_G(J)$ edges of $J$ per forest---hence at most $k r_G(J)$ edges of $J$ in total---and at most $m - |J|$ edges outside $J$, so $h \le m - |J| + k r_G(J)$.
Thus equality holds in~\eqref{eq:cut_lower}, establishing~\eqref{eq:packing_minmax_cert} and proving~(i).

Finally, to prove~(ii) when $h < m$, rearranging~\eqref{eq:packing_minmax_cert} gives
\begin{equation*}
    |J| - k r_G(J) = m - h > 0 \implies |J| > k r_G(J).
\end{equation*}
Let $U_1, \dots, U_q \subseteq V$ be the vertex sets of the connected components of the graph $(V, J)$.
Then $r_G(J) = \sum_{i = 1}^q (|U_i| - 1)$ and $|J| = \sum_{i = 1}^q |J \cap E(G[U_i])|$, so
\begin{equation*}
    \sum_{i = 1}^{q} |J \cap E(G[U_i])| > k \sum_{i = 1}^{q} (|U_i| - 1).
\end{equation*}
Therefore, there exists at least one connected component $U = U_i$ (found in $O(m)$ time by BFS/DFS on $(V, J)$) satisfying
\begin{equation*}
    |E(G[U])| \ge |J \cap E(G[U])| > k(|U| - 1).
\end{equation*}
Note that $|U| \ge 2$ automatically, because $G$ is loopless and a singleton vertex set would have $|E(G[U])| = 0 = k(|U| - 1)$.
\end{proof}

\begin{remark}
Inspecting the proof of Lemma~\ref{lem:dense_witness} shows that a deficiency ($h < m$) in the root relaxation alone already suffices to extract a valid Nash-Williams witness $U$ satisfying $|E(G[U])| > k(|U| - 1)$, without even running the deeper recursive splits.
\end{remark}

\subsection{Constructive arboricity (Proof of Theorem~\ref{thm:arboricity})} \label{subsec:constructive_arb}

We restate Theorem~\ref{thm:arboricity} and prove it by combining Theorem~\ref{thm:packing} and Lemma~\ref{lem:dense_witness} via binary search over the forest budget $k$.

\thmarboricity*

\begin{algorithm}[htbp]
    \caption{Constructive arboricity with Nash-Williams certificate}
    \label{alg:arboricity}
    \KwInput{A loopless undirected multigraph $G = (V, E)$ with $m$ edges.}
    \KwOutput{An optimal partition of $E$ into $a = \arb(G)$ forests, and (if $m > 0$) a dense subset $U \subseteq V$ with $|U| \ge 2$ and $|E(G[U])| > (a - 1)(|U| - 1)$.}
    \If{$m = 0$}{
        \Return{empty partition ($a = 0$)}
    }
    Initialize $\ell \gets 0$ with witness $U \gets \{u, v\}$ for an arbitrary edge $uv \in E$. \\
    Initialize $r \gets m$ with partition $\mathcal{P}$ consisting of $m$ singleton forests. \\
    \While{$r - \ell > 1$}{
        Set $k \gets \lfloor (\ell + r) / 2 \rfloor$. \\
        Run Theorem~\ref{thm:packing} on $G$ with budget $k$ and unit profits to obtain an optimal $k$-forest packing $\mathcal{P}_k$ covering $h$ edges (together with the saved root flow when $k \ge 2$). \label{line:arb_pack} \\
        \If{$h = m$}{
            Set $r \gets k$ and $\mathcal{P} \gets \mathcal{P}_k$.
        }
        \Else{
            Extract a dense vertex subset $U_k \subseteq V$ using Lemma~\ref{lem:dense_witness}(ii). \label{line:arb_witness} \\
            Set $\ell \gets k$ and $U \gets U_k$.
        }
    }
    \Return{$a = r$, partition $\mathcal{P}$, and witness $U$}
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:arboricity}]
Algorithm~\ref{alg:arboricity} handles $m = 0$ directly.
For $m > 0$, feasibility of partitioning $E$ into $k$ forests is monotone in $k$: $0$ forests never suffice (witnessed by the two endpoints $U = \{u, v\}$ of any edge, since $|E(G[U])| \ge 1 > 0 \cdot (2 - 1)$), and $m$ singleton forests always suffice.
Throughout the \textbf{while} loop, Algorithm~\ref{alg:arboricity} maintains the invariant that:
\begin{enumerate}[(1)]
    \item $\mathcal{P}$ is a valid partition of $E$ into $r$ edge-disjoint forests, and
    \item $U \subseteq V$ satisfies $|U| \ge 2$ and $|E(G[U])| > \ell(|U| - 1)$, certifying that $\ell$ forests do not suffice.
\end{enumerate}
Upon termination, $r - \ell = 1$, so $a := r = \arb(G)$, $\mathcal{P}$ is an optimal partition of $E$ into $a$ forests, and $U$ satisfies $|E(G[U])| > (a - 1)(|U| - 1)$.
Both $\mathcal{P}$ and $U$ can be verified deterministically in $O(m)$ time by graph searches.

For the running time, the \textbf{while} loop performs at most $\lceil \log m \rceil = O(\log(2m))$ iterations.
Crucially, because Theorem~\ref{thm:packing} is Las Vegas, every call in Line~\ref{line:arb_pack} returns the \emph{exact} maximum packing cardinality $h$ for budget $k$; consequently, the sequence of tested values $k$ in the binary search is completely deterministic and independent of the random coins.
By linearity of expectation over the at most $\lceil \log m \rceil$ calls, the expected running time is $O(\log(2m)) \cdot m^{1 + o(1)} = m^{1 + o(1)}$.
For the high-probability bound, given any fixed $c > 0$, we parameterize each call to Theorem~\ref{thm:packing} with failure exponent $c + 1$ so that each call finishes in $m^{1 + o(1)}$ time with probability at least $1 - m^{-(c + 1)}$ (for $m \ge 2$).
By a union bound over the at most $\lceil \log m \rceil \le m$ iterations, all calls succeed within $m^{1 + o(1)}$ time with probability at least $1 - \lceil \log m \rceil m^{-(c + 1)} \ge 1 - m^{-c}$.
Each witness extraction in Line~\ref{line:arb_witness} takes $O(m \log(2m))$ deterministic time by Lemma~\ref{lem:dense_witness}.
This completes the proof of Theorem~\ref{thm:arboricity}.
\end{proof}

\subsection{A price split from the final circulation (Certificate claim of Theorem~\ref{thm:intersection})} \label{subsec:price_split}

We now prove the certificate claim of Theorem~\ref{thm:intersection}: within the same $m^{1 + o(1)}$ time bound, we construct an integral weight splitting in the sense of Frank~\cite{frank1981weighted}---namely integral weights $a_1, a_2 : E \to \bZ$ with $a_1 + a_2 = a$ such that the returned optimal common forest $F$ is a maximum-weight forest under $a_i$ in $G_i$ for both $i \in \{1, 2\}$.

If the preprocessed edge set $E'$ from Section~\ref{sec:intersection} is empty, then $F = \emptyset$ and we simply assign the weights of removed loops and negative-weight labels as described at the end of the proof below.
Assume therefore that $E' \neq \emptyset$, and recall that Algorithm~\ref{alg:intersection} retains the round-$(t - 1)$ coupled network $\N_{\mathrm{last}} = \N(T_1, T_2)$ (prior to the final update of $T_1, T_2$) and its integral optimal circulation $g^*$ corresponding to the accepted common forest $F \subseteq E'$.

\subparagraph*{Forming the residual graph under the original costs.}
Modify the final network $\N(T_1, T_2)$ as follows:
\begin{enumerate}[(1)]
    \item Identify the two terminals $s$ and $t$ into a single terminal vertex $o$, and discard the return arc $(t, s)$.
    \item Restore the original cost $-a_e$ on each central label arc $(i_e^1, i_e^2)$ for $e \in E'$ (keeping cost $0$ on all other arcs).
\end{enumerate}
Call this modified network $D_o$.
We first verify that $g^*$ (restricted to the remaining arcs) is still a minimum-cost circulation in $D_o$.
Indeed, in $\N(T_1, T_2)$, the return arc $(t, s)$ carried flow $|F|$ (matching both the outflow from $s$ into $\N(T_1)^{\rev}$ and the inflow into $t$ from $\N(T_2)$), and its capacity $N + 1 > |E'|$ was redundant because every flow leaving $s$ must pass through the $|E'|$ unit-capacity central arcs.
Thus merging $s, t$ into $o$ and discarding $(t, s)$ preserves the exact set of feasible circulations on all other arcs.
Moreover, because $\N(T_1)^{\rev}$ and $\N(T_2)$ are acyclic and all central arcs go from side $1$ to side $2$, every integral circulation in $D_o$ selects a simultaneously routable set $F' \subseteq E'$ and has cost $-a(F')$.
Since $g^*$ minimized $-w(F')$ over all simultaneously routable sets and $w$ preserves strict comparisons of $a$ (Lemma~\ref{lem:isolation_trial}(i)), $g^*$ minimizes $-a(F')$ over all integral circulations; because the circulation polytope has integral vertices, $g^*$ is a minimum-cost circulation in $D_o$ under the original costs.

Let $D_{\res}$ be the residual graph of $g^*$ in $D_o$ with respect to the restored original costs: for each arc $(x, y)$ of $D_o$ with cost $c(x, y)$ and capacity $u(x, y)$, include a forward arc $(x, y)$ of cost $c(x, y)$ if $g^*(x, y) < u(x, y)$, and a backward arc $(y, x)$ of cost $-c(x, y)$ if $g^*(x, y) > 0$.
By optimality of $g^*$, the residual graph $D_{\res}$ contains no negative-cost directed cycle.

\subparagraph*{Computing integral potentials via one minimum-cost flow call.}
We need integral vertex potentials $\pi : V(D_{\res}) \to \bZ$ normalized by $\pi(o) = 0$ such that every residual arc $(x, y)$ of cost $c_{\res}(x, y)$ satisfies
\begin{equation} \label{eq:potential_valid}
    c_{\res}(x, y) + \pi(x) - \pi(y) \ge 0.
\end{equation}
The following lemma computes such potentials deterministically in $m^{1 + o(1)}$ time using a single additional call to Theorem~\ref{thm:mincost_flow}.

\begin{lemma}[Shortest-path potentials via one minimum-cost flow] \label{lem:potentials}
Let $D_{\res}$ be a directed multigraph with $p = |V(D_{\res})| = O(m \log(2m))$ vertices, $O(m \log(2m))$ arcs, polynomially bounded integral arc costs, and no negative-cost directed cycles, and fix a reference vertex $o \in V(D_{\res})$.
In $m^{1 + o(1)}$ deterministic time, one can compute integral potentials $\pi : V(D_{\res}) \to \bZ$ with $\pi(o) = 0$ satisfying~\eqref{eq:potential_valid} on every arc of $D_{\res}$.
\end{lemma}

\begin{proof}
Construct an augmented network $D^+$ from $D_{\res}$ by adding a new super-source vertex $s^*$ and a zero-cost arc $(s^*, v)$ for every $v \in V(D_{\res})$.
Assign capacity $p$ to every arc of $D^+$ (both original residual arcs and the $p$ new arcs), assign supply $p$ (demand $-p$) at $s^*$, and assign demand $1$ at every $v \in V(D_{\res})$.

For each $v \in V(D_{\res})$, let $\dist(v)$ denote the shortest-path distance from $s^*$ to $v$ in $D^+$ (with $\dist(s^*) = 0$).
Because every $v$ is reachable from $s^*$ via $(s^*, v)$ and $D_{\res}$ has no negative cycles, $\dist(v)$ is finite, integral, and achieved by a simple path of at most $p$ arcs; hence $|\dist(v)|$ is polynomially bounded in $m$, and every arc $(x, y)$ of $D^+$ satisfies $c(x, y) + \dist(x) - \dist(y) \ge 0$.

Now consider any feasible flow $f$ in $D^+$ meeting the supplies and demands.
Summing $c(x, y) f(x, y) \ge (\dist(y) - \dist(x)) f(x, y)$ over all arcs $(x, y)$ of $D^+$ and using flow conservation gives
\begin{align}
    \sum_{(x, y)} c(x, y) f(x, y)
    &\ge \sum_{(x, y)} \bigl(\dist(y) - \dist(x)\bigr) f(x, y) \notag \\
    &= \sum_{v \in V(D_{\res})} 1 \cdot \dist(v) - p \cdot \dist(s^*)
    = \sum_{v \in V(D_{\res})} \dist(v). \label{eq:pot_lower}
\end{align}
On the other hand, sending $1$ unit of flow from $s^*$ to each $v \in V(D_{\res})$ along a shortest $s^*$--$v$ path puts at most $p$ units of flow on any arc (so it respects all capacities) and attains cost $\sum_{v} \dist(v)$.
Hence the minimum cost of a feasible flow in $D^+$ equals $\sum_v \dist(v)$.

Compute an exact integral minimum-cost flow $f^*$ in $D^+$ using Theorem~\ref{thm:mincost_flow} in $m^{1 + o(1)}$ time.
Because $f^*$ achieves equality in~\eqref{eq:pot_lower}, every arc $(x, y)$ in its positive support $A^+ = \{(x, y) : f^*(x, y) > 0\}$ must be \emph{tight} for $\dist$:
\begin{equation} \label{eq:tight_arc}
    c(x, y) + \dist(x) - \dist(y) = 0 \qquad \text{for every } (x, y) \in A^+.
\end{equation}
Moreover, every vertex $v \in V(D_{\res})$ is reachable from $s^*$ using arcs in $A^+$: if the set $U_{\mathrm{unreach}} \subseteq V(D_{\res})$ of vertices unreachable from $s^*$ in $A^+$ were nonempty, no arc of $A^+$ would enter $U_{\mathrm{unreach}}$, so the net inflow into $U_{\mathrm{unreach}}$ would be nonpositive, contradicting its strictly positive total demand $|U_{\mathrm{unreach}}| \ge 1$.

Finally, run a linear-time search (BFS/DFS) from $s^*$ in $A^+$ to obtain a directed spanning tree rooted at $s^*$.
Summing the arc costs along each tree path from $s^*$ to $v$ recovers $\dist(v)$ exactly by telescoping~\eqref{eq:tight_arc}.
Setting $\pi(v) = \dist(v) - \dist(o)$ yields integral potentials with $\pi(o) = 0$ satisfying $c_{\res}(x, y) + \pi(x) - \pi(y) = c_{\res}(x, y) + \dist(x) - \dist(y) \ge 0$ on every arc of $D_{\res}$.
\end{proof}

\subparagraph*{Constructing and verifying the price split.}
We now finish the proof of the certificate claim of Theorem~\ref{thm:intersection}.

\begin{proof}[Proof of Theorem~\ref{thm:intersection} (price-split certificate)]
Compute integral potentials $\pi : V(D_{\res}) \to \bZ$ with $\pi(o) = 0$ using Lemma~\ref{lem:potentials} in $m^{1 + o(1)}$ time.
For every original arc $(x, y)$ of $D_o$ with cost $c(x, y)$ and capacity $u(x, y)$, define its reduced cost $c_\pi(x, y) := c(x, y) + \pi(x) - \pi(y)$.
By~\eqref{eq:potential_valid}:
\begin{itemize}
    \item if $g^*(x, y) = 0$, then $(x, y) \in D_{\res}$, so $c_\pi(x, y) \ge 0$;
    \item if $0 < g^*(x, y) < u(x, y)$, then both $(x, y)$ and $(y, x)$ lie in $D_{\res}$, so $c_\pi(x, y) = 0$;
    \item if $g^*(x, y) = u(x, y)$, then $(y, x) \in D_{\res}$, so $-c(x, y) + \pi(y) - \pi(x) \ge 0$, i.e., $c_\pi(x, y) \le 0$.
\end{itemize}
In all three cases, $g^*(x, y)$ minimizes the linear function $f \mapsto c_\pi(x, y) \cdot f$ over the entire capacity interval $[0, u(x, y)]$:
\begin{equation} \label{eq:coord_rc}
    c_\pi(x, y) \cdot g^*(x, y) \le c_\pi(x, y) \cdot f(x, y) \qquad \text{for every } f(x, y) \in [0, u(x, y)].
\end{equation}

For each retained label $e \in E'$, define the integral prices
\begin{equation*}
    d_1(e) = \pi(i_e^1), \qquad d_2(e) = -\pi(i_e^2).
\end{equation*}
We claim that for each side $i \in \{1, 2\}$, the accepted common forest $F$ maximizes $d_i$ over all sets $H \subseteq E'$ routable in $\N(T_i)$.
\begin{itemize}
    \item \emph{Side $1$:} Let $A_1$ be the arc set of $\N(T_1)^{\rev}$ inside $D_o$; every arc $(x, y) \in A_1$ has cost $0$, so $c_\pi(x, y) = \pi(x) - \pi(y)$.
    For any set $H \subseteq E'$ routable in $\N(T_1)$, reversing its routing gives a flow $f_1$ on $A_1$ with net outflow $|H|$ at $o$, net inflow $1$ at $i_e^1$ for each $e \in H$, and conservation at all other vertices.
    Summing $c_\pi(x, y) f_1(x, y)$ over $A_1$ telescopes to
    \begin{equation*}
        \sum_{(x, y) \in A_1} \bigl(\pi(x) - \pi(y)\bigr) f_1(x, y)
        = \pi(o) |H| - \sum_{e \in H} \pi(i_e^1)
        = -d_1(H),
    \end{equation*}
    using $\pi(o) = 0$.
    Summing~\eqref{eq:coord_rc} over $(x, y) \in A_1$ therefore yields $-d_1(F) \le -d_1(H)$, i.e., $d_1(F) \ge d_1(H)$.
    \item \emph{Side $2$:} Let $A_2$ be the arc set of $\N(T_2)$ inside $D_o$; again every $(x, y) \in A_2$ has $c_\pi(x, y) = \pi(x) - \pi(y)$.
    For any routing $f_2$ of $H \subseteq E'$ in $\N(T_2)$ (net outflow $1$ at $i_e^2$ for $e \in H$, net inflow $|H|$ at $o$),
    \begin{equation*}
        \sum_{(x, y) \in A_2} \bigl(\pi(x) - \pi(y)\bigr) f_2(x, y)
        = \sum_{e \in H} \pi(i_e^2) - \pi(o) |H|
        = -d_2(H).
    \end{equation*}
    Summing~\eqref{eq:coord_rc} over $(x, y) \in A_2$ gives $-d_2(F) \le -d_2(H)$, i.e., $d_2(F) \ge d_2(H)$.
\end{itemize}

In particular, for any $e \in F$, dropping the routing path of $e$ shows that $F \setminus \{e\}$ is also routable on side $i$, so $d_i(F) \ge d_i(F \setminus \{e\})$, whence $d_i(e) \ge 0$ for all $e \in F$ and $i \in \{1, 2\}$.
Define $d_i^+(e) = \max\{0, d_i(e)\}$.
Because routability is downward closed, for any set $H \subseteq E'$ routable on side $i$, the subset $H^+ = \{e \in H : d_i(e) > 0\}$ is also routable and satisfies
\begin{equation*}
    d_i^+(H) = d_i(H^+) \le d_i(F) = d_i^+(F).
\end{equation*}
Thus $F$ maximizes $d_i^+$ over all sets routable on side $i$.

Next, examine the central label arc $(i_e^1, i_e^2)$ for each $e \in E'$.
Its reduced cost is
\begin{equation*}
    c_\pi(i_e^1, i_e^2) = -a_e + \pi(i_e^1) - \pi(i_e^2) = -a_e + d_1(e) + d_2(e).
\end{equation*}
\begin{itemize}
    \item If $e \in F$ (so $g^*(i_e^1, i_e^2) = 1$), then $-a_e + d_1(e) + d_2(e) \le 0$. Since $d_1(e), d_2(e) \ge 0$, we have $d_1^+(e) + d_2^+(e) \le a_e$.
    \item If $e \in E' \setminus F$ (so $g^*(i_e^1, i_e^2) = 0$), then $-a_e + d_1(e) + d_2(e) \ge 0$, whence $d_1^+(e) + d_2^+(e) \ge d_1(e) + d_2(e) \ge a_e$.
\end{itemize}
Now define, for every $e \in E'$,
\begin{equation*}
    a_1(e) = \min\bigl\{a_e,\; d_1^+(e)\bigr\}, \qquad a_2(e) = a_e - a_1(e).
\end{equation*}
Clearly $a_1(e), a_2(e) \in \bZ$ and $a_1(e) + a_2(e) = a_e$.
Moreover, we check that $a_i(e) \ge d_i^+(e)$ for every $e \in F$ and $a_i(e) \le d_i^+(e)$ for every $e \in E' \setminus F$:
\begin{itemize}
    \item For $e \in F$: since $0 \le d_1^+(e) \le a_e - d_2^+(e) \le a_e$, we get $a_1(e) = d_1^+(e)$ and $a_2(e) = a_e - d_1^+(e) \ge d_2^+(e)$.
    \item For $e \in E' \setminus F$: immediately $a_1(e) = \min\{a_e, d_1^+(e)\} \le d_1^+(e)$, and $a_2(e) = \max\{0, a_e - d_1^+(e)\} \le d_2^+(e)$ since both $0 \le d_2^+(e)$ and $a_e - d_1^+(e) \le d_2^+(e)$.
\end{itemize}
Consequently, for any forest $I$ in $G'_i$ (which is routable on side $i$ by Corollary~\ref{cor:forest_routable}),
\begin{equation*}
    a_i(F) - a_i(I) = a_i(F \setminus I) - a_i(I \setminus F) \ge d_i^+(F \setminus I) - d_i^+(I \setminus F) = d_i^+(F) - d_i^+(I) \ge 0.
\end{equation*}
Since $F$ itself is a forest in $G'_i$, $F$ is a maximum-weight forest under $a_i$ in $G'_i$ for both $i \in \{1, 2\}$.

Finally, we restore all labels discarded during preprocessing in Section~\ref{sec:intersection}:
\begin{itemize}
    \item For each label $e \in E \setminus E'$ that is a loop in $G_1$, set $a_1(e) = a_e$ and $a_2(e) = 0$; otherwise, if $e$ is a loop in $G_2$, set $a_1(e) = 0$ and $a_2(e) = a_e$.
    No forest on the side where $e$ is a loop can include $e$, and assigning weight $0$ on the other side cannot increase the maximum weight of any forest there.
    \item For each remaining discarded label $e \in E \setminus E'$ (not a loop on either side, with $a_e < 0$), set $a_1(e) = a_e < 0$ and $a_2(e) = 0$.
    Neither a negative weight nor a zero weight can increase the maximum forest weight on either side.
\end{itemize}
Thus $a_1 + a_2 = a$ holds on all of $E$, and $F$ is a maximum-weight forest under $a_i$ in $G_i$ for both $i \in \{1, 2\}$.
The extra work beyond Algorithm~\ref{alg:intersection} is one minimum-cost flow call (Lemma~\ref{lem:potentials}) plus $O(m \log(2m))$ deterministic work, preserving the $m^{1 + o(1)}$ running time.
\end{proof}

\begin{remark}[Edmonds' min--max partition and deterministic verification]
When the input has unit profits ($a_e = 1$ for all $e \in E$), integrality of $d_1^+(e) \ge 0$ forces $a_1(e) = \min\{1, d_1^+(e)\} \in \{0, 1\}$ and $a_2(e) = 1 - a_1(e) \in \{0, 1\}$ for every $e \in E'$, while the loop restoration above sets $(a_1(e), a_2(e)) \in \{(1, 0), (0, 1)\}$ for every loop $e \in E \setminus E'$.
The sets $E_i = \{e \in E : a_i(e) = 1\}$ therefore partition all of $E$ and yield an Edmonds min--max certificate $|F| = r_{G_1}(E_1) + r_{G_2}(E_2)$.
For general weights $a$, sorting the labels in nonincreasing order of $a_1$ and of $a_2$ and running two greedy maximum-weight forest computations (skipping loops and nonpositive-weight edges) verifies the price split deterministically in $O(m \log(2m))$ time.
\end{remark}

% ============================================================================
% extensions.tex
% ============================================================================
\section{Intersecting Two Unions of Graphic Matroids and Application to Arborescences} \label{sec:extensions}

In this section, we combine our graphic matroid intersection algorithm (Section~\ref{sec:intersection}) with our scaled routing networks and forest-packing algorithm (Section~\ref{sec:packing}) to prove Corollary~\ref{cor:union_intersection}, allowing an arbitrary separate forest budget on each side of an intersection.
We then apply Corollary~\ref{cor:union_intersection} to find a minimum-cost union of $k$ arc-disjoint spanning out-arborescences in a directed multigraph in $m^{1 + o(1)}$ time.

\corunionintersection*

Note that the two partitions in Corollary~\ref{cor:union_intersection} are completely independent: a selected label $e \in F$ may be assigned different forest indices in $G_1$ and in $G_2$.

We first record the polytopal characterization of the $k$-fold union of a graphic matroid.

\begin{lemma}[Polytope of a $k$-fold graphic matroid union] \label{lem:union_polytope}
Let $G = (V, E)$ be a loopless multigraph with forest polytope $P = P(\I(G))$, and let $k \ge 1$ be an integer.
Then the independence polytope of the $k$-fold union $\M^{(k)} = (E, \I^{(k)})$ of the graphic matroid of $G$ is
\begin{equation*}
    Q = k P \cap [0, 1]^E.
\end{equation*}
\end{lemma}

\begin{proof}
Every set $F \in \I^{(k)}$ is a disjoint union of $k$ forests $I_1, \dots, I_k$, so $\chi_F = \sum_{j = 1}^k \chi_{I_j} \in k P$ and $\chi_F \in \{0, 1\}^E \subseteq [0, 1]^E$; by convexity, $P(\I^{(k)}) \subseteq k P \cap [0, 1]^E$.
For the reverse inclusion, take any $x \in k P \cap [0, 1]^E$.
As in the proof of Lemma~\ref{lem:split_polytope}, form $k$ disjoint copies of $E$ and assign value $x_e / k$ to every copy of $e$.
Since $x / k \in P$, this vector lies in the independence polytope of the direct sum of $k$ copies of the graphic matroid of $G$; and since $k \cdot (x_e / k) = x_e \le 1$, it also lies in the partition matroid polytope allowing at most one copy of each $e \in E$.
By Theorem~\ref{thm:edmonds_polytope}, it is a convex combination of common independent sets, and projecting each common independent set back to $E$ expresses $x$ as a convex combination of incidence vectors in $\I^{(k)}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:union_intersection}]
As in Section~\ref{sec:intersection}, discard every label that is a loop in $G_1$ or $G_2$ or has negative weight $a_e < 0$, and omit isolated vertices on each side, leaving loopless graphs $G'_1 = (V'_1, E')$ and $G'_2 = (V'_2, E')$ with $a \ge 0$.
Handle $E' = \emptyset$ directly.
Set the global size bound $N = \max\{2, 2m\}$, and let $P_i$ be the forest polytope of $G'_i$ and $\I_i^{(k_i)}$ be the $k_i$-fold union of its graphic matroid ($i \in \{1, 2\}$).
Since each $k_i$-fold union is a matroid, Lemma~\ref{lem:union_polytope} and Edmonds' intersection theorem (Theorem~\ref{thm:edmonds_polytope}) characterize the target polytope as
\begin{equation*}
    P\bigl(\I_1^{(k_1)} \cap \I_2^{(k_2)}\bigr) = Q_1 \cap Q_2 = k_1 P_1 \cap k_2 P_2 \cap [0, 1]^{E'}.
\end{equation*}

We modify one trial of Algorithm~\ref{alg:intersection} as follows:
\begin{itemize}
    \item Replace $\N(T_1)^{\rev}$ by the reversed scaled network $\N_{k_1}(T_1)^{\rev}$ and replace $\N(T_2)$ by the forward scaled network $\N_{k_2}(T_2)$, while \emph{retaining capacity $1$} on every central label arc $(i_e^1, i_e^2)$ of cost $-w_e$.
    \item Set $\alpha = 1 / (2K)$ and choose the trial length $t$ by~\eqref{eq:trial_length} for this $\alpha$.
    \item In each round, build $\N_{\mathrm{last}}$ using the current $T_1, T_2$, compute an integral minimum-cost circulation $g$ in $\N_{\mathrm{last}}$ using Theorem~\ref{thm:mincost_flow}, read the selected set $F_s \subseteq E'$ and the two induced scaled routings $g_1$ (in $\N_{k_1}(T_1)$) and $g_2$ (in $\N_{k_2}(T_2)$), and update $T_1$ and $T_2$ using the scaled update of Lemma~\ref{lem:scaled_update} (which uses the \emph{same} step size $\alpha = 1 / (2K)$ on both sides).
\end{itemize}
Every common feasible set $I \in \I_1^{(k_1)} \cap \I_2^{(k_2)}$ is routable in both $\N_{k_1}(T_1)$ and $\N_{k_2}(T_2)$ and therefore yields a feasible integral circulation of cost $-w(I)$, so $w(F_s) \ge \max_{I \in \I_1^{(k_1)} \cap \I_2^{(k_2)}} w(I)$ in every round.
By Lemma~\ref{lem:scaled_update} and Lemma~\ref{lem:membership} applied to the state vectors $k_1 \chi_{T_1} \in k_1 P_1$ and $k_2 \chi_{T_2} \in k_2 P_2$ with $\alpha = 1 / (2K)$, the vector $z_t$ in~\eqref{eq:zt_membership} satisfies $z_t \in k_1 P_1 \cap k_2 P_2$.
Moreover, because each central label arc has capacity $1$, $\chi_{F_s} \in \{0, 1\}^{E'}$ in every round, and the coefficients of $z_t$ sum to $1 - q^t \le 1$, so $z_t \in [0, 1]^{E'}$ as well.
Hence $z_t \in Q_1 \cap Q_2 = P(\I_1^{(k_1)} \cap \I_2^{(k_2)})$, and Lemma~\ref{lem:isolation_trial}(ii) guarantees that the last candidate $F = F_{t - 1}$ equals the unique optimal set $I^*$ with probability at least $1 - N^{-b}$.

\emph{Las Vegas verification and partitions.}
To verify the last candidate $F$ and simultaneously construct both partitions, apply Theorem~\ref{thm:packing} with unit profits and budget $k_i$ to the restriction $G'_i[F]$ for each $i \in \{1, 2\}$ (handling $|F| \le k_i$ directly with singleton forests).
Use the original global size bound $N = \max\{2, 2m\}$ inside both calls to Theorem~\ref{thm:packing} so that their high-probability guarantees refer to the original size $m$.
If both packings cover all of $F$, accept and return $F$ together with both partitions (also retaining the round-$(t - 1)$ coupled network $\N_{\mathrm{last}}$ prior to the final update of $T_1, T_2$ and its optimal circulation $g^*$); otherwise restart a fresh independent trial.

Whenever a trial is accepted, $F \in \I_1^{(k_1)} \cap \I_2^{(k_2)}$ is certified feasible by the two explicit partitions, and its perturbed profit achieves the relaxation upper bound, certifying optimality for the original weights $a$ by Remark~\ref{rem:las_vegas_cert}.
For any fixed constant $c > 0$, choose $b = \lceil c \rceil + 2$ in the main rounds and run each verification call to Theorem~\ref{thm:packing} with failure exponent $c + 2$ (using the global size bound $N = \max\{2, 2m\}$).
For $m \ge 2$, the first trial fails to output $I^*$ in the main rounds with probability at most $N^{-b} = (2m)^{-(\lceil c \rceil + 2)} \le \frac{1}{4} m^{-c}$, the $O(\log^2(2m))$ exact coin calls of Lemma~\ref{lem:scaled_update} exceed $O(\log(2m))$ draws with probability at most $\frac{1}{4} m^{-c}$, and each of the two verification calls exceeds $m^{1 + o(1)}$ time with probability at most $m^{-(c + 2)} \le \frac{1}{4} m^{-c}$.
By a union bound, the first trial succeeds within $m^{1 + o(1)}$ time with probability at least $1 - m^{-c}$.
Moreover, conditioned on any candidate $F$ produced by the main rounds, the two Las Vegas calls to Theorem~\ref{thm:packing} use fresh randomness and take expected time $m^{1 + o(1)}$, so each independent trial has expected running time $m^{1 + o(1)}$ and succeeds with probability at least $1 - N^{-b} \ge 1/2$.
By Wald's identity, the expected running time until acceptance is $m^{1 + o(1)}$.
\end{proof}

\subsection{Application to minimum-cost \texorpdfstring{$k$}{k}-arborescence unions} \label{subsec:arborescence}

We conclude this section with an application of Corollary~\ref{cor:union_intersection} to directed graphs, using Edmonds' matroid-intersection formulation of $k$-arborescence packing~\cite{edmonds1973branchings, edmonds1975some} (see also~\cite{zhou2026minimum}).

\begin{corollary}[Minimum-cost union of $k$ spanning out-arborescences] \label{cor:arborescence_union}
Given a directed multigraph $D = (V, A)$ on $n \ge 2$ vertices with $m = |A|$ arcs, a root $r \in V$, an integer $1 \le k \le m$, and polynomially bounded integral arc costs $c \in \bZ^A$, one can in $m^{1 + o(1)}$ time (Las Vegas, in expectation and with high probability) either:
\begin{enumerate}[(i)]
    \item find a minimum-cost subset $F \subseteq A$ that is the union of $k$ arc-disjoint spanning out-arborescences rooted at $r$ (together with two $k$-forest partitions certifying Edmonds' branching condition), or
    \item return a nonempty vertex subset $U \subseteq V \setminus \{r\}$ with strictly fewer than $k$ arcs of $D$ entering $U$, certifying that no $k$ such arborescences exist.
\end{enumerate}
\end{corollary}

\begin{proof}
First delete all arcs entering the root $r$ as well as all self-loops, since neither can appear in any spanning out-arborescence rooted at $r$.
Let $A'$ be the set of remaining arcs.
Note that for any subset $U \subseteq V \setminus \{r\}$, no deleted arc (self-loop or arc entering $r$) can enter $U$, so the indegree $\delta_D^-(U)$ of $U$ in $D$ equals its indegree $\delta_{A'}^-(U)$ in $(V, A')$.
If $|A'| < k(n - 1)$, then
\begin{equation*}
    \sum_{v \in V \setminus \{r\}} \delta_D^-(\{v\}) = |A'| < k(n - 1) = k |V \setminus \{r\}|,
\end{equation*}
so scanning at most $\min\{n - 1, m + 1\}$ vertices of $V \setminus \{r\}$ in $O(m)$ time (since at most $m$ vertices can have positive indegree) yields a singleton $U = \{v\} \subseteq V \setminus \{r\}$ with $\delta_D^-(U) < k$, certifying infeasibility immediately.

Assume therefore that $|A'| \ge k(n - 1)$ (in particular $n \le m + 1$).
Construct an instance of Corollary~\ref{cor:union_intersection} on the common label set $A'$ with forest budgets $k_1 = k_2 = k$ as follows:
\begin{itemize}
    \item Let $G_1$ be the underlying undirected multigraph of $(V, A')$.
    \item For $G_2$, create a dedicated pair of vertices $\{v^-, v^+\}$ for every nonroot vertex $v \in V \setminus \{r\}$, and represent every arc $e \in A'$ with head $v$ as an undirected edge joining $v^-$ and $v^+$.
    Observe that each pair $\{v^-, v^+\}$ has rank $1$ in $G_2$, so a set $F \subseteq A'$ partitions into $k$ edge-disjoint forests in $G_2$ if and only if every nonroot vertex $v \in V \setminus \{r\}$ has indegree at most $k$ in $F$.
\end{itemize}
Set $L = 1 + 2 \sum_{e \in A'} |c_e|$ (which is integral and polynomially bounded in $m$), and assign each arc $e \in A'$ the strictly positive integer profit
\begin{equation*}
    a_e = L - c_e.
\end{equation*}
Because $|c(F_1) - c(F_2)| \le 2 \sum_{e \in A'} |c_e| < L$ for all subsets $F_1, F_2 \subseteq A'$, maximizing $a(F) = L |F| - c(F)$ prioritizes cardinality first and minimizes total cost $c(F)$ among sets of maximum cardinality.
Note that no label of $A'$ is a loop in $G_1$ or $G_2$ and every label has $a_e > 0$, so all labels of $A'$ are retained by Corollary~\ref{cor:union_intersection}.

Apply Corollary~\ref{cor:union_intersection} to $(G_1, G_2, a, k, k)$ in $m^{1 + o(1)}$ time to obtain an optimal set $F \subseteq A'$, its two $k$-forest partitions, and the retained round-$(t - 1)$ coupled network $\N_{\mathrm{last}}$ and optimal circulation $g^*$.
Every feasible set has cardinality at most $k(n - 1)$ (since each of the $k$ forests in $G_1$ has at most $n - 1$ edges).
We first check the feasible case $|F| = k(n - 1)$:
\begin{itemize}
    \item \emph{Necessity:} If $F'$ is the union of $k$ arc-disjoint spanning out-arborescences rooted at $r$, then $|F'| = k(n - 1)$, $F'$ partitions into $k$ spanning trees (hence $k$ forests) in $G_1$, and every nonroot vertex has indegree $k$ in $F'$ (hence $F'$ partitions into $k$ forests in $G_2$).
    \item \emph{Sufficiency:} If $|F| = k(n - 1)$, then because $\deg_F^-(v) \le k$ for every $v \in V \setminus \{r\}$ and $\sum_{v \in V \setminus \{r\}} \deg_F^-(v) = |F| = k(n - 1)$, every nonroot vertex $v \in V \setminus \{r\}$ must have indegree \emph{exactly} $k$ in $F$.
    For any nonempty subset $S \subseteq V \setminus \{r\}$, the number of arcs of $F$ with head in $S$ is $\sum_{v \in S} \deg_F^-(v) = k |S|$.
    Because $F$ partitions into $k$ forests in $G_1$, at most $k(|S| - 1)$ arcs of $F$ have both endpoints in $S$, so at least $k |S| - k(|S| - 1) = k$ arcs of $F$ enter $S$ from $V \setminus S$.
    By Edmonds' branching theorem~\cite{edmonds1973branchings}, $(V, F)$ contains $k$ arc-disjoint spanning out-arborescences rooted at $r$, which use all $k(n - 1)$ arcs of $F$.
\end{itemize}
Thus, whenever $|F| = k(n - 1)$, $F$ is a minimum-cost union of $k$ arc-disjoint spanning out-arborescences rooted at $r$, certified by the two $k$-forest partitions.
(Extracting the $k$ individual directed out-arborescences from their union $F$ is a separate task.)

\emph{Constructing an infeasibility certificate when $|F| < k(n - 1)$.}
Suppose instead that $h := |F| < k(n - 1)$.
Let $D_{\mathrm{st}}$ be the $s$--$t$ flow network obtained by removing the return arc $(t, s)$ from the retained round-$(t - 1)$ coupled network $\N_{\mathrm{last}}$, and let $g^*_{\mathrm{st}}$ be the restriction of $g^*$ to $D_{\mathrm{st}}$, which is an integral $s$--$t$ flow of value $h$.
We claim that $g^*_{\mathrm{st}}$ is a maximum $s$--$t$ flow in $D_{\mathrm{st}}$: otherwise, by integrality of capacities, $D_{\mathrm{st}}$ would admit an integral $s$--$t$ flow of value $h' \ge h + 1$ (with $h' \le |A'| \le m < N + 1$ because the central label arcs have capacity $1$), whose selected set $F'$ satisfies $a(F') - a(F) \ge L(h' - h) - 2\sum_{e \in A'} |c_e| \ge 1 > 0$; by Lemma~\ref{lem:isolation_trial}(i), $w(F') > w(F)$, so closing this flow via $(t, s)$ would give a feasible circulation in $\N_{\mathrm{last}}$ of strictly smaller cost than $g^*$, a contradiction.

Compute a minimum $s$--$t$ cut $(S_{\near}, S_{\far})$ of capacity $h$ in $D_{\mathrm{st}}$ in $O(m \log(2m))$ time via residual reachability from $s$.
Because $h \le m < N + 1$, no connector arc crosses from $S_{\near}$ to $S_{\far}$.
Define three label subsets
\begin{align*}
    J_1 &= \{e \in A' : i_e^1 \in S_{\far}\}, \qquad
    J_2 = \{e \in A' : i_e^2 \in S_{\near}\}, \\
    J_0 &= \{e \in A' : i_e^1 \in S_{\near} \text{ and } i_e^2 \in S_{\far}\},
\end{align*}
and observe that $A' = J_0 \cup J_1 \cup J_2$.
We lower-bound $\capf(S_{\near}, S_{\far})$ by counting three disjoint sets of crossing arcs:
\begin{enumerate}[(1)]
    \item Every $e \in J_0$ has its unit central arc $(i_e^1, i_e^2)$ crossing from $S_{\near}$ to $S_{\far}$, contributing $|J_0|$.
    \item On side $1$, reversing the partition $(S_{\near}, S_{\far})$ on $\N_k(T_1)^{\rev}$ yields a cut $(S'_{\near}, S'_{\far}) = (S_{\far} \cap V(\N_k(T_1)),\; S_{\near} \cap V(\N_k(T_1)))$ in the forward network $\N_k(T_1)$ with its sink $s \in S'_{\far}$, $i_e^1 \in S'_{\near}$ for all $e \in J_1$, and no connector crossing $S'_{\near} \to S'_{\far}$.
    By Lemma~\ref{lem:cut_bound} (noting that omitting isolated vertices leaves graphic rank unchanged), at least $r_{G_1}(J_1)$ gates and output arcs cross $S'_{\near} \to S'_{\far}$ in $\N_k(T_1)$; their reversals cross $S_{\near} \to S_{\far}$ in $\N_k(T_1)^{\rev}$ and contribute at least $k r_{G_1}(J_1)$.
    \item Symmetrically, applying Lemma~\ref{lem:cut_bound} to $(S_{\near}, S_{\far})$ on $\N_k(T_2)$ shows that crossing gates and output arcs on side $2$ contribute at least $k r_{G_2}(J_2)$.
\end{enumerate}
Summing these contributions yields
\begin{equation} \label{eq:arb_cut_bound}
    k(n - 1) > h = \capf(S_{\near}, S_{\far}) \ge |J_0| + k r_{G_1}(J_1) + k r_{G_2}(J_2).
\end{equation}

Let $W = \{v \in V \setminus \{r\} : \text{some arc of } J_2 \text{ has head } v\}$.
Because each vertex $v \in V \setminus \{r\}$ has its own isolated edge-pair $\{v^-, v^+\}$ in $G_2$, we have $r_{G_2}(J_2) = |W|$.
Let $R_0, U_1, \dots, U_p$ be the vertex sets of the connected components of the graph $(V, J_1)$ (on the full vertex set $V$ of $D$), with $r \in R_0$ and $U_1, \dots, U_p \subseteq V \setminus \{r\}$.
Then $r_{G_1}(J_1) = n - (p + 1) = n - 1 - p$.
Substituting into~\eqref{eq:arb_cut_bound} gives
\begin{equation*}
    k(n - 1) > |J_0| + k(n - 1 - p) + k |W| \implies k(p - |W|) > |J_0|.
\end{equation*}
Let $\mathcal{C}_0 = \{U_i : 1 \le i \le p,\ U_i \cap W = \emptyset\}$.
Because $U_1, \dots, U_p$ are pairwise disjoint, at most $|W|$ of them intersect $W$, so $|\mathcal{C}_0| \ge p - |W| \ge 1$ (since $k(p - |W|) > |J_0| \ge 0$).
Take any $U \in \mathcal{C}_0$ and any arc $e \in A'$ entering $U$: $e$ cannot belong to $J_1$ (since $U$ is a connected component of $(V, J_1)$) and cannot belong to $J_2$ (since its head lies in $U$ and $U \cap W = \emptyset$), so $e \in J_0$.
Because the sets $U \in \mathcal{C}_0$ are pairwise disjoint, each arc of $J_0$ enters at most one set $U \in \mathcal{C}_0$ (determined by its head).
Consequently,
\begin{equation*}
    \sum_{U \in \mathcal{C}_0} \delta_D^-(U) = \sum_{U \in \mathcal{C}_0} \delta_{A'}^-(U) \le |J_0| < k(p - |W|) \le k |\mathcal{C}_0|.
\end{equation*}
Therefore, computing the components of $(V, J_1)$ and scanning $\mathcal{C}_0$ in $O(m)$ time finds a nonempty subset $U \subseteq V \setminus \{r\}$ with $\delta_D^-(U) < k$.
Since any $k$ arc-disjoint spanning out-arborescences rooted at $r$ must contain at least $k$ arcs entering every nonempty subset of $V \setminus \{r\}$, $U$ deterministically certifies infeasibility.
\end{proof}

\bibliography{biblio}

@inproceedings{arkhipov2026faster,
  title     = {Faster algorithms for packing forests in graphs and related problems},
  author    = {Arkhipov, Pavel and Kolmogorov, Vladimir},
  booktitle = {Proceedings of the 37th Annual ACM-SIAM Symposium on Discrete Algorithms (SODA 2026)},
  pages     = {4023--4042},
  year      = {2026},
  organization = {SIAM},
  doi       = {10.1137/1.9781611978971.148},
  note      = {arXiv:2409.20314}
}

@inproceedings{blikstad2021breaking_STOC,
  title     = {Breaking the quadratic barrier for matroid intersection},
  author    = {Blikstad, Joakim and van den Brand, Jan and Mukhopadhyay, Sagnik and Nanongkai, Danupon},
  booktitle = {Proceedings of the 53rd Annual ACM SIGACT Symposium on Theory of Computing (STOC 2021)},
  pages     = {421--432},
  year      = {2021},
  doi       = {10.1145/3406325.3451092}
}

@inproceedings{blikstad2023fast,
  title     = {Fast algorithms via dynamic-oracle matroids},
  author    = {Blikstad, Joakim and Mukhopadhyay, Sagnik and Nanongkai, Danupon and Tu, Ta-Wei},
  booktitle = {Proceedings of the 55th Annual ACM Symposium on Theory of Computing (STOC 2023)},
  pages     = {1229--1242},
  year      = {2023},
  doi       = {10.1145/3564246.3585219},
  note      = {arXiv:2302.09796}
}

@inproceedings{blikstad2024efficient,
  title     = {Efficient matroid intersection via a batch-update auction algorithm},
  author    = {Blikstad, Joakim and Tu, Ta-Wei},
  booktitle = {Proceedings of the 8th Symposium on Simplicity in Algorithms (SOSA 2025)},
  pages     = {226--237},
  year      = {2025},
  organization = {SIAM},
  doi       = {10.1137/1.9781611978315.18}
}

@inproceedings{cen2025fast,
  title     = {Fast algorithms for graph arboricity and related problems},
  author    = {Cen, Ruoxu and Fleischmann, Henry and Li, George Z. and Li, Jason and Panigrahi, Debmalya},
  booktitle = {Proceedings of the 66th Annual IEEE Symposium on Foundations of Computer Science (FOCS 2025)},
  pages     = {964--982},
  year      = {2025},
  doi       = {10.1109/FOCS63196.2025.00050}
}

@misc{chandrasekaran2026canonical,
  title         = {Canonical cut hierarchy in almost-linear time via reduction to max-flow},
  author        = {Chandrasekaran, Karthekeyan and Sagar, Harshul},
  year          = {2026},
  eprint        = {2611.08466},
  archivePrefix = {arXiv},
  note          = {arXiv:2611.08466}
}

@article{chen2025maximum,
  title     = {Maximum flow and minimum-cost flow in almost-linear time},
  author    = {Chen, Li and Kyng, Rasmus and Liu, Yang P. and Peng, Richard and Probst Gutenberg, Maximilian and Sachdeva, Sushant},
  journal   = {Journal of the ACM},
  volume    = {72},
  number    = {3},
  pages     = {1--103},
  year      = {2025},
  publisher = {ACM},
  note      = {Announced at FOCS 2022}
}

@article{cohen1995approximate,
  title     = {Approximate max-flow on small depth networks},
  author    = {Cohen, Edith},
  journal   = {SIAM Journal on Computing},
  volume    = {24},
  number    = {3},
  pages     = {579--597},
  year      = {1995},
  publisher = {SIAM},
  doi       = {10.1137/S0097539792236717},
  note      = {Announced at FOCS 1992}
}

@article{cunningham1986improved,
  title     = {Improved bounds for matroid partition and intersection algorithms},
  author    = {Cunningham, William H.},
  journal   = {SIAM Journal on Computing},
  volume    = {15},
  number    = {4},
  pages     = {948--957},
  year      = {1986},
  publisher = {SIAM},
  doi       = {10.1137/0215066}
}

@inproceedings{edmonds1970submodular,
  title     = {Submodular functions, matroids, and certain polyhedra},
  author    = {Edmonds, Jack},
  booktitle = {Combinatorial Structures and Their Applications},
  pages     = {69--87},
  year      = {1970},
  publisher = {Gordon and Breach}
}

@incollection{edmonds1973branchings,
  title     = {Edge-disjoint branchings},
  author    = {Edmonds, Jack},
  booktitle = {Combinatorial Algorithms},
  pages     = {91--96},
  year      = {1973},
  publisher = {Algorithmics Press}
}

@incollection{edmonds1975some,
  title     = {Some well-solved problems in combinatorial optimization},
  author    = {Edmonds, Jack},
  editor    = {Roy, Bernard},
  booktitle = {Combinatorial Programming: Methods and Applications},
  pages     = {285--301},
  year      = {1975},
  publisher = {D. Reidel},
  address   = {Dordrecht}
}

@incollection{edmonds1979matroid,
  title     = {Matroid intersection},
  author    = {Edmonds, Jack},
  booktitle = {Annals of Discrete Mathematics},
  volume    = {4},
  pages     = {39--49},
  year      = {1979},
  publisher = {Elsevier},
  doi       = {10.1016/S0167-5060(08)70817-3}
}

@misc{fleischmann2026directed,
  title         = {Directed global minimum cut in almost-linear time},
  author        = {Fleischmann, Henry and Li, Jason and Saranurak, Thatchaphol and Wang, Benyu},
  year          = {2026},
  eprint        = {2610.10898},
  archivePrefix = {arXiv},
  note          = {arXiv:2610.10898}
}

@article{frank1981weighted,
  title     = {A weighted matroid intersection algorithm},
  author    = {Frank, Andr{\'a}s},
  journal   = {Journal of Algorithms},
  volume    = {2},
  number    = {4},
  pages     = {328--336},
  year      = {1981},
  doi       = {10.1016/0196-6774(81)90032-8}
}

@inproceedings{gabow1985efficient,
  title     = {Efficient algorithms for graphic matroid intersection and parity},
  author    = {Gabow, Harold N. and Stallmann, Matthias F. M.},
  booktitle = {Proceedings of the 12th Colloquium on Automata, Languages and Programming (ICALP 1985)},
  series    = {Lecture Notes in Computer Science},
  volume    = {194},
  pages     = {210--220},
  year      = {1985},
  publisher = {Springer},
  doi       = {10.1007/BFb0015746}
}

@inproceedings{gabow1989efficient,
  title     = {Efficient algorithms for independent assignments on graphic and linear matroids},
  author    = {Gabow, Harold N. and Xu, Ying},
  booktitle = {Proceedings of the 30th Annual Symposium on Foundations of Computer Science (FOCS 1989)},
  pages     = {106--111},
  year      = {1989},
  organization = {IEEE Computer Society},
  doi       = {10.1109/SFCS.1989.63463}
}

@inproceedings{gabow1991matroid,
  title     = {A matroid approach to finding edge connectivity and packing arborescences},
  author    = {Gabow, Harold N.},
  booktitle = {Proceedings of the 23rd Annual ACM Symposium on Theory of Computing (STOC 1991)},
  pages     = {112--122},
  year      = {1991}
}

@article{gabow1992forests,
  title     = {Forests, frames, and games: algorithms for matroid sums and applications},
  author    = {Gabow, Harold N. and Westermann, Herbert H.},
  journal   = {Algorithmica},
  volume    = {7},
  pages     = {465--497},
  year      = {1992},
  doi       = {10.1007/BF01758774},
  note      = {Announced at STOC 1988}
}

@misc{gholami2026constructive,
  title         = {Constructive arboricity in almost-linear time for dense graphs},
  author        = {Gholami, Iman and Hajiaghayi, Mohammad T. and JafariRaviz, Mahdi and Kaviani, Alireza and Mohammadkhani, Soheil and Shahrezaei, AmirMohammad},
  year          = {2026},
  eprint        = {2610.13937v2},
  archivePrefix = {arXiv},
  note          = {arXiv:2610.13937v2}
}

@article{hopcroft1973n,
  title     = {An $n^{5/2}$ algorithm for maximum matchings in bipartite graphs},
  author    = {Hopcroft, John E. and Karp, Richard M.},
  journal   = {SIAM Journal on Computing},
  volume    = {2},
  number    = {4},
  pages     = {225--231},
  year      = {1973},
  publisher = {SIAM},
  doi       = {10.1137/0202019}
}

@article{huang2019exact,
  title     = {Exact and approximation algorithms for weighted matroid intersection},
  author    = {Huang, Chien-Chung and Kakimura, Naonori and Kamiyama, Naoyuki},
  journal   = {Mathematical Programming},
  volume    = {177},
  pages     = {85--112},
  year      = {2019},
  doi       = {10.1007/s10107-018-1260-x}
}

@misc{kang2015flow,
  title         = {Flow rounding},
  author        = {Kang, Donggu and Payor, James},
  year          = {2015},
  eprint        = {1507.08139},
  archivePrefix = {arXiv},
  note          = {arXiv:1507.08139}
}

@article{krogdahl1977dependence,
  title     = {The dependence graph for bases in matroids},
  author    = {Krogdahl, Stein},
  journal   = {Discrete Mathematics},
  volume    = {19},
  number    = {1},
  pages     = {47--59},
  year      = {1977},
  doi       = {10.1016/0012-365X(77)90118-2}
}

@article{mulmuley1987matching,
  title     = {Matching is as easy as matrix inversion},
  author    = {Mulmuley, Ketan and Vazirani, Umesh V. and Vazirani, Vijay V.},
  journal   = {Combinatorica},
  volume    = {7},
  pages     = {105--113},
  year      = {1987}
}

@article{nashwilliams1964decomposition,
  title     = {Decomposition of finite graphs into forests},
  author    = {Nash-Williams, C. St. J. A.},
  journal   = {Journal of the London Mathematical Society},
  volume    = {39},
  pages     = {12},
  year      = {1964},
  doi       = {10.1112/jlms/s1-39.1.12}
}

@book{oxley2006matroid,
  title     = {Matroid Theory},
  author    = {Oxley, James G.},
  edition   = {2nd},
  year      = {2011},
  publisher = {Oxford University Press}
}

@inproceedings{quanrud2024faster,
  title     = {Faster exact and approximation algorithms for packing and covering matroids via push-relabel},
  author    = {Quanrud, Kent},
  booktitle = {Proceedings of the 35th Annual ACM-SIAM Symposium on Discrete Algorithms (SODA 2024)},
  pages     = {2305--2336},
  year      = {2024},
  organization = {SIAM},
  doi       = {10.1137/1.9781611977912.82}
}

@article{roskind1985note,
  title     = {A note on finding minimum-cost edge-disjoint spanning trees},
  author    = {Roskind, James and Tarjan, Robert E.},
  journal   = {Mathematics of Operations Research},
  volume    = {10},
  number    = {4},
  pages     = {701--708},
  year      = {1985},
  publisher = {INFORMS}
}

@misc{saranurak2026incremental,
  title         = {Incremental directed minimum cut by dynamizing {Gabow}'s algorithm},
  author        = {Saranurak, Thatchaphol and Xie, Kaiyang and Zhou, Zhaienhe},
  year          = {2026},
  eprint        = {2608.16382},
  archivePrefix = {arXiv},
  note          = {arXiv:2608.16382}
}

@book{schrijver2003combinatorial,
  title     = {Combinatorial Optimization: Polyhedra and Efficiency},
  author    = {Schrijver, Alexander},
  series    = {Algorithms and Combinatorics},
  volume    = {24},
  year      = {2003},
  publisher = {Springer}
}

@article{terao2025faster,
  title     = {Faster matroid partition algorithms},
  author    = {Terao, Tatsuya},
  journal   = {ACM Transactions on Algorithms (TALG)},
  volume    = {21},
  number    = {2},
  pages     = {1--26},
  year      = {2025},
  publisher = {ACM},
  note      = {Announced at ICALP 2023}
}

@inproceedings{van2023deterministic,
  title     = {A deterministic almost-linear time algorithm for minimum-cost flow},
  author    = {van den Brand, Jan and Chen, Li and Kyng, Rasmus and Liu, Yang P. and Peng, Richard and Probst Gutenberg, Maximilian and Sachdeva, Sushant and Sidford, Aaron},
  booktitle = {Proceedings of the 64th Annual IEEE Symposium on Foundations of Computer Science (FOCS 2023)},
  pages     = {503--514},
  year      = {2023},
  note      = {arXiv:2309.16629}
}

@misc{zhou2026minimum,
  title         = {Minimum-cost $k$-arborescence packing in $\widetilde{O}(km + k^4 n)$ time},
  author        = {Zhou, Zhaienhe},
  year          = {2026},
  eprint        = {2611.08256},
  archivePrefix = {arXiv},
  note          = {arXiv:2611.08256}
}

@misc{FSWZ26,
  author       = {Henry Fleischmann and Thatchaphol Saranurak and
                  Benyu Wang and Zhaienhe Zhou},
  title        = {Exact (Min-Cost) Arborescence Packing and Tree Packing in Almost-Linear Time},
  year         = {2026},
  howpublished = {arXiv:2612.22926},
  url          = {https://arxiv.org/abs/2612.22926}
}

@misc{GHJ26Arboricity,
  author       = {Iman Gholami and Mohammad T. Hajiaghayi and
                  Mahdi JafariRaviz and Alireza Kaviani and
                  Soheil Mohammadkhani and AmirMohammad Shahrezaei},
  title        = {Constructive Arboricity in Almost-Linear Time},
  year         = {2026},
  howpublished = {arXiv:2612.22561},
  url          = {https://arxiv.org/abs/2612.22561}
}

@misc{AK26Divide,
  author       = {Pavel Arkhipov and Vladimir Kolmogorov},
  title        = {Minimum-weight {$k$}-forest packing by divide and conquer},
  year         = {2026},
  howpublished = {Hexagon preprint 2612.02038v1},
  url          = {https://hexagonmath.org/2612.02038v1}
}

\newpage
\appendix

% ============================================================================
% appendix.tex
% ============================================================================
\section{Basics of Matroids and Matroid Polytopes} \label{appendix:matroids}

For a comprehensive introduction to matroid theory and combinatorial optimization polyhedra, we refer the reader to the textbooks of Oxley~\cite{oxley2006matroid} and Schrijver~\cite{schrijver2003combinatorial}.

\subparagraph*{Matroids, rank, and bases.}
A pair $\M = (B, \I)$ consisting of a finite ground set $B$ and a nonempty family $\I \subseteq 2^B$ is called a \emph{matroid} if it satisfies:
\begin{itemize}
    \item \emph{(Hereditary property.)} If $I \in \I$ and $J \subseteq I$, then $J \in \I$.
    \item \emph{(Exchange property.)} If $I, J \in \I$ and $|J| < |I|$, then there exists an element $e \in I \setminus J$ such that $J \cup \{e\} \in \I$.
\end{itemize}
Sets in $\I$ are called \emph{independent}, and sets in $2^B \setminus \I$ are called \emph{dependent}.
An inclusionwise maximal independent set is called a \emph{basis}; by the exchange property, all bases of $\M$ have the same cardinality.
The \emph{rank function} $r_\M : 2^B \to \bZ_{\ge 0}$ is defined by $r_\M(S) = \max\{|I| : I \subseteq S,\ I \in \I\}$.

\subparagraph*{Graphic, partition, direct-sum, and union matroids.}
In this paper, we use four standard matroid constructions:
\begin{itemize}
    \item \emph{Graphic matroid:} Given an undirected multigraph $G = (V, E)$, letting $\I(G) = \{F \subseteq E : F \text{ is a forest in } G\}$ yields a matroid with rank function $r_G(S) = |V| - \cc(V, S)$.
    \item \emph{Partition matroid:} Given a partition $B = B_1 \sqcup \cdots \sqcup B_p$ and nonnegative integers $c_1, \dots, c_p$, letting $\I = \{I \subseteq B : |I \cap B_j| \le c_j \text{ for all } j\}$ yields a matroid.
    Its independence polytope is $\{x \in [0, 1]^B : \sum_{e \in B_j} x_e \le c_j \text{ for all } j\}$.
    \item \emph{Direct sum:} Given matroids $\M_1 = (B_1, \I_1), \dots, \M_k = (B_k, \I_k)$ on pairwise disjoint ground sets, their direct sum $\M_1 \oplus \cdots \oplus \M_k$ has ground set $B = \bigsqcup_{j = 1}^k B_j$ and independent sets $\{I_1 \sqcup \cdots \sqcup I_k : I_j \in \I_j\}$.
    Its independence polytope is the Cartesian product $P(\I_1) \times \cdots \times P(\I_k)$.
    \item \emph{Matroid union:} Given matroids $\M_1 = (B, \I_1), \dots, \M_k = (B, \I_k)$ on a common ground set $B$, their union $(B, \I_1 \vee \cdots \vee \I_k)$ with $\I_1 \vee \cdots \vee \I_k = \{I_1 \cup \cdots \cup I_k : I_j \in \I_j\}$ is a matroid~\cite[Chapter~42]{schrijver2003combinatorial}.
\end{itemize}

\subparagraph*{Greedy bases.}
Let $\M = (B, \I)$ be a matroid with real element costs $c : B \to \bR$, and order the ground set as $e_1, e_2, \dots, e_m$ with $c(e_1) \le c(e_2) \le \cdots \le c(e_m)$.
The \emph{greedy algorithm} starts with $B^* = \emptyset$ and, for $i = 1, \dots, m$, adds $e_i$ to $B^*$ whenever $B^* \cup \{e_i\} \in \I$.
By the greedy theorem of Edmonds and Rado~\cite[Theorem~40.1]{schrijver2003combinatorial}, $B^*$ is a minimum-cost basis of $\M$, and moreover $|B^* \cap \{e_1, \dots, e_j\}| = r_\M(\{e_1, \dots, e_j\})$ for every prefix $j \in \{1, \dots, m\}$.

\end{document}